\documentclass[10pt,letterpaper]{article}
\usepackage[margin=1.05in,top=1.02in,bottom=1in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{mathptmx}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage{microtype,graphicx,booktabs,tikz}
\usepackage[authoryear,round]{natbib}
\usepackage{caption}
\usepackage{fancyhdr}
\usepackage[unicode,hyperfootnotes=false,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\definecolor{linkblue}{RGB}{26,70,110}
\definecolor{citegreen}{RGB}{14,87,82}
\hypersetup{pdftitle={The Price of Sampling: Minimax Query Rates for Autoregressive Total Variation Estimation},pdfauthor={Chengfu Wei, Jiahang Sun},
  pdfsubject={Mathematics preprint},pdfkeywords={total variation, autoregressive models, minimax estimation, query complexity, distribution testing},
  colorlinks=true,linkcolor=linkblue,urlcolor=linkblue,citecolor=citegreen}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\theoremstyle{remark}
\newtheorem{remark}{Remark}
\newcommand{\e}{\varepsilon}\newcommand{\E}{\mathbb E}\newcommand{\R}{\mathbb R}
\newcommand{\tv}{\operatorname{TV}}\newcommand{\1}{\mathbf1}
\newcommand{\sech}{\operatorname{sech}}\newcommand{\atanh}{\operatorname{atanh}}
\newcommand{\Lip}{\operatorname{Lip}}\newcommand{\Var}{\operatorname{Var}}
\newcommand{\poly}{\operatorname{poly}}\newcommand{\supp}{\operatorname{supp}}
\newcommand{\kl}{\operatorname{KL}}\newcommand{\clip}{\operatorname{clip}}

\newcommand{\hd}[1]{\par\noindent\textbf{#1.}\ \ignorespaces}
\newcommand{\BS}{B_{\mathrm S}^*}
\newcommand{\BN}{B_{\mathrm N}^*}
\newcommand{\BE}{B_{\mathrm E}^*}
\newcommand{\BT}{B_{\mathrm{test}}^*}

\newcommand{\preprintauthor}[3]{%
  \begin{minipage}[t]{.49\linewidth}
  \centering
  {\large\bfseries #1\par}
  \vspace{4pt}
  {\small #2\par}
  {\small\href{mailto:#3}{\texttt{#3}}\par}
  \end{minipage}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries The Price of Sampling: Minimax Query Rates\\[3pt]
for Autoregressive Total Variation Estimation\par}
\medskip
\preprintauthor{Chengfu Wei}{Shandong University}{chengfuwei1024@gmail.com}%
\preprintauthor{Jiahang Sun}{The Chinese University of Hong Kong, Shenzhen}{225045021@link.cuhk.edu.cn}
\end{center}
\bookmark[level=0,dest=section.1]{1. Introduction}
\bookmark[level=1,dest=subsection.1.1]{1.1  Our Contributions}
\bookmark[level=1,dest=subsection.1.2]{1.2  Related Work}
\bookmark[level=0,dest=section.2]{2. Problem Setup}
\bookmark[level=0,dest=section.3]{3. The Length Cost of Sampling}
\bookmark[level=0,dest=section.4]{4. The Joint Cost of Length and Accuracy}
\bookmark[level=1,dest=subsection.4.1]{4.1  Hiding a Likelihood Tie}
\bookmark[level=1,dest=subsection.4.2]{4.2  Predicting the Resolution Needed at a Tie}
\bookmark[level=1,dest=subsection.4.3]{4.3  Three Ways to Avoid the Exponential Cost}
\bookmark[level=0,dest=section.5]{5. The Precision of Noisy Probabilities}
\bookmark[level=1,dest=subsection.5.1]{5.1  A Correction with One Logarithm}
\bookmark[level=1,dest=subsection.5.2]{5.2  Two Trees Sharing a Residual}
\bookmark[level=0,dest=section.6]{6. Evidence and Limits}
\bookmark[level=1,dest=subsection.6.1]{6.1  Cancellation in Model Continuations}
\bookmark[level=1,dest=subsection.6.2]{6.2  The Value of Stopping Early}
\bookmark[level=1,dest=subsection.6.3]{6.3  Estimating TV on Finite Instances}
\bookmark[level=0,dest=statements]{AI disclosure and references}
\bookmark[level=0,dest=appendix.A]{A. Oracle conventions and the exact benchmark}
\bookmark[level=1,dest=subsection.A.1]{A.1  A common search bound}
\bookmark[level=1,dest=subsection.A.2]{A.2  Finite depth and caching}
\bookmark[level=0,dest=appendix.B]{B. Estimation at fixed accuracy}
\bookmark[level=1,dest=subsection.B.1]{B.1  From real powers to a stopped experiment}
\bookmark[level=1,dest=subsection.B.2]{B.2  Paying for a row using its total variance}
\bookmark[level=1,dest=subsection.B.3]{B.3  A common search bound for binary samples}
\bookmark[level=1,dest=subsection.B.4]{B.4  A signed square for the accuracy bound}
\bookmark[level=0,dest=appendix.C]{C. A single exponential in the reciprocal accuracy}
\bookmark[level=1,dest=subsection.C.1]{C.1  Survival and blocks}
\bookmark[level=1,dest=subsection.C.2]{C.2  Weighted simulation of one block}
\bookmark[level=1,dest=subsection.C.3]{C.3  From real weights to Fourier integrals}
\bookmark[level=1,dest=subsection.C.4]{C.4  One forecast at a random scale}
\bookmark[level=1,dest=subsection.C.5]{C.5  Prediction from a moving window}
\bookmark[level=1,dest=subsection.C.6]{C.6  Final integrals and hard budget}
\bookmark[level=1,dest=subsection.C.7]{C.7  Using the variance of a probability vector}
\bookmark[level=0,dest=appendix.D]{D. The sampling lower bound at high accuracy}
\bookmark[level=1,dest=subsection.D.1]{D.1  Two priors and their TV distances}
\bookmark[level=1,dest=subsection.D.2]{D.2  From suffix queries to bit reads}
\bookmark[level=1,dest=subsection.D.3]{D.3  Attenuation of leaf information}
\bookmark[level=1,dest=subsection.D.4]{D.4  Combining the budgets}
\bookmark[level=0,dest=appendix.E]{E. Estimating the correction with path columns}
\bookmark[level=1,dest=subsection.E.1]{E.1  The reference and correction samples}
\bookmark[level=1,dest=subsection.E.2]{E.2  Column averages and a single insertion density}
\bookmark[level=1,dest=subsection.E.3]{E.3  A summable tail bound}
\bookmark[level=1,dest=subsection.E.4]{E.4  Nearly unanimous votes near a tie}
\bookmark[level=1,dest=subsection.E.5]{E.5  Summing refinement variances}
\bookmark[level=1,dest=subsection.E.6]{E.6  Error and number of calls}
\bookmark[level=0,dest=appendix.F]{F. A multiscale lower bound from two phase trees}
\bookmark[level=1,dest=subsection.F.1]{F.1  The pair of trees and its signal}
\bookmark[level=1,dest=subsection.F.2]{F.2  An exact representation of the suffix replies}
\bookmark[level=1,dest=subsection.F.3]{F.3  Bounding the curvature by cutting the tree twice}
\bookmark[level=1,dest=subsection.F.4]{F.4  Summing the information over scales}
\bookmark[level=1,dest=subsection.F.5]{F.5  Combining the addresses}
\bookmark[level=1,dest=subsection.F.6]{F.6  Combining the rates}
\bookmark[level=0,dest=appendix.G]{G. Three comparisons under sampling}
\bookmark[level=1,dest=subsection.G.1]{G.1  Equality against separation}
\bookmark[level=1,dest=subsection.G.2]{G.2  Product laws and an unbiased local transform}
\bookmark[level=1,dest=subsection.G.3]{G.3  Dispersion within a frequency band}
\bookmark[level=1,dest=subsection.G.4]{G.4  A local estimate centered at a random bias}
\bookmark[level=1,dest=subsection.G.5]{G.5  Shared queries and the final budget}
\bookmark[level=1,dest=subsection.G.6]{G.6  Squared Hellinger at every length}
\bookmark[level=0,dest=appendix.H]{H. Measurement protocols and reproducibility}
\bookmark[level=1,dest=subsection.H.1]{H.1  Agreement masses and held-out estimates}
\bookmark[level=1,dest=subsection.H.2]{H.2  A controlled change of orientation}
\bookmark[level=1,dest=subsection.H.3]{H.3  Information in a single scan}
\bookmark[level=1,dest=subsection.H.4]{H.4  Paired inference for the depth comparison}
\bookmark[level=1,dest=subsection.H.5]{H.5  Layout and numerical precision}
\bookmark[level=1,dest=subsection.H.6]{H.6  Stopping on a shared tape}
\bookmark[level=1,dest=subsection.H.7]{H.7  Changing which ties a suffix resolves}
\bookmark[level=1,dest=subsection.H.8]{H.8  Finite-instance comparisons and inference}
\bookmark[level=1,dest=subsection.H.9]{H.9  Certificates from a fitted pair}
\bookmark[level=1,dest=subsection.H.10]{H.10  When validation costs more than it saves}
\bookmark[level=1,dest=subsection.H.11]{H.11  Uncached columns and residual estimates}

\bookmarksetup{depth=-1}
\begin{abstract}
We study the minimax next-token query budget for estimating total variation (TV) between autoregressive laws on length-$n$ strings with success probability at least $2/3$. Queries address either law at any proper prefix. Fix a conditional support bound $K\ge2$. At fixed additive error $0<\e<1/2$, replacing exact probabilities by samples raises the cost from $\Theta(n)$ to $\Theta(n\log(en))$, resolving an open question of Price et al.\ (2026). For small $\e$ and $n\ge e^{1/\e}$, sampling costs $n\log(en)\exp(\Theta(1/\e))$. At polynomial accuracy $\e=n^{-p}$ (fixed $p>0$), sampling requires $n^{2+2p+o(1)}$ queries for TV but $n^{1+2p+o(1)}$ for product TV, equality testing against TV separation $\e$, or squared Hellinger estimation. Noisy oracles return fresh unbiased probability vectors with expected chi-square error at most $\sigma^2$. As $\e\to0$ with $\e^{-2}\le K^{(1-\rho)n}$ for fixed $0<\rho<1$, the minimax budget over all such oracles matches that of exact access up to constants if and only if $n\sigma^2\log(1/\e)=O(1)$. Experiments measure cancellation of log-likelihood ratio increments in model continuations and compare mean query costs on synthetic inputs.
\end{abstract}

\section{Introduction}

Compression can preserve accuracy yet change which questions a model answers correctly \citep{dutta}. Comparing output distributions can reveal changes in a deployed model \citep{gao}. How large a change could an evaluation chosen \emph{after} an update detect?

For a fixed prompt, let $P,Q$ be the laws of the complete output $X$ on a finite set $\mathcal X$ of $n$-token strings. Total variation (TV) gives the sharp bound for normalized scores \citep[Ch.~4]{lp},
\[
\begin{aligned}
 \tv(P,Q)&=\tfrac12\sum_x|P(x)-Q(x)|=\sup_E|P(E)-Q(E)|\\
 &=\sup_{f:\mathcal X\to[0,1]}|\E_P f(X)-\E_Q f(X)|.
\end{aligned}
\]
Here $E$ ranges over output events and $f$ over measurable scores. Small TV controls all these shifts at once. Equal accuracy and instruction-following rates alone need not imply small TV. Large TV guarantees a large probability gap on some event, which need not be either benchmark.

The output space can grow exponentially with $n$, so samples may miss a prefix of interest. Following \citet{ptxz}, we allow queries to either law at any prefix shorter than $n$. Write $p$ for the requested next-token conditional distribution.
Its support has size at most $K$, possibly far below the vocabulary size $m$.
Top-$K$ decoding defines a new pair of laws.
\par\noindent\begin{tabular*}{\columnwidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
Oracle & Reply at a reachable prefix\\
\midrule
Exact Logit & Probability vector $p$\\
Sampling & One fresh token drawn from $p$\\
Noisy Logit & Random probability vector $\widehat p$\\
& $\E\widehat p=p$, \ $\E\chi^2(\widehat p\Vert p)\le\sigma^2$\\
\bottomrule
\end{tabular*}
\par
Both Logit oracles return probabilities. Here $\sigma^2$ bounds
expected chi-square divergence, with
$\chi^2(q\Vert p)=\sum_{p(i)>0}(q(i)-p(i))^2/p(i)$ for $q\ll p$
and infinity otherwise. Replies are fresh given the request and past,
from a law fixed by the request. A null at an impossible prefix costs one call.

\begin{table*}[t]
\centering
\caption{Total queries for TV. Constants may depend on fixed $K,\e$ but are uniform over $m\ge K$ and $\sigma^2\in[0,K-1]$.}
\label{tab:length}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lllc@{}}
\toprule
Oracle & Previous lower bound & Previous upper bound & Our tight bound\\
\midrule
Exact Logit & $\Omega(n)$ & $O(n)$ & $\Theta(n)$\\
Sampling & $\Omega(n)$ & $O(n^2)$ & $\bm{\Theta(n\log(en))}$\\
Noisy Logit & $\Omega(n)$ & $O(n+n^2\sigma^2)$ & $\bm{\Theta(n[1+\min(1,\sigma^2)\log(en)])}$\\
\bottomrule
\end{tabular*}
\par\noindent\parbox{\textwidth}{Previous bounds for $0<\e<1/8$ and large $n$ follow from \citet[Theorems~4--6, Remark~1, Corollary~1]{ptxz}. We cover $0<\e<1/2$, $n\ge1$ and refine the known Exact rate at finite depth (Proposition~\ref{prop:exact}, Theorem~\ref{th:length}).}
\end{table*}

\begin{table*}[t]
\centering
\caption{Accuracy costs and structural separations under Sampling. Multiply each entry by $n\log(en)/\e^2$ for total queries.}
\label{tab:tasks}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lcc@{}}
\toprule
Task & Long sequences, $n\ge e^{1/\e}$ & Polynomially small error, $\e=n^{-p}$\\
\midrule
General autoregressive TV & $\bm{\exp(\Theta_K(1/\e))}$ & $\bm{\Omega_p(n/\log(en)),\quad O_{K,p}(n)}$\\
Product TV & $\Omega(1),\quad O_K(\log^2(e/\e))$ & $\Omega(1),\quad O_{K,p}(\log^2(en))$\\
Equality testing & $\Theta_K(1)$ & $\Theta_K(1)$\\
Squared Hellinger & $\Theta_K(1)$ & $\Theta_{K,p}(1)$\\
\bottomrule
\end{tabular*}
\par\noindent\parbox{\textwidth}{Fixed $K$, one token per call on either side. Small $\e$ (left), fixed $p>0$ as $n\to\infty$ (right). Pairs give lower and upper bounds. We test $P=Q$ vs.\ $\tv\ge\e$ and use $H^2=1-\sum_x\sqrt{P(x)Q(x)}$ (Theorem~\ref{th:accuracy}, Corollary~\ref{cor:powers}, Proposition~\ref{prop:contrasts}).}
\end{table*}

Sampling generates a string in $n$ calls but gives no likelihood. Exact access yields both likelihoods in $O(n)$ calls. Write $p_u,q_u$ for the conditional distributions at $u$. On any path $x$ with \mbox{$P(x)Q(x)>0$},
\[
 \log\frac{P(x)}{Q(x)}
 =\sum_{j=1}^n\log\frac{p_{x_{<j}}(x_j)}{q_{x_{<j}}(x_j)}.
\]
These signed terms can reinforce or cancel even for independent tokens. Dependence lets later rows respond to earlier evidence. KL divergence admits a chain rule \citep{ct} but can be infinite. TV is bounded and symmetric, yet summing expected row TVs misses cancellation.

For fixed $K$ and small fixed error, \citet[v2, p.~5]{ptxz} asked for a superlinear lower bound or a subquadratic upper bound for Sampling. We close the gap between $\Omega(n)$ and $O(n^2)$ at $\Theta(n\log(en))$.

\subsection{Our Contributions}

Fix $K\ge2$. The minimax budgets $\BE,\BS,\BN$ count Exact, Sampling and Noisy calls, respectively, across both sides. We allow unrestricted computation and require error at most $\e$ with probability $2/3$ or higher uniformly over inputs and oracles.

\par\noindent\textbf{1. Optimal length dependence across oracles.}\par\nobreak\noindent
For fixed $0<\e<1/2$, Sampling costs an extra logarithmic factor even for independent bits. Noisy gives the optimal transition between Exact and Sampling (Table~\ref{tab:length}),
\[
\begin{aligned}
 \BE&=\Theta_\e(n),\qquad \BS=\Theta_{K,\e}(n\log(en)),\\
 \BN&=\Theta_{K,\e}\big(n[1+\min(1,\sigma^2)\log(en)]\big).
\end{aligned}
\]
We refine the known linear rate for Exact. Uniformly in $n\ge1$, $m\ge K\ge2$ and $0<\e<1/2$,
\[
 \BE=\Theta\left(\sum_{j=0}^{n-1}\min\{K^j,\e^{-2}\}\right).
\]
This counts all internal nodes once $\e^{-2}\ge K^{n-1}$.

\par\noindent\textbf{2. The cost of precision and three separations.}\par\nobreak\noindent
For sufficiently small $\e$, the cost of precision \emph{multiplies} the length cost (Theorem~\ref{th:accuracy}),
\[
 \BS=n\log(en)\exp(\Theta_K(1/\e)),\quad n\ge e^{1/\e}.
\]
The exponent is tight up to constants even after the $\e^2$ rescaling in Table~\ref{tab:tasks}. For all $n\ge1$ the match is on a logarithmic scale,
\[
 \log\left(1+\frac{\e^2\BS}{n\log(en)}\right)
 =\Theta_K\left(\min\{\log(en),1/\e\}\right).
\]
At $\e=n^{-p}$ for fixed $p>0$, TV takes $n^{2+2p+o(1)}$ queries, with bounds $\Omega_p(n^{2+2p})$ and $O_{K,p}(n^{2+2p}\log(en))$. The exponential penalty disappears if we impose independence, test equality or estimate squared Hellinger distance. Each change saves a power of $n$ here, giving $n^{1+2p+o(1)}$ queries with the same access. Product TV is quadratic in $1/\e$ up to logarithms. Testing and squared Hellinger have tight bounds at all lengths under arbitrary dependence.

\par\noindent\textbf{3. Noise thresholds for matching exact access.}\par\nobreak\noindent
For fixed $K$ and $0<\e<1/2$, as $n\to\infty$,
\[
 \BN=\Theta(\BE)\quad\Longleftrightarrow\quad \sigma^2\log(en)=O(1).
\]
Accuracy changes the scale of tolerable noise. Fix $0<\rho<1$ and $A>0$. For small $\e$ with $\e^{-2}\le K^{(1-\rho)n}$ and $n\sigma^2\le A$,
\[
 \BN=\Theta_{K,A,\rho}\left(\frac n{\e^2}
          [1+n\sigma^2\log(1/\e)]\right).
\]
At $\sigma^2=1/n$ we reduce $\log^2(1/\e)$ in the upper bound of \citet[Theorem~6]{ptxz} to a tight $\log(1/\e)$. At the same depths as $\e\to0$, without bounding $n\sigma^2$,
\[
 \BN=\Theta(\BE)\quad\Longleftrightarrow\quad
 n\sigma^2\log(1/\e)=O(1).
\]
At these depths \eqref{eq:jointN} tracks the normalized log cost as cumulative noise grows, up to order $1/\e$. The threshold can fail near saturation. For bounded cumulative noise, Proposition~\ref{prop:finite} relaxes the depth condition via a finite-prefix correction.

\textbf{Empirical evidence.}
On Pythia-160M \citep{pythia} and a rounded copy, whole strings can agree with probability $0.852$ but stepwise coupling achieves only $0.537$. We isolate the savings from stopping an affinity trial early, then compare complete estimators. A validation rule cuts mean sampling cost on a structured instance, while strong noisy baselines expose the cost of reducing variance (Section~\ref{sec:evidence}).

\subsection{Related Work}

\textbf{Prefix access.}
\citet{ptxz} use likelihood ratios and multilevel Monte Carlo. We estimate overlap by path survival at fixed accuracy (Section~\ref{sec:results}) and adapt resolution to likelihood cancellation at higher accuracy (Section~\ref{sec:predict}).

\textbf{Conditional sampling.}
Estimating $\ell_1$ distance from samples depends on domain size \citep{jhw}. On $n$ bits even testing equality at fixed small separation takes $\Theta(2^{2n/3})$ samples \citep{cdvv}. Conditioning on arbitrary sets \citep{cfgm,crs} permits TV estimation in $O_\e(\log n)$ whole-string draws \citep[Theorem~1.4]{mass}.

Subcube queries fix selected coordinates \citep{ccklw}. For additive TV estimation against a known law on $n$ bits, \citet[Theorems~9--10]{samplers} use $\widetilde O(n^2/\e^4)$ such draws in expectation. For two unknown laws, \citet[Theorem~4.8]{meel} give $\widetilde O(n^3m/\e^5)$ on $m$ symbols and \citet[Corollary~34]{adar} gives $O(n^2/\e^4)$ on bits. Both oracles can return entire suffixes, but the algorithms need only the next token. Adar's quadratic lower bound concerns high-confidence relative mass estimates at each point of a high-mass set (Theorem~49). TV estimation avoids this requirement.

\textbf{Testing and likelihoods.}
Identity tests can exploit coordinate conditioning \citep{blanca} or squared Hellinger subadditivity \citep{dp}. For binary equality testing \citet[Theorem~20]{afl} use $\widetilde O(n/\e^2)$ calls with a full suffix on one side and a bit on the other. We obtain the tight rate with one token per call on either side. Point evaluations aid additive estimation \citep{dual,eval}. Explicit products \citep{feng} and Bayes nets on a shared graph with efficient inference \citep{inference} permit relative TV approximation.

\section{Problem Setup}\label{sec:model}
Fix integers $n\ge1$, $2\le K\le m$ and vocabulary $\Sigma=\{1,\ldots,m\}$. Write $x_{1:j}$ for a length-$j$ prefix, $x_{1:0}=\varnothing$, and $ua$ for appending token $a$ to $u$. Write $(z)_+=\max\{z,0\}$. All logarithms are natural.

\begin{definition}[Autoregressive laws]\label{def:law}
For a law $P$ on $\Sigma^n$, write $P(u)$ for the probability of prefix $u$ and $p_u(a)=P(ua)/P(u)$ when $P(u)>0$. With arbitrary conditional distributions at impossible prefixes,
\[
 P(x)=\prod_{j=0}^{n-1}p_{x_{1:j}}(x_{j+1}).
\]
Let $\mathcal C_{n,K,m}$ comprise laws with $|\supp p_u|\le K$ at every positive-mass prefix of length below $n$. For unknown $P,Q$ in this class with respective rows $p_u,q_u$, the target is the maximum probability difference over events $E\subseteq\Sigma^n$,
\begin{equation}\label{eq:target}
 \tv(P,Q)=\sup_E |P(E)-Q(E)|=\tfrac12\|P-Q\|_1.
\end{equation}
\end{definition}

\begin{definition}[Prefix oracles \citep{ptxz}]\label{def:oracle}
A query specifies either law and any prefix shorter than $n$. An impossible prefix on that side returns a null marker. For a requested conditional distribution $p$, \textbf{Exact Logit} ($\mathrm E$) returns $p$, \textbf{Sampling} ($\mathrm S$) one token of law $p$, and \textbf{Noisy Logit} ($\mathrm N$) a probability vector $\widehat p$ with
\begin{equation}\label{eq:noise}
 \E\widehat p=p,\qquad
 \sum_{a:p(a)>0}\frac{\Var(\widehat p(a))}{p(a)}\le\sigma^2.
\end{equation}
Given the past and request, the reply is fresh from a law fixed for that side and prefix. Write $\mathcal O_I(P,Q)$ for all such mechanisms at interface $I$, with known bound $\sigma^2$ for $\mathrm N$.
\end{definition}

Zero entries stay zero almost surely. As $\widehat p(a)^2\le\widehat p(a)$, the sum is at most $|\supp p|-1$. Thus $0\le\sigma^2\le K-1$ suffices. The rates also hold with admissible fixed extensions at impossible prefixes included in the worst case (Appendix~\ref{app:models}).

\begin{definition}[Minimax queries]\label{def:minimax}
The algorithm knows the interface $I$, parameters $n,K,m$, error tolerance $\e$, failure tolerance $\delta$ and, for noisy access, $\sigma^2$. An adaptive algorithm $\mathcal A$ measurably chooses each query or its final estimate $\widehat D_{\mathcal A}$ from a private seed $s$ and the history. Write $N_{\mathcal A}(s,y)$ for all calls on replies $y$ from both sides, including retries, with nontermination costing infinity. Set
\[
 \Pi_B=\{\mathcal A:\sup_{s,y}N_{\mathcal A}(s,y)\le B\}.
\]
The supremum includes every seed and every reply sequence of the specified interface, even exceptional runs. For $0<\e,\delta<1/2$, abbreviate $B_I^*(n,K,m,\e,\delta)$ for $I=\mathrm E,\mathrm S$ and $\BN(n,K,m,\e,\sigma^2,\delta)$ by $B_I^*(\delta)$. Over the seed and replies define
\begin{equation}\label{eq:minimax}
\begin{aligned}
&B_I^*(\delta)=\min\big\{B\in\mathbb Z_{\ge0}:\ \exists\,\mathcal A\in\Pi_B,\\
&\quad\sup_{\substack{P,Q\in\mathcal C_{n,K,m}\\ O\in\mathcal O_I(P,Q)}}
 \Pr_{\mathcal A,O}(|\widehat D_{\mathcal A}-\tv(P,Q)|>\e)\le\delta\big\},
\end{aligned}
\end{equation}
with $\min\varnothing=\infty$ and $B_I^*=B_I^*(1/3)$.
\end{definition}
Rate subscripts indicate allowed constant dependence. All bounds are uniform in $m\ge K$.

\begin{remark}[Confidence]\label{rem:confidence}
For $\delta\le1/3$, monotonicity and the median of independent estimates give $B_I^*\le B_I^*(\delta)\le(2\lceil9\log(1/\delta)\rceil+1)B_I^*$. Fixed success probabilities in $(1/2,1)$ give equivalent rates. The overhead need not be optimal.
\end{remark}

\begin{proposition}[Oracle comparison]\label{prop:compare}
We have $\BE\le\BN\le\BS$ with equality on the left at $\sigma^2=0$ and on the right at $K-1$. For $\sigma^2>0$, $\BS\le\lceil(K-1)/\sigma^2\rceil\BN$.
\end{proposition}
A token drawn from a fresh unbiased vector has the correct law. Conversely, empirical frequencies from $k$ draws have expected chi-square error at most $(K-1)/k$ \citep{ptxz}. The simulation overhead is bounded at fixed $K$ and fixed positive noise but diverges as noise vanishes (Appendix~\ref{app:models}).

\section{The Length Cost of Sampling}\label{sec:results}
Given both rows along a sampled path, \citet{ptxz} estimate $\E_{X\sim P}(1-Q(X)/P(X))_+=\tv(P,Q)$ in $O(n/\e^2)$ queries. Caching each pair of rows once charges at most $K^j$ prefixes at depth $j$. Conversely, an initial segment can select among independent subtrees, each hiding a change at an unknown position (Appendix~\ref{app:cache}).

\begin{proposition}[Exact access at finite depth]\label{prop:exact}
For all $n\ge1$, $m\ge K\ge2$ and $0<\e<1/2$, with absolute constants,
\begin{equation}\label{eq:exact}
 \BE=\Theta\!\left(\sum_{j=0}^{n-1}\min\{K^j,\e^{-2}\}\right).
\end{equation}
For each fixed $0<\e<1/2$ we have $\BE=\Theta_\e(n)$.
\end{proposition}
For $\e^{-2}\ge K^{n-1}$ the bound saturates at the full tree. With samples, deciding which rows to revisit already costs extra at fixed accuracy.

\begin{theorem}[Fixed accuracy]\label{th:length}
Fix $0<\e<1/2$. For all $n\ge1$, $m\ge K\ge2$ and $0\le\sigma^2\le K-1$,
\begin{align*}
 \BS&=\Theta_{K,\e}(n\log(en)),\\
 \BN&=\Theta_{K,\e}\!\big(n[1+\min(1,\sigma^2)\log(en)]\big).
\end{align*}
The lower bounds hold even for binary product laws. For $0\le\sigma^2\le1$ the noisy rate holds with constants depending only on $\e$.
\end{theorem}

\begin{remark}[Linear cost]\label{rem:linear}
At fixed accuracy as $n\to\infty$, $\BN=\Theta(n)$ if and only if $\sigma^2\log(en)=O(1)$, even for growing $K$. Necessity uses binary rows. Sufficiency uses the uniform result for $\sigma^2\le1$.
\end{remark}

\paragraph{A survival estimator.}
The proof of Theorem~\ref{th:length} needs no high-accuracy machinery. A finite linear combination of affinities $A_s=\sum_xP(x)^sQ(x)^{1-s}$, $0<s<1$, approximates $1-\tv$ uniformly at any fixed accuracy. To realize $A_s$ as a survival probability, advance with token $i$ with mass $p_i^s q_i^{1-s}$ and kill the path otherwise. Propose from $r=sp+(1-s)q$. Given $i$, the desired killing probability $1-p_i^sq_i^{1-s}/r_i$ is a convex loss of $sp_i/r_i$ with zero value and slope at $s$.

Appendix~\ref{app:fixed} smooths the endpoints and decomposes the loss into one-sided linear losses. For a sampled threshold, a uniform barrier and the cyclic identity
$\E(\min_{1\le j\le k}S_j)_+=\E(S_k)_+/k$
for partial sums of i.i.d.\ increments let us stop early. The increments are signed linear contrasts of fresh row entries. An early crossing certifies continuation. Selection of the proposed token size-biases the first pair. The threshold and barrier probabilities exactly cancel this bias, leaving the positive part of the empirical mean. A curvature bound then charges the walk according to the row variance. The probability of requesting pair $k+1$ is at most
\[
 \underbrace{1-\sum_i p_i^s q_i^{1-s}}_{\text{ideal killing probability}}
       +O_\e(\sigma^2/k).
\]
Call the first term $h_j$ at step $j$. Choose a tolerance $\eta\in(0,1/2)$ to make the combined affinity error at most $\e/2$. The row limit is of order $1+n\sigma^2$. The actual kill probability is at least $(1-\eta)h_j$ and the transition can be coupled to the ideal one with error at most $\eta h_j+\eta/n$. Since the path dies at most once, $\E\sum_{j\ {\rm reached}}h_j\le1/(1-\eta)$. Thus total error is $O(\eta)$ while the second cost term sums harmonically. A single cap converts total expected cost to a hard budget. Token replies act as point masses.

\paragraph{The cost of an unknown scale.}
At fixed accuracy we hide a product alternative among fair binary rows. Spread squared biases $z$ over $J$ geometric scales, $J$ of order $\log(en)$. A position carries scale $z$ with probability proportional to $1/(nJz)$. Resolving it takes order $1/z$ visits, but the same early observations serve many scales. To account for this reuse, Lemma~\ref{ph:delay} simulates fair signs until it must learn a hidden bit selecting the alternative. At one position the prior mass of scales that trigger disclosure is controlled by the squared maximum of a fair walk divided by $nJ$. A stopped maximal inequality thus charges at most $O_\e(B/(nJ))$ expected disclosures to the entire adaptive record, with vanishing simulation error at this budget scale.

\section{The Joint Cost of Length and Accuracy}\label{sec:accuracy}
Theorem~\ref{th:length} leaves the cost of better accuracy inside its constants. We give two guarantees, distinguishing a long sequence from the full range of lengths.

\begin{theorem}[Sampling at variable accuracy]\label{th:accuracy}
Fix $K\ge2$. For all sufficiently small $\e>0$ and $n\ge e^{1/\e}$,
\begin{equation}\label{eq:long}
 n\log(en)e^{c/\e}\le\BS\le n\log(en)e^{C/\e}
\end{equation}
for constants $0<c<C$ depending at most on $K$. The upper bound holds at every length. For all $n\ge1$,
\begin{equation}\label{eq:jointS}
 \log\left(1+\frac{\e^2\BS}{n\log(en)}\right)
 =\Theta_K\!\left(\min\{\log(en),1/\e\}\right).
\end{equation}
The lower bounds need only two tokens.
\end{theorem}

\begin{remark}[Multiplication is necessary]\label{rem:multiply}
An upper bound $n[G(\e)\log(en)+F(\e)]$ with finite $F$ forces $G(\e)\ge e^{c/\e}$ by letting $n$ grow at fixed small $\e$. Equation~\eqref{eq:long} matches the order of the exponent. Equation~\eqref{eq:jointS} matches the order of a normalized logarithm. Neither specifies the sharp exponential constant.
\end{remark}

For small errors Appendices~\ref{app:variance} and~\ref{app:hidden} give sharper bounds. Equation~\eqref{eq:poly} holds for all $n,\e$, and \eqref{eq:small} when $\e\log(en)$ is below an absolute positive constant.
\begin{align}
 \BS&=O_K\!\left(\frac{n^2}{\e^2}[1+\min\{n,\log(1/\e)\}]\right),\label{eq:poly}\\
 \BS&=\Omega\!\left(\frac{n^2}{\e^2\log(en)}
 \left[1+\min\left\{n,\log\frac1{\e\log(en)}\right\}\right]\right).\label{eq:small}
\end{align}
At polynomial accuracy these bounds differ by one logarithm.
Here the extra power of $n$ comes from a different pair of arguments.
The upper bound evaluates length-$n$ paths with order $n$ replies
per position at the base scale. For the lower bound, two trees hide
a shared residual. Summed over signal scales, the normalized
information per call is $O(n^{-2})$ at fixed positive noise. Section~\ref{sec:recover}
explains both mechanisms via the noisy oracle at constant variance.

\begin{corollary}[Polynomial accuracy]\label{cor:powers}
For fixed $K$ and every fixed $p>0$, if $\e=n^{-p}$ and $n\to\infty$,
\[
 \Omega_p(n^{2+2p})\le\BS\le O_{K,p}(n^{2+2p}\log(en)).
\]
In particular $\log\BS/\log n\to2+2p$.
\end{corollary}

\subsection{Hiding a Likelihood Tie}
We start with the long-sequence bound \eqref{eq:long}.
On common paths write $y(x)=\tfrac12\log(P(x)/Q(x))$. Then
\begin{equation}\label{eq:corner}
 1-\tv(P,Q)=\sum_{x:P(x)Q(x)>0}
       \sqrt{P(x)Q(x)}\,e^{-|y(x)|}.
\end{equation}
Local changes of evidence can cancel even on products. Dependence lets the suffix respond selectively to the accumulated evidence. For instance, take two signs of mean $\gamma$ under $P$ and $-\gamma$ under $Q$, independently, $0<\gamma<1$. Give a third sign the same biases after equal signs, and otherwise make it fair. A lead of two increments cannot be reversed by one more, so TV remains $\gamma$. Activating the third sign after opposite signs instead breaks ties of common mass $(1-\gamma^2)/2$ and adds $\gamma(1-\gamma^2)/2$ to TV. Both rules activate equally often under uniform prefixes. Appendix~\ref{app:select} extends this example to 64 bits with identical squared Hellinger distance but different TV.

\paragraph{A hidden dependence.}
In Appendix~\ref{app:phase} the first $N=\lfloor n/3\rfloor$ signs select a depth-$N$ tree. At leaf $v$ a bit selects a fair or weakly biased suffix. Its probability of zero is $1/2\pm\cos(\omega y_v)/4$, with $y_v$ the evidence so far. The priors differ only in this sign. Under averaged geometric mass the evidence is Gaussian. Modulation shifts its transform to $\pm\omega$, where suffix biases of total expected squared size $\asymp\omega^{-2}$ change the transform by a constant. A unit band there contributes order $\omega^{-2}$ by the Fourier weight below. Other bands cannot offset it since the shifted Gaussian densities and the suffix transform deficit are nonnegative. Averaging independent trees gives concentration. Take $\omega^2$ proportional to $1/\e$.

\paragraph{Contraction under adaptive queries.}
An ancestor contributes opposite increments to its two children. Even if queried last, its observations can be grouped in the likelihood of a fixed complete record. Let $Z$ have the prior law of the angle increment reweighted by the likelihood factors at this node alone. For smooth periodic child log likelihoods $f,g$ the parent log likelihood up to a constant is
\[
 L(x)=\log\E\exp\{f(x+Z)+g(x-Z)\}.
\]
Averaging each branch separately would break this identity. For the half-chord metric $|\sin((x-x')/2)|$, if $Z$ has positive smooth density $e^{-\Psi}$ on $\mathbb R$ with $0\le \Psi''\le\beta^{-2}$ and $0<\beta\le1$, Lemma~\ref{ph:contraction} gives, for $\lambda=e^{-\beta^2/16}$,
\[
 \Lip_\circ L\le\lambda\Lip_\circ f+(\lambda+2)\Lip_\circ g.
\]
Here $\Lip_\circ$ uses this metric. With $k$ queries at a node take $\beta=\omega/\sqrt{N+k}$. A subdensity mixing Gaussians lies pointwise between $e^{-\Psi}/\sqrt2$ and $e^{-\Psi}$, so its share survives tilting. Fixing one child moves the other at twice the speed. The penalty disappears on taking cube roots since $\lambda s^3+(\lambda+2)t^3\le\lambda(s+t)^3$ for $s\ge t\ge0$.

For $B\le n\log(en)e^{c/\e}$, small $c$ and $n\ge e^{1/\e}$, $B\le N^2/2$ and $\sum_{\rm path}1/(N+k)\ge2/3$. Iteration costs $O(e^{-\omega^2/72})$ in record TV per revealed bit on average. Delayed disclosure bounds the expected number of reads, so the TV between records is at most
\[
 o(1)+O(e^{-\omega^2/72})\,\frac B{\omega^2 n\log(en)} .
\]
The first term is simulation error. Thus both costs multiply.

\subsection{Predicting the Resolution Needed at a Tie}\label{sec:predict}
Fourier inversion writes the kernel in \eqref{eq:corner} as
\[
 e^{-|y|}=\int_{\mathbb R}\frac{e^{i\omega y}}{\pi(1+\omega^2)}\,d\omega .
\]
Truncating smoothly at frequency $T$ of order $1/\e$ resolves even an exact tie. But recovering frequency $T$ from evidence with constant residual variance can cost $\exp(O(T^2))$. We instead predict the evidence and choose the resolution from the residual risk. High resolution matters most near zero.

\paragraph{The unobserved part.}
At each step choose a side uniformly and independently. For the proposed token let $d$ be the difference of the two row probabilities divided by their sum. The geometric factor relative to this proposal is $\sqrt{1-d^2}$ and surviving evidence increments are $\atanh d$. Repeating the proposal until a match gives a side sign of mean $d$. Stopped walks use these signs to approximate survival and mark appreciable biases. A block ends at a mark or death, with a forced final mark. Its marked increment is estimated by a clipped inverse hyperbolic tangent of a fresh sign average, $H_j$. Replace earlier increments in block $j$ by the hidden sum $D_j$ of their biases. Using $\bar y=\sum_j(H_j+D_j)$ in this experiment changes overlap by $O(T^{-4})$ (Lemma~\ref{su:path}).

\paragraph{Predicting and correcting.}
A rule predicts $D_j$ by $c_j$ from the visible block record. Its error $X_j=D_j-c_j$ is hidden. Set $X_j=0$ on death. Given the entrance and rule, a real tilt $|s|\le T^2$ produces a record and a weight $R_s\ge0$ with
\[
 \E_s^{\rm prop}[R_s\phi]=\E_0[I_j e^{sX_j}\phi]
\]
for every bounded record function $\phi$, excluding private weights. Here $\E_0$ uses the base experiment and $I_j$ indicates survival. For $1+sd+s^2d^2$, averaging products over distinct pairs gives unbiased squares. Using $4T^4+2$ signs keeps the full estimate positive. Rejection with this score tilts the token law. Adjusting the marking probability supplies the exponential correction (Lemma~\ref{su:proposal}). Differences at zero with $\phi=1$ estimate both moments. Pilots select the least estimated second moment, save the mean estimate $\widehat\mu_j$ and redraw the block and auxiliary data \citep[cf.][]{rainforth}.

\paragraph{The cost of a frequency.}
Let $V_j$ sum the selected second moment estimates through block $j$ and $V$ be the final sum. Choose the smoothing width $h>0$ by $Th^2=2\max\{1/T,V\}$. Keeping $|\omega|\le1/h$ forces $\omega^2 V\le T/2$. As $V$ grows, crossing this limit permits immediate stopping. Write $\bar y=Y+U$ with $Y=\sum_j(H_j+c_j+\widehat\mu_j)$ observed. With $A_\omega$ combining survival, smooth cutoff and $(1+\omega^2)^{-1}$, we need $F(i\omega)$ for
\[
 F(z)=\E_0[A_\omega e^{i\omega Y+zU}].
\]

Iterate the tilt identity at real nodes, selecting one successor in proportion to centered weights and multiplying by the batch mean. The two normalizations cancel. The risk limit gives $|F(z)|\le2e^{8T}$ on $|z|=4|\omega|\le T^2$ and second moments at most $2e^T$ at the real nodes. Sampling one of $O(T)$ real interpolation nodes per trial suffices, with $e^{O(T)}$ trials.

\paragraph{Where accuracy matters.}
The coarse layer always predicts zero. Put $b^2$ equal to one plus its estimated risk sum and $\omega_0=\sqrt{T/2}$. For a smooth density $k(x)\asymp(1+x^2)^{-1}$ with transform supported on $[-1,1]$, forecast
\[
 M_j(x)=\E_0[\1_{\rm live}\,k((x+\omega_0\bar y)/b)\mid
                    \mathcal H_j],
\]
given the history $\mathcal H_j$ through block $j$, counting only completed live paths. Write $W$ for the terminal value at $x=0$. Unknown past evidence translates this curve. Given a trial shift, its suffix part is estimable by a coarse integral up to frequency $\omega_0$. Fine pilots try a grid of shifts and balances. Each rule chooses $c_j$ after the block to restore the previous balance, a weighted left-right mass difference divided by local mass.

The zero rule also competes, so $V\le b^2$ except on rare failures. Since $h\le b/\omega_0$, smoothing then costs $O(h/(1+(\bar y/h)^2))=O(Wh)$ on live paths. To show $\E_0[Wh]=O(1/T)$ it suffices to bound $\E_0[W\sqrt V]$ by $O(T^{-1/2})$. Use radius $\sqrt{1+\omega_0^2 V_{j-1}}$ before block $j$, with $V_0=0$. At fixed radius the squared imbalance divided by mass is convex. Its expected gain pays for changes of balance by the martingale property. A prediction error shifts mass across the window center in proportion to the density there. This links balance changes to squared error near ties and hence to growth of the radius weighted by $W$. Moving the edges costs only a constant in total. At each location the window weights have bounded variation in the radius, and all changes can be integrated against the same terminal curve of bounded expected mass (Lemmas~\ref{su:changes}--\ref{su:weighted}).

A cap polynomial in $T$ bounds blocks and pilot calls per outer trial independently of length. Each coarse integral costs $Kn\log(en)e^{O(T)}$ in expectation and uses no further forecasts. Multiplying by the outer trial count keeps a single exponential and a single length factor.

\subsection{Three Ways to Avoid the Exponential Cost}\label{sec:contrast}
Let $B_{\rm prod}^*$ restrict $\BS$ to products of unknown, possibly different marginals. Let $\BT$ be the minimum hard sampling budget to test equality of general laws against $\tv\ge\e$ with both errors at most $1/3$.
Write $B_{H^2}^*$ for the sampling budget in Definition~\ref{def:minimax} with TV replaced by squared Hellinger distance
\[
 H^2(P,Q)=1-\sum_x\sqrt{P(x)Q(x)}=\tfrac12\mathsf{Hel}^2(P,Q),
\]
where $\mathsf{Hel}$ denotes the unnormalized $L^2$ distance between square roots of densities throughout.
\begin{proposition}[Structure, task and distance]\label{prop:contrasts}
For all $m\ge K\ge2$, $n\ge1$ and sufficiently small $\e>0$, put $d_\e=(n-2\log_K(1/\e))_+$. Then
\begin{align*}
 B_{\rm prod}^*&=\Omega(n\log(en)/\e^2),\\
 B_{\rm prod}^*&=O\!\left(\frac{Kn}{\e^2}\log(en/\e)\log^2(e/\e)\right),\\
 \BT&=\Theta_K(n\log(en)/\e^2),\\
 B_{H^2}^*&=\Theta_K\!\left(\frac{n+d_\e\log(e+d_\e)}{\e^2}\right).
\end{align*}
\end{proposition}
\begin{remark}[A polynomial separation]\label{rem:contrasts}
For fixed $K\ge2$, $p>0$ and $\e=n^{-p}$, all three budgets are $n^{1+2p+o(1)}$. General estimation costs a factor $n^{1+o(1)}$ more. Product bounds match in the accuracy power with logarithms open. Explicit marginals \citep{anand} and constant-factor proxies \citep{avital} give different problems.
\end{remark}

\paragraph{One record per frequency band.}
For products, the transform in \eqref{eq:corner} factors as $\prod_j \phi_j(w)$, where $\phi_j(w)=\E F_w(D_j)$, $D_j$ is the local bias under the equal mixture at coordinate $j$ and
$F_w(d)=\sqrt{1-d^2}\exp(iw\atanh d)$ (zero at the endpoints). A band $[R,2R]$ carries Fourier weight of order $1/R$. Estimating a bias to resolution $1/R$ can cost $R^2$ signs. To cancel these factors in second moment times cost, we must avoid paying separately for every frequency.

The squared modulus of $\phi_j$ compares two independent tokens. Its decay depends on their phase difference. With an independent copy $D'_j$ measure spread by
\[
 m_j=\E\min\{1,R^2(D_j-D'_j)^2\},\qquad M=\sum_j m_j.
\]
A common token may rotate the phase almost deterministically while a rare opposite bias keeps $\E D_j=0$. Measuring from zero would mistake rotation for dispersion.

For example, a bias equal to $1/R$ with probability $R/(R+1)$ and $-1$ otherwise has $m_j\le 2/R$ but $\E\min(1,R^2D_j^2)=1$. We use the zero mean to infer the common bias from the contribution of far tokens, selected by a smooth cutoff. Substitution of a noisy center would accumulate errors over $n$ factors. Instead we estimate the Taylor remainder near it, switch to direct differences far away, and subtract a fresh estimate of the far linear term. The resulting function is unbiased even given the center data and has variance $O(m_j+1/n)$ after averaging over the pilot and including a fallback for extreme centers (Lemma~\ref{lem:anchor}).

For $w$ uniform on the band and $D(w)=\sum_j(1-|\phi_j(w)|^2)$ the key dispersion bound is
\[
 \E_w e^{-D(w)/2}\le C/\sqrt{1+M}.
\]
A screening pilot selects an integer $S_R\in[1,n+1]$ of order $1+M$ on success. Average $S_R$ fresh functions per coordinate, multiply, then evaluate the \emph{same} product at $S_R$ independent uniform frequencies. The values are correlated. On a successful screen each second moment is $O(e^{-D(w)})$. Cauchy--Schwarz bounds the cross moment by a constant times $e^{-D(w)/2}e^{-D(w')/2}$. Averaging over the independent frequencies bounds the off-diagonal moment by $O(1/(1+M))$ before Fourier weighting, even with resonances. For the weighted band estimate $Y_R$ on good screens,
\[
 \E[Y_R^2\mid\text{screen}]=O\big(1/(R^2S_R)\big)
\]
at expected cost $O(KnR^2 S_R\log(enR))$. Both $R^2$ and the reuse count $S_R$ cancel. The cost bound holds for every screen, permitting a common cap (Appendix~\ref{app:reuse}).

\paragraph{Testing.}
Choose a fresh fair side per step, replacing null replies by token one. Biases $d_i$ are martingale differences. Davis' inequality bounds TV by $11\E\min\{1,\sqrt{\sum_i d_i^2}\}$. A randomized resolution test detects this energy without estimating the sign of the sum. It rejects on budget exhaustion, so only null cost needs control (Appendix~\ref{app:test}).

\paragraph{Changing the distance.}
Squared Hellinger drops $e^{-|y|}$ from \eqref{eq:corner}. Estimate each affinity factor via $1-\sqrt{1-d^2}=d^2/(1+\sqrt{1-d^2})$. At high accuracy the budget covers up to $2\log_K(1/\e)$ initial levels, less a logarithmic margin. Projecting continuation coefficients orthogonally to the pilot square root gives a telescoping bound on correction variances. The lower bound spends the same depth indexing independent subtrees for concentration. At $d_\e=0$ the linear term alone remains. Only the suffix pays for scale search (Appendix~\ref{app:affinity}).

\section{The Precision of Noisy Probabilities}\label{sec:recover}
A noisy vector lets us sample one token, but also carries information about tokens we did not see. Retaining this information can restore the cost of exact access. The obstacle is that even small errors per row accumulate along a path. For fixed $K$, $0<\rho<1$ and small $\e$, require $\e^{-2}\le K^{(1-\rho)n}$, so a positive fraction of levels have room for $\e^{-2}$ prefixes and $\BE=\Theta_\rho(n/\e^2)$.

\begin{theorem}[Accuracy and noise]\label{th:noise}
Fix $K\ge2$, $0<\rho<1$ and $A>0$. For sufficiently small $\e>0$ with $\e^{-2}\le K^{(1-\rho)n}$ the following hold.
For $n\sigma^2\le A$,
\begin{equation}\label{eq:quiet}
 \BN=\Theta_{K,A,\rho}\!\left(\frac n{\e^2}
        [1+n\sigma^2\log(1/\e)]\right).
\end{equation}
For all $0\le\sigma^2\le K-1$,
\begin{equation}\label{eq:jointN}
 \begin{aligned}
 &\log\!\left(1+\frac{\e^2\BN}{n[1+\min(1,\sigma^2)\log(en)]}\right)\\
 &\quad=\Theta_{K,\rho}\!\left(\min\left\{
    \log(e+n\sigma^2\log(1/\e)),\,1/\e\right\}\right).
 \end{aligned}
\end{equation}
\end{theorem}

\begin{corollary}[Matching exact access]\label{cor:threshold}
Fix $K,\rho$ as in Theorem~\ref{th:noise}. Along any sequence with $\e\to0$ and $\e^{-2}\le K^{(1-\rho)n}$,
\[
 \BN=\Theta(\BE)\quad\Longleftrightarrow\quad
 n\sigma^2\log(1/\e)=O(1).
\]
\end{corollary}
\begin{remark}[Two noise thresholds]\label{rem:example}
A bounded cost ratio bounds the left side of \eqref{eq:jointN}, forcing the condition. Sufficiency follows from \eqref{eq:quiet}. At $\sigma^2=1/n$ both costs are linear for fixed error. At $\e=n^{-1/2}$ Exact costs $\Theta(n^2)$ and Noisy $\Theta(n^2\log n)$. For fixed $p>0,d\ge0$, $\e=n^{-p}$ and $\sigma^2=n^{-d}$, the ratio $\BN/\BE$ is $\Theta(1)$ for $d>1$, $\Theta(\log n)$ at $d=1$, and between $\Omega(n^{1-d})$ and $O(n^{1-d}\log n)$ for $d<1$ (constants may depend on $K,p,d$, Appendix~\ref{app:rates}).
\end{remark}

\begin{proposition}[Finite-prefix correction]\label{prop:finite}
Fix $K,A,\rho$ as in Theorem~\ref{th:noise}. For sufficiently small $\e>0$, if $n\sigma^2\le A$ and $\min\{1,n\sigma^2\}/\e^2\le K^{(1-\rho)n}$, then
\begin{equation}\label{eq:finite}
 \BN=\Theta_{K,A,\rho}\!\left(\BE+
 \frac{n^2\sigma^2}{\e^2}\min\{n,\log(1/\e)\}\right).
\end{equation}
\end{proposition}
The depth restriction matters. At $\e=\sigma^2=e^{-n^2}$ the noise criterion alone holds, yet one noisy row can cost $\Omega_K(e^{n^2})$ calls while $\BE=O_K(K^n)$ (Appendix~\ref{app:rates}).

\subsection{A Correction with One Logarithm}
Cache one fresh reply per row on demand. The resulting random laws $\bar P,\bar Q$ have computable likelihoods. Under $\pi=(P+Q+\bar P+\bar Q)/4$ the ideal correction
\[
 \psi(x)=\frac{|P(x)-Q(x)|-|\bar P(x)-\bar Q(x)|}{2\pi(x)}
\]
has mean $\tv(P,Q)-\tv(\bar P,\bar Q)$ given the cache. Multiplying row moment bounds gives $\E \psi^2\le4\min\{1,n\sigma^2\}$ over both cache and path. Thus small noise permits fewer correction paths.

Generation itself biases a noisy row toward the token selected.
We exploit this bias. For true sources average $r=\lceil\max(1,n\sigma^2)\rceil$
fresh replies per step and save all selected probabilities as one column.
A column's product estimates a path mass. Inserting the saved column
at a uniform position biases an ordinary panel in proportion to its
average mass. Dividing by the corresponding mixture removes the bias.
Crucially, splitting columns into four blocks preserves the average
mass exactly. The fine score and the mean of the four coarse
scores thus share a denominator.

Give each distinct string $x$ base size $t_0$ equal to its multiplicity.
Select at most one refinement of size $t_j=4^jt_0$, $1\le j\le J$,
with probability $4^{-j}$, adding its normalized difference $W_j$
times $4^j$ to the base. This equalizes expected costs before checks.
Bounding variances separately can add a second logarithm \citep{ptxz}.
Instead, given cache and strings, Lemma~\ref{va:inserted} gives
\[
 \sum_{j=1}^J t_j\E_\circ W_j^2\le C M(x)V(x)/\pi(x),
 \quad \E_M V\le e n\sigma^2/r .
\]
Here $M=(P+Q)/2$, $\E_\circ$ includes insertion, and $V$ bounds
the variance of one signed column pair normalized by $2M$.
If all panels agree in sign, pass their checks and avoid clipping, the refinement vanishes exactly. Near ties we
suppress intermediate scores unless independent checks agree.
Rare outliers can give even a centered error nearly constant sign.
At troublesome sizes its mean absolute deviation scaled by $\sqrt{t_j}$
must grow geometrically along separated levels (Lemma~\ref{va:weak}).
The second moment limits this growth. Only the cost logarithm remains.

\subsection{Two Trees Sharing a Residual}
Repeated measurements weaken the contraction in Section~\ref{sec:accuracy}. A uniform prefix selects an address with two successive trees, independent across addresses so their average TV concentrates. Give the trees entrance angles $x,t-x$ for uniform $x$ on the circle. Either tree alone hides $t$. Each accumulates evidence and then compensates at a hidden position. Averaging over $x$ convolves their geometric transforms, squaring real Fourier coefficients. With scale $h$ of order $1/\sqrt{\log(e+n\sigma^2)}$, changing $t=0$ to a random sign times $u/h$ increases mean TV by at least order $hu$ for $0<u\le h/4$.

For $\sigma^2>0$ and small $\e\log(e+n\sigma^2)$ in Theorem~\ref{th:noise}, Appendix~\ref{app:hidden} uses exact address rows and empirical binary rows from $M_0=\lceil1/\sigma^2\rceil$ fresh signs. Querying the hidden position activates a dormant leaf with probability $1-e^{-6M_0h^2}$. Until activation fair signs supply a common submeasure of the prior mixture. The active density fills the remainder exactly. Two cuts of the tree let a common translation preserve active suffix angles while the shared-increment contraction handles lightly measured branches. This bounds likelihood curvature up to an activation cap. Stop also at a scale-dependent call limit. On the common support of stopped records, symmetry in $t$ cancels the linear response. Squared Hellinger distance is then $O((u/h)^4)$ times a curvature moment that grows with observation time. A cutoff $b_u$ proportional to $1/u^2$ balances this moment against the probability of truncation. For $\tau$ calls at this address, geometric spacing gives
\[
 \sum_u\big[\min(\tau,b_u)^2/b_u+b_u\1_{\{\tau>b_u\}}\big]=O(\tau).
\]

Let $R_u$ be the local record law mixing the shifts $\pm u/h$ equally, and $R_0$ its null law. Restoring truncated records and summing over the dyadic shifts of Appendix~\ref{app:hidden} gives
\[
 \sum_u u^{-2}\mathsf{Hel}^2(R_0,R_u)
 \le C_\rho(M_0/n^2)\E_{R_0}\tau .
\]
All scales share the null record. For $J$ shifts with TV gaps $\Delta_u\ge32\e$, change prior masses $1/(2J)$ by $\pm4\e/(J\Delta_u)$, leaving the rest at zero. Mean TVs differ by $8\e$. Since $\Delta_u$ is at least of order $hu$, local replay with outside randomness fixed bounds joint relative entropy by $O_\rho(\e^2 M_0 B/(Jh^2n^2))$ even under interleaving. Thus $B=\Omega_\rho(Jh^2n^2/(M_0\e^2))$, with $J$ of order $1+\log(h^2/\e)$.

For larger $\e\log(e+n\sigma^2)$ apply monotonicity at $n\sigma^2=e^{c_0/\e}$ for small $c_0>0$. When $n\ge e^{1/\e}$ also use $\BN=\Omega_K(\sigma^2\BS)$ and \eqref{eq:long} to recover the length factor in \eqref{eq:jointN}. The upper bound represents each noisy pair by a segment whose length and height are the proposed token's reported mixture mass and bias. Integrating one unit from a length-biased start gives an unbiased step. Charging extra work to deaths preserves the noise savings in both forecast layers (Appendix~\ref{su:quiet}).

\section{Evidence and Limits}\label{sec:evidence}
We first measure the discrepancy that TV detects.
We then hold the statistical output fixed and change when the
estimator stops reading. Finally we allow estimators to differ
and compare both accuracy and cost. A query counts one native
reply on one side, including discarded work. Logical counts
in simulation do not measure inference time.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{agreement.pdf}
\caption{Pythia-160M. Left, TV against a rounded copy or earlier checkpoint. Right, lost agreement ($G$, solid) and recovery by block verification ($G_{\rm rec}$, dashed). Bars show adjusted prompt intervals for differences at 8 and 24. TV and intermediate lengths are descriptive.}
\label{fig:agreement}
\end{figure*}

\subsection{Cancellation in Model Continuations}\label{sec:agreement}
We measure cancellation directly from model probabilities, independently of our sampling estimator. Compare overlap $O=1-\tv$ with agreement under stepwise maximal coupling and acceptance of a full $Q$ draft by block verification targeting $P$ \citep{sunblock}. With $b(\varnothing)=1$ these latter masses are
\begin{equation}\label{eq:three}
\begin{aligned}
 A_{\rm tok}&=\sum_x\prod_i\min\{p_{x_{<i}}(x_i),q_{x_{<i}}(x_i)\},\\
 A_{\rm blk}&=\sum_x b(x),\quad b(ua)=\min\{b(u)p_u(a),Q(ua)\}.
\end{aligned}
\end{equation}
Write $x_{<i}=x_{1:i-1}$. On common paths set $S_i=\log(P(x_{1:i})/Q(x_{1:i}))$ and $S_0=0$. For $O,A_{\rm blk},A_{\rm tok}$ in that order, the masses relative to $P(x)$ are $e^{-z}$ with penalties
\begin{equation}\label{eq:losses}
 (S_n)_+\le \max_{0\le i\le n} S_i\le\sum_i(S_i-S_{i-1})_+ .
\end{equation}
The loss is $G=O-A_{\rm tok}$ and block recovery is $G_{\rm rec}=A_{\rm blk}-A_{\rm tok}$ (Appendix~\ref{app:agreement}).

The target $P$ is final Pythia-160M \citep{pythia}. Draft $Q$ is checkpoint 100,000 or the final model with transformer linear weights rounded on an eight-bit grid and restored to FP32 (RTN8). After choosing both drafts by one-step TV on 24 prompts, we used 64 held-out prompts split evenly between WikiText and GSM8K. We drew 16 paths per side (FP32 model, full softmax, temperature one, EOS retained). We averaged agreement mass divided by path probability under $(P+Q)/2$ over paths then prompts.

At 24 tokens RTN8 has estimated TV $0.14775$ (descriptive 95\% interval $[0.14188,0.15400]$) and overlap $0.85225$. Stepwise agreement is only $0.53654$, a loss of $0.31572$ in agreement $[0.30749,0.32394]$. The block rule recovers $0.23993$ $[0.23361,0.24631]$, or $76.0\%$ of the loss (descriptive interval $[75.2\%,76.8\%]$). Difference intervals use a paired, stratified prompt bootstrap with nominal 95\% family coverage across ten contrasts. For the checkpoint, $G$ falls from $0.24226$ to $0.17262$ between 8 and 24 tokens even as $G/O$ rises from $55.8\%$ to $95.6\%$. Overlap itself is running out (Figure~\ref{fig:agreement}). Checkpoint TV reaches about $0.819$ at 24 tokens. These masses measure agreement, with no timing implication. Cancellation is possible even on products.

\subsection{The Value of Stopping Early}\label{sec:stop}
\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{stopping.pdf}
\caption{The same survival decisions at different costs.
Points compare mean Sampling calls for two schedules on inputs with
half-affinities between $0.69$ and $0.74$. Bars are pointwise 95\%
paired bootstrap intervals over 64 estimates of 192 trials each.
Axes differ between panels. Both schedules share a worst-case cap.}
\label{fig:stop}
\end{figure*}

To isolate stopping in Appendix~\ref{app:cycle}, estimate
$A_{1/2}=\sum_x\sqrt{P(x)Q(x)}$ on binary laws.
At each reached prefix both schedules read one token per side.
Only an activated comparison triggers more queries. One schedule
reads all $t=8n$ pairs there. The other stops as soon as a running
sum falls to a random barrier. Once the minimum reaches the
barrier, no unread observation can reverse the decision. With
shared randomness even the proposed tokens coincide.
Thus the comparison isolates unused observations without an
accuracy tradeoff.

In the original grid the true half-affinities exceeded $0.92$,
so even returning one met the $0.08$ tolerance. Figure~\ref{fig:stop}
uses a second grid away from saturation. At $n=1024$,
stopping costs $2.11$--$2.20$ million calls on average, over
500 times fewer than reading every activated comparison to its
limit. The common cap is $3{,}221{,}225{,}472$. The finite
cutoff and tangent approximation can bias both estimates.
This is one affinity, well short of an end-to-end implementation
of the real-power approximation (Appendix~\ref{app:stop}).

\paragraph{Unknown scales.}
When the residual evidence is hidden, spending equally at every
prefix can also leave some scales poorly measured. In a single-address
scan each of $2N$ rows returns frequencies from $M_0$ draws per
call. With $N=384$, $M_0=3072$, pick one of six amplitudes
$a_j=2^{-j-4}$, $j=1,\ldots,6$, with probability proportional to
$a_j^2$. Query each row $\lceil cN/(M_0a_j^2)\rceil$ times.
For each possible signal compare zero to a random shift
$\pm a_i$, retaining the depth and the event that the estimated
absolute residual reaches $a_i/2$. Divide squared Hellinger information
by $a_i^2$ and expected calls, then take the minimum across $i$.
At $c=16$ this rule
gives $6.30$ times the best point estimate among 13 fixed depths.
At $c=128$ the interval overlaps the fixed-depth envelope
(Appendix~\ref{sec:allocation}). This compares projections per
expected query, without equating hard budgets or observing the
two trees of the lower bound.
\subsection{Estimating TV on Finite Instances}\label{sec:finite}
The paired schedules in Figure~\ref{fig:stop} have identical outputs. For full TV
we instead measure the probability of returning an estimate
within $\e$, the root mean squared error (RMSE) of completed
runs, and mean queries. A run without a valid output is a miss.
Our empirical standard is a simultaneous lower confidence limit
of at least $0.90$ within a specified family of configurations.
This differs from both the minimax success guarantee and the
probability of issuing an incorrect certificate.

\begin{table*}[t]
\centering
\caption{Sampling on a two-regime binary Markov law, $n=192$,
$\e=0.12$, TV $0.53138$. Costs in millions of token queries.
Every row includes $0.885$ million fitting calls and has the
same $25{,}165{,}824$ cap, without fallback. All returned accurate
estimates in 128 of 128 runs (family-adjusted lower limit $0.92575$).
Only rows two and three isolate the validation kernel.}
\label{tab:proxy}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Validation and allocation & Validation & Classification & Total mean & RMSE & Bias\\
\midrule
Quadratic, synchronous, wider & 4.698 & 1.001 & 6.584 & .04328 & +.03768\\
Quadratic, adaptive & 3.109 & 1.180 & 5.173 & .06011 & +.05832\\
Quartic, adaptive & 1.532 & 1.032 & 3.449 & .05825 & +.05640\\
Quartic, synchronous & 2.542 & .848 & 4.275 & .03585 & +.03065\\
Quartic, smaller shift & 3.761 & 1.573 & 6.219 & .01318 & +.00600\\
\bottomrule
\end{tabular*}
\end{table*}

\paragraph{Validating a proposed classifier.}
A cheap model of the conditional probabilities can suggest
which law has larger likelihood. Given its prediction
$h(X)\in\{-1,1\}$ and a fair source label $Y$,
$L_h=\E[Yh(X)]\le\tv(P,Q)$. A fresh sample estimates $L_h$.
We bound the shortfall using the proxy's likelihood margin and
an independent survival test of fit on each side. At local contrast $c=(p-q)/(p+q)$ between true and fitted
token probabilities, we use
\[
 1-\sqrt{1-c^2}\le (c^2+c^4)/2\le c^2 .
\]
The quartic bounds the Hellinger loss more closely. Longer survival
can, however, expose more prefixes. We return a
center within $\e$ of both confidence endpoints, or abstain.
Appendix~\ref{app:proxy} gives the rule, including a safeguard
against reversed predictions added in our audit. It changes
none of the recorded returns. This procedure targets TV directly
and can decline to answer, unlike the minimax estimator.

The two laws in Table~\ref{tab:proxy} swap transitions halfway
through generation. At fixed adaptive scheduling, switching to
the quartic loss reduces mean validation calls by $50.7\%$ and
total calls by $33.3\%$. Against the wider quadratic reference,
synchronous quartic validation reduces mean cost by $35.1\%$ and
RMSE by $17.2\%$, also changing width and stopping details.
Searching longer for a center closer to the empirical score
reduces bias at additional cost.

For context, single-level estimates based on \citet{ptxz}
at $5.904$ and $11.802$ million calls achieved $157/160$ and
$158/160$, with lower limits $0.8983$ and $0.9102$ in a
separate grid. These comparisons describe specific settings.
All five total caps exceed both costs. A trusted structure
can favor a simpler plug-in estimator, and mismatch can force a
costly fallback (Appendix~\ref{app:limits}).

\paragraph{Variance reduction has a price.}
At $n=32$, $\e=0.05$ and $n\sigma^2=1.6$, a noisy reply occasionally
puts all mass on a single token. The three column estimators use
$r=1,4,12$ replies per row within each path column and different
sample allocations. At $481{,}280$, $618{,}496$ and $436{,}224$ mean
calls they hit $106,126,126$ times in 128 runs, respectively.
None clears the adjusted standard. A single-level baseline reaches
$159/160$ with $261{,}120$ calls. Reducing the number of
base corrections saves queries at a loss in accuracy
(Appendix~\ref{app:columns}). These are finite allocations,
without the conservative constants of the worst-case analysis.
The comparisons do not test the product estimator's frequency reuse.

\begin{remark}[The target row matters]\label{rem:layout}
Repeatability does not imply unbiasedness. Sharing a random batch layout across steps can preserve marginal means but violate freshness. Across six Pythia-410M layouts with top-20 truncation, persistent and redrawn laws differ by $0.00822$ in mean two-step TV over 128 prompts (Appendix~\ref{app:layout}).
\end{remark}

\paragraph{Open regimes.}
For fixed $K$, $\e\log n\to z\in(0,\infty)$ and $r_n=\log\BS/\log n$, Appendix~\ref{app:rates} gives, for some $0<c<C$,
\begin{equation}\label{eq:transition}
\begin{aligned}
 1+\min(1,c/z)&\le\liminf r_n\le\limsup r_n\\
 &\le1+\min(1,C/z).
\end{aligned}
\end{equation}
The power is two for small $z$. Its existence for general $z$, sharp logarithms and joint rates for growing $K$ remain open. The experiments establish neither worst-case hardness nor computational efficiency.

\clearpage
\hypertarget{statements}{}
\section*{AI Disclosure Statement}\label{sec:ai}
We used generative AI tools primarily to improve the clarity and readability of our writing. These tools also helped us draft parts of the manuscript, work through mathematical derivations, and write code.

We have reviewed and verified the entire manuscript. We take full responsibility for its content.

\clearpage
\appendix
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\section{Oracle conventions and the exact benchmark}\label{app:models}
Use Definitions~\ref{def:law}--\ref{def:minimax}. Write $[t]=\{1,\ldots,t\}$, $u\prec x$ for strict prefix, $|u|$ for length, $a\wedge b=\min(a,b)$, $\1_E$ for indicators and $\clip_{[a,b]}$ for projection. Set $\kl(U\Vert V)=\int\log(dU/dV)\,dU$ if $U\ll V$, $+\infty$ otherwise. Constants in $\lesssim,\gtrsim,\asymp$ may vary and $\poly(T)$ denotes a fixed polynomial bound.

\hd{Execution}
Simulations forward nulls immediately, ending any batch. Direct algorithms replace them by token one or its point mass. Any fixed extension with the same support and reply constraints also works. The first exit contributes a zero path factor, subsequent rows obey all local bounds, and lower bounds allow identical extensions since reachability agrees across hypotheses.

Inverse sampling with uniforms in $(0,1)$ skips zero masses and gives finite indices even for Poisson counts. Every unbounded retry spends queries. Caps interrupt nested calls before overspending on any history. Common tapes preserve outputs until truncation. Unless specified otherwise, return zero (reject in testing) on truncation, invalid histories or undefined operations.

\hd{Remark~\ref{rem:confidence} and Proposition~\ref{prop:compare}}
Fix inputs and mechanisms. The median of $r$ independent runs (odd $r$, fresh tapes, replies and caches) costs at most $rB$ for budget $B$. If each misses with probability at most $\delta_0<1/2$, Hoeffding bounds majority failure by $e^{-2r(1/2-\delta_0)^2}$. Take $r\ge\log(1/\delta)/(2(1/2-\delta_0)^2)$, using monotonicity or interchanging $\delta,\delta_0$ for the converse.

Exact replies are admissible at every noise level and mandatory almost surely at zero. Sampling a fresh noisy vector gives a correct token. Conversely $h$ fresh tokens give empirical frequencies with expected chi-square error $(|\supp p|-1)/h$ by binomial variances. For $\sigma^2>0$ take $h=\lceil(K-1)/\sigma^2\rceil$, or $\lceil1/\sigma^2\rceil$ for binary rows with point-mass extensions. Each simulation gives the prescribed conditional law given the past, hence the full adaptive record law by induction, at overhead one in both directions between sampling and maximal noise.
\subsection{A common search bound}\label{app:search}
\begin{lemma}[First hits]\label{lem:hits}
There are disjoint groups of $t\ge1$ positions, one marked position per group. Based on the private seed and past observations, each call can inspect at most one position, revealing whether it is marked. Suppose that until a group's first hit, conditional on the seed and all observations, its mark is uniform among its uninspected positions. At any bounded stopping time $\tau$, let $H$ count the groups hit. Then
\[
 \E H\le4\E\tau/t,\qquad
 \E H^2\le 4\E\tau/t+32\E\tau^2/t^2 .
\]
\end{lemma}
\begin{proof}
Pad to the horizon. Let $Y_i$ mark a first hit with fewer than $t/2$ positions previously excluded in its group. Given seed and past, its conditional mean $v_i\le(2/t)\1_{\{i\le\tau\}}$ since the call is predictable. Each remaining first hit costs $t/2$ prior inspections in its own group. Thus
\[
 H\le 2\tau/t+\sum_iY_i\le4\tau/t+\sum_i(Y_i-v_i),\qquad
 \E\Big(\sum_i(Y_i-v_i)\Big)^2=\sum_i\E[v_i(1-v_i)]\le2\E\tau/t
\]
by martingale orthogonality. Take expectations and use $(a+b)^2\le2(a^2+b^2)$.
\end{proof}

\subsection{Finite depth and caching}\label{app:cache}
\hd{Proof of Proposition~\ref{prop:exact}}
Average $(1-Q(X)/P(X))_+$ over $b=\lceil4/\e^2\rceil$ independent $P$ paths, ending $Q$ lookups at the first zero. Mean $\sum_x(P(x)-Q(x))_+=\tv(P,Q)$ and variance at most $1/4$ per score suffice by Chebyshev. Cache both rows and resample tokens. At most $\min(K^i,b)$ prefixes per depth suffice, so cap at $2\sum_{i<n}\min(K^i,b)$ calls.

For the converse set $c=2^{-14}$, $M=\min(K^{n-1},\max\{1,\lfloor c/\e^2\rfloor\})$, $d=\lceil\log_K M\rceil$, $t=n-d$. Both laws choose uniformly among $M$ public depth-$d$ addresses over $[K]$. Independently in each address $b$ hide a uniform $J_b\in[t]$ and an independent fair bit $Z_b$. Suffix bits are independent given the address, with heads probability $\gamma=(1-2\e)/4$ on both sides except that $P$ uses $1-\gamma$ at $J_b$ if $Z_b=1$. All suffixes have full binary support and
\[
 \tv(P,Q)=\frac{1-2\gamma}{M}\sum_{b=1}^M Z_b,\qquad
 1-2\gamma=\tfrac12+\e>2\e .
\]
Reveal a hit flag on any suffix inspection on either side and $Z_b$ on a hit. This simulates both exact oracles. Given the seed, actions and stopping follow from earlier replies, so a complete record imposes only the reported constraints. Thus unhit locations remain uniform among uninspected positions and unread bits remain independent and fair.

By Lemma~\ref{lem:hits} the probability of hitting more than $M/2$ addresses is at most $8B/(tM)$. Otherwise $r\ge M/2$ bits remain. An interval of radius $\e$ allows at most $1+4M\e$ integer counts, each of probability at most $\min(1/2,1/\sqrt r)$ by the central binomial bound. For $M<16$ it admits at most one count by $1-2\gamma>2\e$ if $M=1$ and $4M\e\le4\sqrt{cM}<1$ otherwise. For $M\ge16$ conditional success is at most $(1+4M\e)\sqrt{2/M}\le1/\sqrt8+4\sqrt{2c}<1/2$. Thus $2/3\le1/2+8B/(tM)$. The first $d$ summands of \eqref{eq:exact} sum to at most $2M$, and each later one is at most $2M/c$ by the choice of $M$. This proves the uniform lower bound. At fixed accuracy the sum lies between $n$ and $n/\e^2$.

\section{Estimation at fixed accuracy}\label{app:fixed}
We prove Theorem~\ref{th:length} through Section~\ref{app:binary}. Section~\ref{app:square} supplies a tool for Appendices~\ref{app:single} and~\ref{app:contrasts}.

\subsection{From real powers to a stopped experiment}\label{app:cycle}
\begin{lemma}[Uniform approximation by real powers]\label{lem:real}
For every $\xi>0$, finitely many exponents $s\in(0,1)$ and real weights $\lambda_s$ give, simultaneously for all finite laws,
\begin{equation}\label{eq:real}
 \left|1-\tv(P,Q)-\sum_s\lambda_s A_s\right|\le\xi,
 \qquad A_s=\sum_xP(x)^sQ(x)^{1-s}.
\end{equation}
\end{lemma}
\begin{proof}
On common support let $y=\tfrac12\log(P(x)/Q(x))$, $g_z(y)=e^{zy}\sech y$. Relative to $(P+Q)/2$ the integrands are $e^{-|y|}\sech y$ and $g_{2s-1}(y)$, both zero on singular parts. Fourier inversion (integrate on each half-line) gives
\begin{equation}\label{eq:fourier}
 e^{-|y|}=\int_{\R}\frac{e^{iwy}}{\pi(1+w^2)}\,dw .
\end{equation}
The map $z\mapsto g_z\in C_0(\R)$ is holomorphic for $|\Re z|<1$ by Taylor expansion in uniform norm, since on $|\Re z|\le b<1$ derivatives of orders $j=1,2$ are bounded by $2|y|^je^{-(1-b)|y|}$. A bounded complex linear functional vanishing on all $g_t$, $-1<t<1$, therefore annihilates every $g_{iw}$ by the identity theorem. Multiplying \eqref{eq:fourier} by $\sech y$ expresses the target as a norm-convergent integral of these functions ($\|g_{iw}\|_\infty\le1$). Hahn--Banach puts it in the closed span. Take real parts and set $s=(1+t)/2$.

Continuity permits rational terms and weights with strict slack. Enumerate these jointly with grid refinements, certifying error by Lipschitz bounds $4$ for $g_t$, $2$ for the target, and tails $2e^{-(1-|t|)|y|}$ ($t=0$ for the target).
\end{proof}
\hd{A cyclic identity}

For i.i.d.\ integrable real increments with partial sums starting at $S_0=0$,
\begin{equation}\label{eq:cycle}
 \E\big(\min_{1\le j\le t} S_j\big)_+=\E(S_t)_+/t .
\end{equation}
Average over cyclic shifts. If $S_t\le0$ each minimum is nonpositive. Otherwise extend by $S_{j+t}=S_j+S_t$ and put $b_j=\inf_{k\ge j}S_k$. Then $b_{j+1}-b_j=(\min_{1\le l\le t}(S_{j+l}-S_j))_+$ since later periods start higher. Sum over a period to get $S_t$.

\hd{Conditional sampling of a convex function}
For each power $s$, start at the empty prefix. At each step query a fresh independent pair of vectors, one per side (represent sampled tokens by point masses). At coordinate $i$ of rows $p,q$ put
\[
 H=s\widehat p_i+(1-s)\widehat q_i,\quad J=s\widehat p_i,\quad
 r_i=\E H,\qquad z_i=\E J/r_i\quad(r_i>0).
\]
Propose $i$ from this mixture, hence with law $r$. Given $i$, the first pair has density $H_1/r_i$ relative to its ordinary law. Use $H_\ell,J_\ell$ at the same coordinate in further ordinary pairs. For convex $f:[0,1]\to[0,1]$ with absolutely continuous derivative and $f(s)=f'(s)=0$, put $\delta_v=1$ for $v\ge s$, $-1$ otherwise. Twice integrating gives $f(x)=\int_0^1(\delta_v(x-v))_+ f''(v)\,dv$.

With $x=J_1/H_1$, append $i$ immediately with probability $1-f(x)$. Otherwise draw $v$ proportionally to the integrand and accumulate $S_j=\delta_v\sum_{\ell\le j}(J_\ell-vH_\ell)$ on demand. Draw $U$ uniformly on $(0,S_1)$, where $S_1>0$. Append $i$ at the first $S_j\le U$. If none by the integer limit $t\ge1$, kill the path and return zero. Return one after $n$ appends.

Conditionally on $i$, the kill probability is
\begin{equation}\label{eq:hinge}
 \kappa_{i,t}=\frac1{tr_i}\E[H_{[t]} f(J_{[t]}/H_{[t]})],
 \qquad H_{[t]}=\sum_{\ell\le t}H_\ell,\quad J_{[t]}=\sum_{\ell\le t}J_\ell,
\end{equation}
using $t$ ordinary pairs and zero at zero denominator. Indeed, relative to ordinary pairs, selection and the draw of $v$ have joint weight
$(H_1/r_i)(\delta_v(x-v))_+ f''(v)=(S_1)_+ f''(v)/r_i$.
Integrating out $U$ replaces $(S_1)_+$ by $(\min_{1\le j\le t}S_j)_+$, including inactive choices. Apply \eqref{eq:cycle} and integrate in $v$.
\subsection{Paying for a row using its total variance}
If $0\le f''\le \Lambda$ almost everywhere, convexity and Taylor's formula imply
\begin{equation}\label{eq:taylor}
 0\le r_i(\kappa_{i,t}-f(z_i))
 \le\frac{\Lambda}{2t}\E\frac{(J_{[t]}-z_iH_{[t]})^2}{H_{[t]}}
 \le \frac{C\Lambda}{t r_i}\big[\Var(J-z_iH)+\Var H\big].
\end{equation}
Indeed, weight by $W=H_{[t]}$ and expand at $z_i$. The linear term vanishes as $X=J_{[t]}-z_i W$ has mean zero. With $h=tr_i$,
$\sqrt{h/W}|X|\le |X|+|h-W|$ since $|X|\le W$ (zero quotient at zero). Squaring and averaging gives $C=1$ by independence over pairs. Independence across sides and $r_i\ge sp_i,(1-s)q_i$ give, omitting zero terms,
\[
 \sum_i\frac{\Var(J-z_iH)+\Var H}{r_i}
 \le 2\sum_i\left(s\frac{\Var\widehat p_i}{p_i}+(1-s)\frac{\Var\widehat q_i}{q_i}\right)\le 2\sigma^2.
\]
For $A_s$ the ideal killing function and its curvature (on $0<x<1$) are
\[
 F_s(x)=1-(x/s)^s((1-x)/(1-s))^{1-s},\quad
 F_s''(x)=\frac{s(1-s)(1-F_s(x))}{x^2(1-x)^2},\quad
 r_i(1-F_s(z_i))=p_i^s q_i^{1-s}.
\]
Its value and slope vanish at $s$. For $0<\eta<1/2$ choose $0<b<\min(s,1-s)$ with $F_s(b),F_s(1-b)\ge1-\eta$. Replace $F_s$ outside $[b,1-b]$ by the respective tangents. They stay above the cutoff values there, so $(1-\eta)F_s\le f\le F_s$ and $\Lambda=\max_{[b,1-b]}F_s''$ depends only on $s,\eta$.

Take $t=\max(1,\lceil 2\Lambda n\sigma^2/\eta\rceil)$. At reached step $j$ put $h_j=\sum_i r_i F_s(z_i)$ and let $I_j$ indicate reaching the step. Then
\[
 \sum_i r_i|\kappa_{i,t}-F_s(z_i)|\le\eta h_j+\eta/n,\qquad
 \sum_i r_i \kappa_{i,t}\ge(1-\eta)h_j,\qquad
 \E\sum_j I_jh_j\le(1-\eta)^{-1}.
\]
The last bound sums expected kill probabilities, since there is at most one kill. Couple both transitions with the same proposal and a common uniform for the kill indicators until disagreement. Ideal survival has probability $A_s$ by multiplication. Summing the first bound along the actual path gives disagreement probability at most $\eta/(1-\eta)+\eta$.

Pair $k+1$ is requested exactly on a kill at limit $k<t$, with probability at most $h_j+\min(1,2\Lambda\sigma^2/k)$ before a reached step. Thus expected calls per trial are at most
\[
 B_s=2n\left(1+\sum_{k=1}^{t-1}\min(1,2\Lambda\sigma^2/k)\right)+\frac{2(t-1)}{1-\eta}
 =O_{s,\eta}\big(n[1+\sigma^2\log(en)]\big)
\]
by splitting at $\sigma^2$, since $t-1\le2\Lambda n\sigma^2/\eta$ and $t/\max(1,\sigma^2)\le1+2\Lambda n/\eta$.

Take $\xi=\e/4$ in \eqref{eq:real}, $W=1+\sum_s|\lambda_s|$, $\eta=\e/(16W)$. For each of $l$ powers average $N=\lceil\log(12l)/(2\eta^2)\rceil$ independent survival indicators. Hoeffding and a union bound give simultaneous accuracy $\eta$ about their means with probability at least $5/6$. Subtract the weighted sum from one for error at most $\xi+4W\eta<\e$. Cap at $\lceil6N\sum_s B_s\rceil$ calls, losing at most $1/6$ by Markov. For sampling take $\sigma^2=K-1$.
\subsection{A common search bound for binary samples}\label{app:binary}
Each of finitely many groups has $L$ positions and one bit. Bit zero gives fair signs. For bit one independently assign each position a persistent type with probabilities
\begin{equation}\label{ph:scales}
 r_j=2^{-4-j}\ge L^{-1/4}\quad(0\le j<J),\qquad
 \pi_j=\frac{\lambda}{LJr_j},\qquad
 \pi_\emptyset=1-\sum_j\pi_j .
\end{equation}
Take all qualifying $j$, so $J\asymp\log(eL)$. For fixed $\lambda>0$ and large $L$, $\pi_\emptyset\ge1/2$ since $\sum_j1/r_j\le2/r_{\min}$, $r_{\min}=r_{J-1}$. The empty type is fair. Type $j$ has mean $\xi d_j$, where $d_j=\tanh\alpha_j$, $\alpha_j=\alpha\sqrt{r_j}$, $0<\alpha\le1$, with persistent independent fair direction $\xi$. Fresh replies allow prescribed sign reversals. Bits and external parameters may have any joint law. Given them, types and directions are independent as specified. Interleaved external replies use only the request, external parameters and fresh randomness.

\begin{lemma}[Delayed disclosure]\label{ph:delay}
A single simulator, given access to the external queries and direct bit reads, serves every joint law of parameters and bits. For any adaptive strategy of budget $B$, let $\mathsf T,\mathsf S$ denote the true and simulated laws of its seed, requests, replies and stopping decision. The simulator forwards the external queries and reads $R$ distinct bits, with
\begin{equation}\label{eq:bin}
 \kl(\mathsf T\Vert\mathsf S)\le\frac{C\lambda^2\alpha^2 B}{L^2J^2r_{\min}},
 \qquad \E_{\rm sim} R\le\frac{C\lambda\alpha^2B}{LJ}.
\end{equation}
\end{lemma}
\begin{proof}
Condition on seed, external parameters and bits for the likelihood calculation. For local sign history $h$ after undoing reversals, of sum $s(h)$, the likelihood relative to fair signs is
$D_{j,\xi}(h)=(\sech\alpha_j)^{|h|}\exp(\xi\alpha_j s(h))$
since sign $y$ has mass $e^{\xi\alpha_j y}/(2\cosh\alpha_j)$. Earlier replies fix all actions including stopping in each compatible record, so these likelihoods factor by position without conditioning on future visit counts.

\hd{Hidden declarations}
Expire $j$ at the first $\alpha_j|s(h)|\ge1$. Through that crossing $D_{j,\xi}\le e^{1+\alpha_j}\le e^{5/4}$ by unit overshoot. For bit one privately declare the true pair upon its expiry. Until declaration only the empty type and unexpired indices $I(h)$ remain possible. Put
\[
 W_h(r)=\pi_\emptyset+
       \tfrac12\sum_{j\in I(h)}\pi_j\sum_{\xi=\pm1}D_{j,\xi}(r),\qquad r=h,hy.
\]
The next reply $y$ has probability $W_h(hy)/(2W_h(h))$, still including types expiring now. Given $y$, declare $(j,\xi)$ with posterior mass
\begin{equation}\label{ph:declare}
 \frac{\1_{\{j\in I(h)\setminus I(hy)\}}\pi_jD_{j,\xi}(hy)}{2 W_h(hy)} .
\end{equation}
Leave the remaining mass undeclared. For bit zero use this same kernel after fair draws until an artificial declaration.

\hd{Simulation}
At every undeclared position give a fair draw and apply \eqref{ph:declare}, even for known bits. On declaration read and cache the bit if needed. Subsequent replies there use the declared pair at bit one and fair signs at zero. Restore reversals for the strategy.

In the augmented records declaration kernels agree given the past and reply. Reply kernels differ only at undeclared bit-one positions where the real mean has magnitude
\[
 \left|\frac{\sum_{j\in I(h)}\pi_j\sum_\xi D_{j,\xi}(h)\xi d_j}{2W_h(h)}\right|
 \le C\sum_j \pi_j\alpha_j\le\frac{C'\lambda\alpha}{LJ\sqrt{r_{\min}}}
\]
by $W_h(h)\ge1/2$, bounded live likelihoods and geometric growth of $r_j^{-1/2}$. Relative entropy to fair is at most the squared mean by chi-square. Pad after stopping, apply the chain rule, average over the common conditioning variables and project to the visible record. This gives \eqref{eq:bin}'s divergence bound with $B$ replaceable by expected true visits to simulated positions.

\hd{Read count}
Under simulation count visits $\tau$ to one position through declaration or termination. Let $M_\tau$ be its maximum absolute partial sum, including initial zero. By \eqref{ph:declare} the declaration probabilities given each new reply sum pathwise to at most
\[
 C\sum_{j:\alpha_j M_\tau\ge1}\pi_j
 \le 2C\lambda\alpha^2 M_\tau^2/(LJ)
\]
since each index expires once and the included $1/r_j$ double up to $\alpha^2M_\tau^2$. In global time add a sign only when this undeclared position is selected. Given the seed, history and simulator coins used so far, the decision precedes a fair draw. The sum is a martingale of terminal second moment $\E_{\rm sim}\tau$, so Doob gives $\E_{\rm sim}M_\tau^2\le4\E_{\rm sim}\tau$. Take expectations and sum over positions. Each read needs a declaration, and $\sum\tau$ is bounded by total simulated visits, at most $B$.
\end{proof}

\hd{Product alternatives}
Take $L=n$ in one group for $P$, with $Q$ fair throughout. Given the environment both are products. Valid binary prefixes access single positions and other replies are public. Couple simulations until the first read. By \eqref{eq:bin} and Pinsker the true record TV between the two bits is at most
\[
 C\lambda\left(\frac{\alpha^2 B}{nJ}
            +\sqrt{\frac{\alpha^2 B}{n^2J^2r_{\min}}}\right)<1/4
\]
for $B\le c_\lambda nJ/\alpha^2$, sufficiently small $c_\lambda$ and large $n$, uniformly in $\alpha$. We use concentration only for target separation.

Under bit one let $V$ sum the selected $r_j$ over positions, using zero for the empty type. Then $\E V=\lambda$ and $\Var V\le(\lambda/J)\sum_j r_j=O(\lambda/J)$. Thus $V\in[\lambda/2,2\lambda]$ with probability at least $0.99$ for large $n$. At type $j$ the squared affinity to fair is $(1+\sqrt{1-d_j^2})/2\le1-d_j^2/4$, and $d_j\ge\alpha\sqrt{r_j}/2$. Hence
\[
 \tv(P,Q)\ge 1-\sum_x\sqrt{P(x)Q(x)}\ge1-\exp(-\alpha^2 V/32).
\]
For fixed $\e<1/2$ take $\alpha=1$ and $\lambda$ so large that $1-e^{-\lambda/64}>2\e$. Rejecting above $\e$ with a valid estimator gives rejection probability gap at least $0.99(2/3)-1/3>1/4$, forcing $B\gtrsim_\e n\log(en)$. For every $n$ the one-address construction in Appendix~\ref{app:cache} ($M=1,t=n$) gives a binary product lower bound even for exact queries, since $2/3\le1/2+4B/n$.

For $\sigma^2>0$ the binary simulation and $1/\lceil1/\sigma^2\rceil\ge\tfrac12\min(1,\sigma^2)$ give $\BN\gtrsim_\e n\log(en)\min(1,\sigma^2)$. Combine with $\BN\ge\BE\gtrsim n$ including at zero noise. The upper bound matches uniformly for $\sigma^2\le1$. Above one use $\BN\le\BS$ at fixed $K$. This proves Theorem~\ref{th:length}.

\hd{Small separations for testing and product estimation}
Set $\lambda=1$, $\alpha=32\e$ for sufficiently small $\e$, and prove separation on the event $1/2\le V\le2$, of probability at least $0.99$ for $n$ above an absolute constant. Under $Q$ absorb the orientations into the independent fair signs $X_b$. Write $c_b$ for the assigned $\alpha_j$ (zero for the empty type). Then $U=\sum_b c_bX_b$ is symmetric, with $h=\E U^2=\alpha^2V$ and $\E U^4=3h^2-2\sum_b c_b^4$. Since $\log\cosh x\le x^2/2$ by integration and $e^x\ge1+x$,
\[
 \tv(P,Q)=\E_Q\left(e^{U-\sum_b\log\cosh c_b}-1\right)_+
 \ge \E(U-h/2)_+\ge\tfrac12(\E|U|-h/2).
\]
Indeed $2\E(U-h/2)_+=\E|U-h/2|-h/2$ and symmetry minimizes absolute loss at zero. By H\"older $\E|U|\ge h^{3/2}/\sqrt{\E U^4}\ge\sqrt{h/3}$. With $V\in[1/2,2]$ the last lower bound on TV is at least $\alpha/(2\sqrt6)-\alpha^2/2>2\e$ for small $\e$.

Thus an equality test or a product estimator thresholded at $\e$ gives the same rejection gap as above, forcing $\Omega(n\log(en)/\e^2)$ calls. At any length, change only the first sign mean under $P$ from zero to $6\e$. The TV is $3\e>2\e$ and per-query relative entropy from null to alternative is at most $-\tfrac12\log(1-36\e^2)=O(\e^2)$ for $\e\le1/12$. The chain rule and Pinsker give $\Omega(\e^{-2})$, sufficient for bounded lengths.
\subsection{A signed square for the accuracy bound}\label{app:square}
For $r=(p+q)/2$ and $r(a)>0$, choose a fair side and draw a token, repeating both choices until $a$ appears. The matched sign of the successful side has mean $d=(p(a)-q(a))/(2r(a))$, independent of the geometric wait of mean $1/r(a)$. Thus a predictable request costs $1/r(a)$ in expectation. A uniform bound of $B$ expected signs per proposed token $a\sim r$ costs at most $1+2KB$ calls including the proposal, since $|\supp r|\le2K$.

More generally let $S_j$ sum i.i.d.\ steps in $[-1,1]$ of mean $d$ and variance $v$. With one independent uniform $U\in(0,1)$ per walk set $Z_t=\pm1$ if $\pm S_j>U$ for all $1\le j\le t$, zero otherwise. Since $|S_1|\le1$, \eqref{eq:cycle} gives $\Pr(Z_t=\pm1)=\E(\min_{1\le j\le t}(\pm S_j))_+=\E(\pm S_t)_+/t$. Thus $\E Z_t=d$ and for an independent copy
\begin{equation}\label{eq:twowalk}
 \E Z_t Z'_t=d^2,\qquad
 d^2\le\Pr(Z_t Z'_t\ne0)=(\E|S_t|/t)^2\le\E S_t^2/t^2=d^2+v/t.
\end{equation}

\begin{lemma}[A nearly nonnegative unbiased square]\label{lem:coin}
For matched signs, $0<\beta<1/4$ and $0<\tau<1/2$, fresh samples suffice to generate $Y\in\{-1,0,1\}$ with
\[
 \E Y=d^2,\qquad \E|Y|\le(1+\beta)d^2+\tau,\qquad
 \E[\text{queries}]\le C\beta^{-1}\log(e/\tau)/r(a).
\]
\end{lemma}
\begin{proof}

We give a single stopping rule for this lemma and Section~\ref{su:quiet}. Use steps $X\in[-1,1]$ of mean $d$ and variance at most $s^2$, $s>0$. For matched signs take $s=1$. Put $L=\lceil8/\tau\rceil$, $k=16/\sqrt\beta$ and let $m_0$ be the least odd integer at least $100\log(8L)$. On a tape independent of both walks choose the first passing time $T<L$, or $L$ if none.
\begin{enumerate}
\item At time one draw $b=|X|$ afresh. Only if $b\ge ks$, take the median of $m_0$ independent estimates of $d$ with error at most $b/8$ each with probability at least $7/8$ given $b$. Pass if its magnitude is at least $b/2$. This branch is impossible for matched signs. Section~\ref{su:quiet} provides the estimates otherwise.
\item At $t=m_0 2^j<L$, $j\ge0$, pass if the median of $m_0$ independent means of $2^j$ fresh steps has magnitude at least $ks/\sqrt{2^j}$.
\end{enumerate}
Each such mean misses by more than $4s/\sqrt{2^j}$ with probability at most $1/16$ by Chebyshev. Hoeffding and a union bound make all medians accurate to the respective tolerances except with probability $p\le L\exp[-2m_0(3/8)^2]\le L^{-3}$. An accurate pass implies $x=|d|\ge3b/8$ or $x\ge(k-4)s/\sqrt{2^j}$, respectively. Either gives $s^2/T\le\beta x^2$. By \eqref{eq:twowalk}, $Y=Z_TZ'_T$ has mean $d^2$ and
\[
 \E|Y|\le d^2+\E[\min(1,s^2)/T]\le(1+\beta)d^2+1/L+p\le(1+\beta)d^2+\tau.
\]

\hd{Work until first death}
Execute checks only while both walks survive. With accurate medians, if $1<T\le m_0$ then $b<ks$ or $x\le5b/8$, hence $x\le ks+2|b-x|$. If $T>m_0$, the last doubling check strictly before $T$ failed at time at least $T/2$, giving $x\le(k+4)s\sqrt{2m_0/T}$. Since $\E(b-x)^2\le s^2$, including $T=1$ gives $\E[Tx^2]\le 1+C m_0 k^2s^2+pL$. Conditional on the tape, each doubling check uses $t$ steps and needs joint survival through $t$. Counting both walks, probe and doubling checks, \eqref{eq:twowalk} bounds the expected step count by
\[
 3+2\sum_{t<T}(x^2+s^2/t)+
 \sum_{j\ge0:\,t=m_0 2^j\le T} t(x^2+s^2/t)
 \lesssim 1+Tx^2+s^2\log(eL),
\]
where the first sum starts at one. Averaging gives $O(1+s^2\beta^{-1}\log(e/\tau))$ steps, excluding the optional confirmation. Convert to queries \emph{after} averaging since a step is requested before its own draw, even if its cost and value are dependent. At $s=1$ each costs $1/r(a)$ in expectation, proving the claim.
\end{proof}

\section{A single exponential in the reciprocal accuracy}\label{app:single}
Fix the input and a sufficiently large integer $T$. For \eqref{eq:long} we estimate the overlap \eqref{eq:corner} to error $O(1/T)$ at expected cost $Kn\log(en)\exp(O(T))$ before capping. We simulate real tilts of block prediction errors, then interpolate twice. The inner integral forecasts near ties with the zero predictor. The outer integral uses these forecasts to resolve the corner of $f(y)=e^{-|y|}$. Section~\ref{su:final} gives the execution order.

\subsection{Survival and blocks}\label{su:blocks}
At each prefix write $p_+,p_-$ for the rows of $P,Q$. On the support of $r$ set
\[
 r=\tfrac12(p_++p_-),\qquad d(a)=\frac{p_+(a)-p_-(a)}{2r(a)},\qquad
 \eta=\E_r d^2,\qquad \E_r d=0 .
\]
A fair side choice followed by a query draws $r$. Repeating both until a match at $a$ gives a sign of mean $d(a)$ at expected cost $1/r(a)$. Use fresh draws throughout, including the signed square $Y$ of Lemma~\ref{lem:coin} with
\[
 \beta=T^{-4},\quad \tau=T^{-4}/n,\quad \E[Y\mid a]=d(a)^2,\quad
 d(a)^2\le\mu(a)=\E[|Y|\mid a]\le(1+\beta)d(a)^2+\tau,\quad \nu=\E_r\mu .
\]
The algorithm needs none of $d,\eta,\mu,\nu$.

\hd{Path law}
At position $i$ draw $a\sim r_i$ at the current prefix and put $d_i=d(a)$. Ideal survival with probability $\sqrt{1-d_i^2}$ gives surviving mass $\sqrt{P(x)Q(x)}$ by multiplication. Then $y=\sum_i\atanh d_i$ is half the log likelihood ratio and the expectation of $f(y)$, zero on death, is the overlap.

Instead, if $|Y|=1$, kill with probability $(1+\sqrt{1-\widetilde d_i^2})^{-1}$ using the average $\widetilde d_i$ of $T^{300}$ new matching signs. Given the symbol and prefix, the kill probability is $\kappa_i=\mu(a)\E[(1+\sqrt{1-\widetilde d_i^2})^{-1}\mid a]$. Since $\E|\sqrt{1-\widetilde d_i^2}-\sqrt{1-d_i^2}|\le\sqrt{2\E|\widetilde d_i-d_i|}\le\sqrt2 T^{-75}$ under this conditioning,
\[
 \kappa_i\ge d_i^2/2,\qquad
 \left|\kappa_i-\frac{d_i^2}{1+\sqrt{1-d_i^2}}\right|\le C T^{-4}d_i^2+\tau .
\]
The fraction is the ideal kill probability. Both tests kill surely at $|d_i|=1$ since then $Y=1$ and $\widetilde d_i=d_i$ almost surely. In either law reach precedes the draw and the expected sum of kill probabilities is at most one, so
\begin{equation}\label{su:death}
 \E\sum_{\rm reached}\eta_i=\E\sum_{\rm reached}d_i^2\le2.
\end{equation}
With common symbols and uniforms for the conditional decisions the chance of disagreement is at most $2CT^{-4}+n\tau=O(T^{-4})$.

\hd{Marks}
Set $\lambda=T^{32}$, $N=T^{36}$ and $\Delta=T^{-11}$. Independently of survival given the prefix and symbol, run two groups of tests with independent $\operatorname{Pois}(\lambda)$ counts. Each test draws $Y$ at the current symbol in group one, at a fresh $r_i$-symbol in group two. Mark if any test is nonzero, retaining only this decision. Force $\pi_n(a)=1$ at the last position. Elsewhere the conditional mark probability satisfies by Poisson thinning
\begin{equation}\label{su:mark}
 \pi_i(a)=1-e^{-\lambda(\mu(a)+\nu)},\quad
 1-\pi_i(a)\le e^{-\lambda(d_i^2+\eta_i)},\quad
 \pi_i(a)\le\lambda[(1+\beta)(d_i^2+\eta_i)+2\tau].
\end{equation}
End a block at the first mark or death inclusive, giving death priority. Stop after $N$ blocks. By \eqref{su:death} the expected uncapped number of reached marks is $O(\lambda)$, so this loses at most $O(\lambda/N)=O(T^{-4})$ in probability.

For a surviving block $j$ ending at $l$, with $\bar d_l$ the average of $T^{300}$ new matching signs, set
\[
 D_j=\sum_{i<l\ {\rm in\ block}\ j}d_i,\qquad
 H_j=\atanh\big(\clip_{[-\tanh L,\tanh L]}(\bar d_l)\big),\qquad L=48\log T .
\]
Set the hidden sum $D_j$ and visible reading $H_j$ to zero on death and on empty blocks padding after death or completion. Let $I_j$ indicate survival of block $j$ (one on padding), $\mathcal F$ denote completion alive by the cap and $\bar y=\sum_{j=1}^N(H_j+D_j)$. Use $\Pr_0,\E_0$ for this implemented base law, also from specified entrances.

\begin{lemma}[Phase error and block tails]\label{su:path}
The base law satisfies
\[
 \big|1-\tv(P,Q)-\E_0[\1_{\mathcal F} f(\bar y)]\big|=O(T^{-4}),
 \qquad \sum_{j=1}^N\E_0D_j^2\le8 .
\]
Uniformly from any entrance, for $D=D_j$ or the bias sum strictly before the first mark ignoring death,
\begin{equation}\label{su:tail}
 \Pr_0(|D|>v)\le2e^{-T^{16}v}\quad(v\ge0),\qquad
 \E_0[e^{20T^2|D|}\1_{\{|D|>\Delta/2\}}]\le e^{-4T^4}.
\end{equation}
\end{lemma}
\begin{proof}
Use ideal survival with the same marks, cap and readings. The unmarked phase error weighted by survival and no mark is bounded by
\[
 \sqrt{1-d^2}\,|\atanh d-d|e^{-\lambda d^2}
 \le C|d|^3e^{-\lambda d^2}\le C d^2/\sqrt\lambda
\]
by Taylor expansion at zero and continuity at the endpoints. At a mark the survival-weighted clipping error is at most $\sup_{v\ge L}(v-L)\sech v\le2e^{-L}$ and the clipped map has Lipschitz constant $\cosh^2 L$. Thus by \eqref{su:death} the expected absolute phase error restricted to surviving completions is at most $C/\sqrt\lambda+N(2T^{-48}+T^{-150}\cosh^2 L)=O(T^{-12})$. Use the unit Lipschitz bound for $f$ and add coupling and cap errors.

In a nonempty base block let $R_i$ indicate reaching $i$ in it and include the last bias $d_l$ even on death in $S=\sum_iR_i d_i$. Given the entrance, predictability and $\E_{r_i}d=0$ give $\E_0 S^2=\E_0\sum_iR_i d_i^2$ by orthogonality. Since $D_j=I_j(S-d_l)$, $\E_0D_j^2\le4\E_0\sum_i R_i d_i^2$. Summing and applying \eqref{su:death} gives eight. Removing the last bias before using orthogonality could select by symbol.

One identity gives both the tail bound and the change of law in Section~\ref{su:simulation}. For real $s$ put
\[
 \Gamma_s(d)=1+sd+s^2d^2,\quad Z_s=\E_r\Gamma_s(d)=1+s^2\eta,\quad
 \rho_s(d)=sd+\log Z_s-\log\Gamma_s(d).
\]
Differentiate $vsd+\log Z_{\sqrt v s}-\log\Gamma_{vs}(d)$ in $v$ and integrate to get
\[
 \rho_s(d)=s^2\int_0^1\left[d^2\frac{v(vsd-1)}{\Gamma_{vs}(d)}
                   +\frac{\eta}{Z_{\sqrt v s}}\right]\,dv\le s^2(d^2+\eta),
\]
since $vsd-1\le\Gamma_{vs}(d)$ and $Z_{\sqrt v s}\ge1$.

Ignore death, using the extensions of Section~\ref{app:models}. For $\gamma=\pm T^{16}$, \eqref{su:mark} and $\gamma^2=\lambda$ give
\[
 (1-\pi_i(a))e^{\gamma d(a)}\le\Gamma_\gamma(d(a))/Z_\gamma .
\]
The right side has row mean one. Thus the exponential of $\gamma$ times the running bias sum, set to zero from the first mark, is a nonnegative supermartingale starting at one. On $|D|>v$ one process exceeds $e^{T^{16}v}$ just before the mark. Use the maximal inequality since that index need not be a stopping time. For $q=20T^2$ tail integration bounds the second expectation by $2(1+q/(T^{16}-q))e^{-(T^{16}-q)\Delta/2}$. Actual blocks use this same sum or zero.
\end{proof}

\subsection{Weighted simulation of one block}\label{su:simulation}
The visible record contains symbols, marks, survival decisions, the terminal reading and auxiliary observations. Given the entrance and basic block data the observations use a kernel common to all tilts, independent of private tests, rejection counts and the weight before prediction. A pre-block observation keeps its entrance law given the block. Exclude those private variables and all weights from the record. Fix a prediction $c$ on this record, $|c|\le\Delta$, zero on death and padding. Put $I=I_j$, $X=D_j-c$.

\begin{lemma}[Real tilt of one block]\label{su:proposal}
For real $|s|\le T^2$, from every entrance one can propose a record with weight $0\le R_s\le CT^4$ satisfying
\begin{equation}\label{su:proposalineq}
 \E_s^{\rm prop}[R_s\phi]=\E_0[I e^{sX}\phi]
\end{equation}
for every bounded measurable complex function $\phi$ of the record. Expected cost is at most $Kn\log(en)\poly(T)$ plus one set of auxiliary observations.
\end{lemma}
\begin{proof}
We incorporate the tilt into continuation probabilities, leaving just one weight at the mark.

\hd{A quadratic proposal}
Draw $a\sim r$ and sum $b_*=4T^4+2$ matching signs there to get $S$. For $x=sS/b_*$ form
\[
 \widehat\Gamma_s=1+x+\frac{s^2(S^2-b_*)}{b_*(b_*-1)}
 =1+x+x^2+\frac{x^2-s^2}{b_*-1}\in[1/2,D_*],\qquad D_*=1+T^2+T^4.
\]
Use $1+x+x^2\ge3/4$, $|x|\le |s|$ and cross terms to see the bounds and $\E[\widehat\Gamma_s\mid a]=\Gamma_s(d)$. Accept with probability $\widehat\Gamma_s/D_*$, retrying the whole draw. Acceptance reweights the joint law by $\widehat\Gamma_s/Z_s$, giving
\[
 \Pr_s^{\rm prop}(a)=r(a)\Gamma_s(d)/Z_s,\quad
 J=1/\widehat\Gamma_s,\quad \E[J\mid a]=1/\Gamma_s(d),\quad \E J=1/Z_s.
\]
Write $J^r_s$ for this reciprocal and $J^a_s$ for the conditional version obtained by retrying at fixed $a$. An unconditional attempt without rejection gives $\widehat Z_s=\widehat\Gamma_s$ of mean $Z_s$.

\hd{Correction}
For uniform $v\in(0,1)$, independent matching sign $S'$ at $a$ and fresh reciprocals given their parameters, put
\[
 \widehat a_s=s^2v(vsS'-1)J^a_{vs},\qquad
 \widehat b_s=s^2J^r_{\sqrt v s}.
\]
Both are bounded in modulus by $2s^2(1+|s|)\le4T^6$. By the integral in Lemma~\ref{su:path},
$d^2\E\widehat a_s+\eta\E\widehat b_s=\rho_s(d)$, also at $d=0$ or $\eta=0$.

Given the accepted $a$ keep its $J$. For $i<n$ repeat the two marking groups with independent $\operatorname{Pois}(2\lambda)$ counts. Each test uses a fresh $L_*=\widehat a_s$ in group one, $\widehat b_s$ in group two, independent of all $Y$'s, the other estimates and $J$ given $a$. Form
\[
 U=1-\tfrac12|Y|+\frac{L_*Y}{2\lambda},\qquad
 p_c=\prod_{\rm tests} U,\qquad k=\sum_{\rm tests}|Y|.
\]
Continue unmarked with probability $p_c$. Otherwise mark with weight
\begin{equation}\label{su:cont}
 J\widehat Z_s\,\frac{1-2^{-k}}{1-p_c}
\end{equation}
using a fresh $\widehat Z_s$. Here $U=1$ on zero tests and $U\in[1/4,3/4]$ otherwise, so marks require $k>0$ and $1-p_c\ge1/4$. At $i=n$ force a mark with weight $J\widehat Z_s$.

Each Poisson product has mean $\exp(2\lambda(\E U-1))$. Since the groups have signed means $d^2,\eta$ and unsigned means $\mu(a),\nu$ for $Y$, at $i<n$
\[
 \E[p_c\mid a]=\exp\{-\lambda(\mu(a)+\nu)+\rho_s(d)\}
 =(1-\pi_i(a))e^{sd}Z_s/\Gamma_s(d).
\]
Thus unmarked mass is $r(a)(1-\pi_i(a))e^{sd}$. Dropping the corrections gives $\E[2^{-k}\mid a]=1-\pi_i(a)$. Mark selection cancels the denominator of \eqref{su:cont}, giving weighted mass
\[
 \frac{r(a)\Gamma_s(d)}{Z_s}\E[J\widehat Z_s(1-2^{-k})\mid a]=r(a)\pi_i(a),
\]
also valid at the forced mark by omitting $1-2^{-k}$. Apply the independent base survival test at every symbol. Use zero weight on death and one on padding. Generate readings and auxiliary observations by their base kernel and multiply the surviving marked weight by $e^{-sc}$. The row identities now multiply to \eqref{su:proposalineq}. The bound follows from $J\le2$, $\widehat Z_s\le D_*$ and $|sc|\le T^2\Delta$.

\hd{Cost}
Use $\E_r[1/r(a)]\le2K$ and $3/(4D_*)\le\Gamma_s/Z_s\le D_*$. The success probability is at least $1/(2D_*)$ in either rejection sampler. Since each retry is decided before the draw, the mean cost is the mean attempt cost divided by that probability. Reciprocals thus cost $\poly(T)/r(a)$ at fixed $a$, $K\poly(T)$ unconditionally. Averaging also over accepted symbols, Lemma~\ref{lem:coin} and $\log(e/\tau)=\log(en)+4\log T$ give $K\log(en)\poly(T)$ per reached row including tests and readings, with at most $n$ rows.
\end{proof}

\subsection{From real weights to Fourier integrals}\label{su:integration}
\hd{Pilot}
At each entrance the visible history specifies $\poly(T)$ rules. Given this entrance, integrating also over a rule's observations, $M_X(s)=\E_0[Ie^{sX}]$ has derivatives $\mu_X=\E_0 X$ and $a_X=\E_0 X^2$ at zero since $X=0$ on death. Put $\xi=T^{-100}$. For each rule average $\xi^{-9}$ independent proposal weights at each $s=0,\pm\xi$. Project
\[
 (\bar R_\xi-\bar R_{-\xi})/(2\xi),\qquad
 (\bar R_\xi-2\bar R_0+\bar R_{-\xi})/\xi^2
\]
onto $[-3\Delta,3\Delta]$ and $[0,6\Delta^2]$ respectively. By \eqref{su:tail} and $|c|\le\Delta$,
\begin{equation}\label{su:Xtail}
 \E_0[e^{10T^2|X|}\1_{\{|X|>2\Delta\}}]\le e^{-2T^4}.
\end{equation}
Thus both targets lie in their intervals and the third and fourth derivatives near zero are uniformly bounded, giving central difference error $O(\xi^2)$. By Hoeffding with range $CT^4$, each $\bar R_s$ misses $M_X(s)$ by more than $\xi^4$ with probability at most $2\exp(-c_1\xi^{-1}T^{-8})$. Otherwise sampling adds $O(\xi^2)$ error. By a union bound at any entrance the pilot is \emph{accurate} (all errors at most $\xi$) except with probability at most $e^{-T^3}$.

Retain the rule of least estimated risk in fixed tie order, its estimated mean $\widehat\mu_j$ and estimated risk $\alpha_j$, called its charge. Run a pilot even for one rule. Redraw all transition data including observations. Padding has zero estimates and no calls.

\hd{Target}
Include pilots and observations in $\E_0$. Start at any boundary with at most $N$ blocks left and a nonnegative initial charge. Fix $0<\mathcal W\le T$ and computable $V=V_{\max}(\omega)\ge0$ with $V\omega^2\le T/2$ on this band. Check that cumulative charge is at most $V$ initially (even for an empty continuation) and after each pilot before drawing its block. Write $E=E(\omega)$ for passing all checks and completing alive. Unchecked base transitions, including pilots and predictions given history, must be independent of frequency and interpolation node. For $|G_\omega|\le1$ computable from frequency and visible terminal history alone, estimate
\begin{equation}\label{su:integrand}
 \frac{1}{2\pi}\int_{-\mathcal W}^{\mathcal W}
 \E_0\left[\1_E G_\omega e^{i\omega\sum_j(H_j+D_j)}\right]d\omega .
\end{equation}
All sums start at the given boundary. Fix $\omega$. On the full base path with checks recorded set $X_j=D_j-c_j$ for the selected prediction on each fresh block and put
\[
 F(z)=\E_0\left[\1_E G_\omega
 e^{i\omega\sum_j(H_j+c_j+\widehat\mu_j)}
 e^{z\sum_j(X_j-\widehat\mu_j)}\right].
\]
The coefficient of $z$ is bounded by $n+4N\Delta$, giving an entire function. At $z=i\omega$ the predictions and estimated means cancel.

\begin{lemma}[A score at one real node]\label{su:node}
For $\Re z=s$, $|s|\le T^2$, a complex score $\mathcal Y_s$ using $\poly(T)$ calls to Lemma~\ref{su:proposal}, charging auxiliary observations separately, satisfies
\begin{equation}\label{su:complex}
 \E\mathcal Y_s=F(s),\qquad \E|\mathcal Y_s|^2\le 2e^{2Vs^2},\qquad |F(z)|\le 2e^{Vs^2}.
\end{equation}
\end{lemma}
\begin{proof}
Stop with zero at any failed check. After each passing pilot draw $T^{100}$ independent proposals for its selected rule, multiplying weights by $e^{-s\widehat\mu_j}$. Save their mean $R_j$ and retain one record proportionally to weight, stopping with zero if all vanish. Given the pilot, resampling \citep{rohrbach} averages the weighted values conditional on the batch. Thus for every bounded record function $\phi$, \eqref{su:proposalineq} gives
\begin{equation}\label{su:batch}
 \E[R_j\phi(\text{selected record})]=\E_0[I_j e^{s(X_j-\widehat\mu_j)}\phi]
\end{equation}
with a dummy record for zero weight. Set $R=\prod_jR_j$ on successful completion, zero otherwise. Return $\mathcal Y_s=R G_\omega e^{i\omega\sum_j(H_j+c_j+\widehat\mu_j)}$ on success, zero otherwise. Only pilot outputs and retained records determine future transitions. Iterating \eqref{su:batch} therefore gives the mean and, omitting phase and multiplier,
\[
 |F(z)|\le\E_0[\1_E e^{s\sum_j(X_j-\widehat\mu_j)}]=\E R .
\]

Given an accurate pilot, $|\mu_X-\widehat\mu_j|\le\xi$ and
$\E_0(X_j-\widehat\mu_j)^2=a_X-\mu_X^2+(\mu_X-\widehat\mu_j)^2\le\alpha_j+2\xi$.
Drop $I_j$ in \eqref{su:batch} for an upper bound at $\phi=1$. On $|X_j|\le2\Delta$ use $e^x\le1+x+x^2$ at $x=s(X_j-\widehat\mu_j)$ since $|x|\le5T^2\Delta<1$. The quadratic is everywhere positive, so \eqref{su:Xtail} gives
\[
 \E R_j\le1+|s|\xi+s^2(\alpha_j+2\xi)+O(e^{-T^4})
 \le e^{s^2\alpha_j}+O(T^4\xi).
\]
Even for inaccurate pilots projection and \eqref{su:Xtail} give $\E R_j\le2$. Centered weights are bounded by $CT^4$, hence conditional batch variance is $O(T^{-92})$. Setting $R_j=0$ on a failed check and averaging over the pilot \emph{without conditioning on passage} gives
\[
 \E[R_j^2 e^{-2s^2\alpha_j}\mid\text{history before pilot}]
 \le1+O(T^{-92}+T^4\xi+e^{-T^3}).
\]
Iteration along the single retained trajectory costs a factor at most $(1+O(T^{-92}))^N\le2$. Since $\sum_j\alpha_j\le V$ on success, $\E R^2\le2e^{2Vs^2}$. Use $|\mathcal Y_s|\le R$ and Cauchy--Schwarz.
\end{proof}

\begin{lemma}[Fourier integral under a charge budget]\label{su:integral}
One can estimate \eqref{su:integrand} to absolute error $\xi^2$ with failure probability at most $e^{-T}$ using $\exp(O(T))$ calls to Lemma~\ref{su:proposal}, charging auxiliary observations separately.
\end{lemma}
\begin{proof}
Interpolate $F(\omega z)$ at $z=i$. This fixes the nodes and coefficients for every frequency, including zero. For $q=32T$ put
\[
 u_l=-1+2l/q\quad(0\le l\le q),\qquad
 p(z)=\prod_{l=0}^q(z-u_l),\qquad a_l=\prod_{k\ne l}\frac{i-u_k}{u_l-u_k}.
\]
On $|z|=4$, \eqref{su:complex} gives $|F(\omega z)|\le2e^{8T}$ since $4|\omega|\le T^2$ and $V\omega^2\le T/2$. Each factor of $p(i)/p(z)$ has modulus at most $2/3$. Taking residues gives
\begin{align*}
 \left|F(i\omega)-\sum_l a_l F(\omega u_l)\right|
 &=\left|\frac1{2\pi i}\int_{|z|=4}
      \frac{F(\omega z)p(i)}{(z-i)p(z)}\,dz\right|\\
 &\le3e^{8T}(2/3)^{q+1}\le e^{-4T}.
\end{align*}
The equally spaced nodes give a convenient sampling law. With $p_l=2^{-q}\binom ql$,
\[
 |a_l|\le\frac{q^q}{l!(q-l)!}=\frac{(2q)^q}{q!}p_l\le(2e)^q p_l .
\]
Draw $\omega$ uniformly on $[-\mathcal W,\mathcal W]$ and independently $l\sim\operatorname{Bin}(q,1/2)$. Use one fresh score $Z=(a_l/p_l)\mathcal Y_{\omega u_l}$. By \eqref{su:complex},
\[
 \E[Z\mid\omega]=\sum_l a_l F(\omega u_l),\qquad
 \E[|Z|^2\mid\omega,l]\le2(2e)^{2q}e^T .
\]
Thus $\mathcal W Z/\pi$ has bias at most $Te^{-4T}/\pi\le\xi^2/2$ and second moment at most $e^{120T}$ since $64\log(2e)+1<120$. Average $\lceil e^{122T}\rceil$ independent trials. Chebyshev bounds failure by $4\xi^{-4}e^{-2T}\le e^{-T}$.
\end{proof}

\subsection{One forecast at a random scale}\label{su:coarse}
For $\widehat h(\omega)=\int h(x)e^{-i\omega x}\,dx$ take the pair
\[
 \widehat k(\omega)=\frac{\sinh((1-|\omega|)_+)}{\sinh 1},
 \qquad k(x)=\frac{\cosh 1-\cos x}{\pi\sinh 1\,(1+x^2)} .
\]
Indeed twice integrating by parts gives $\int_0^1\sinh(1-v)\cos(vx)\,dv=(\cosh 1-\cos x)/(1+x^2)$. Thus $\int k=1$, $0<k\le1$ and $k(x)\asymp(1+x^2)^{-1}$, so $k(x-v)\ge c_0 k(x)$ for $|v|\le1$ with $c_0>0$ absolute.

\hd{Local approximation}
For $\ell>0$ take $\widehat f_\ell(\omega)=2\chi(\omega/\ell)/(1+\omega^2)$ with $\chi(u)=(1-u^4)_+^3$. This $C^2$ cutoff has $1-\chi(u)$ vanishing to fourth order at zero. Thus by \eqref{eq:fourier} and the product rule, for $j=0,1,2$,
\[
 |\partial_\omega^j(\widehat f-\widehat f_\ell)|
 \le C|\omega|^{-2-j}\min\{1,(|\omega|/\ell)^4\}\qquad(\omega\ne0).
\]
Integrating on either side of $|\omega|=\ell$ gives $L^1$ norm $O(\ell^{-1-j})$. Invert with and without two integrations by parts to get
\begin{equation}\label{su:envelope}
 |f(y)-f_\ell(y)|\le\frac{C}{\ell(1+\ell^2y^2)}
                    \le\frac C\ell k(wy)\qquad(0<w\le\ell).
\end{equation}

\hd{Frequency checks}
In both applications of \eqref{su:integrand}, take $V_{\max}(\omega)$ to be the largest $v\in[0,6N\Delta^2]$ with $\omega^2v\le T/2$. The cumulative charge is nondecreasing and its final value $v_f$ is at most $6N\Delta^2$ by projection. All checks pass at zero frequency. Any failed check, even an initial one, forces $\omega^2v_f>T/2$ on every continuation. Multipliers supported on $\omega^2v_f\le T/2$ therefore allow pathwise inversion in the unchecked law, independent of frequency and node. Bounded multipliers on finite bands justify Fubini.

\hd{Coarse prediction}
Use only $c_j^0=0$ without checks and let $V_j^0=\sum_{i\le j}\alpha_i^0$ sum its charges, $V_0^0=0$. Fresh pilots preserve the path law. By Lemma~\ref{su:path} and pilot accuracy,
\begin{equation}\label{su:coarserisk}
 \E_0V_N^0\le8+N(\xi+6\Delta^2 e^{-T^3})\le9 .
\end{equation}
Set $\omega_0=\sqrt{T/2}$ and $b=\sqrt{1+V_N^0}$. This visible terminal scale satisfies $\E_0 b^2\le10$ and $1\le b\le T^8$ since $V_N^0\le6N\Delta^2$.

A boundary $v$ after block $j$ specifies prefix, remaining horizon, survival status and $V_j^0$. Write $\E_{0,v}$ for the continuation law, $\bar y_v=\sum_{i>j}(H_i+D_i)$ and
\[
 g_v(z)=\E_{0,v}\!\left[\1_{\mathcal F}k((z+\omega_0\bar y_v)/b)\right].
\]
This is zero on death or noncompletion at the cap and $k(z/b)$ at completion. Use \eqref{su:integrand} with $\mathcal W=\omega_0$ and initial charge $V_j^0$. Fourier inversion with frequency $\omega b/\omega_0$ gives multiplier
\begin{equation}\label{su:multiplier}
 e^{i\omega z/\omega_0}\frac{b}{\omega_0}\widehat k(\omega b/\omega_0).
\end{equation}
It vanishes unless $\omega^2(1+V_N^0)\le T/2$ and has modulus at most $T^8$. Normalize by this bound before Lemma~\ref{su:integral} and rescale afterwards, or normalize the full reading below.

\hd{Fine prediction}
In the unchecked fine law run a fine pilot on the rules below at each nonempty block. Then draw a fresh coarse pilot and block and evaluate the selected prediction with fresh readings. The coarse pilot and readings are auxiliary observations in Lemma~\ref{su:proposal}. Even given the fine pilot, the coarse pilot and block have their original law. Iteration preserves the joint law of path and coarse charges.

Let $\mathcal H_j$ be generated by visible records and pilot outputs through block $j$. For fixed input the symbols and boundaries determine $\bar y_{\le j}=\sum_{i\le j}(H_i+D_i)$, hence it is $\mathcal H_j$-measurable though unavailable to the algorithm. For $0\le j\le N$ put
\[
 M_j(x)=g_v(x+\omega_0\bar y_{\le j}),\qquad
 M_N(x)=\1_{\mathcal F}k((x+\omega_0\bar y)/b),\qquad W=M_N(0).
\]
The remaining coarse law from $v$ gives $M_j(x)=\E_0[M_N(x)\mid\mathcal H_j]$. With $\E_-$ conditioning on $\mathcal H_{j-1}$ and $\E_+$ additionally on the fine pilot,
\begin{equation}\label{su:mart}
 \E_-M_j=\E_+M_j=\E_+M_N=M_{j-1}.
\end{equation}
We have $0\le M_j\le1$, $\int M_j\le T^8$ and $\E_0\int M_N=\E_0[\1_{\mathcal F} b]\le\sqrt{10}$, allowing integration against bounded functions.

\subsection{Prediction from a moving window}\label{su:window}
For the cumulative fine charge $V_j=\sum_{i\le j}\alpha_i$, $V_0=0$, we seek the unchecked bound
\begin{equation}\label{su:risk}
 \omega_0\E_0[W\sqrt{V_N}]\le C .
\end{equation}
Use predictable widths $t_j=\sqrt{1+\omega_0^2V_{j-1}}$ for $1\le j\le N+1$. Then
\[
 0\le t_{j+1}^2-t_j^2=\omega_0^2\alpha_j\le6\omega_0^2\Delta^2<1,\qquad
 1\le t_j\le t_{N+1}\le\sqrt{1+3T^{15}}\le T^8 .
\]
At a block write $a=M_{j-1}$, $h=M_j$, $t=t_j$. With $\operatorname{sgn}(0)=0$ and $0/0=0$ put
\[
 w_t(x)=\min\{1,(2-|x|/t)_+\},\qquad v_t(x)=(\operatorname{sgn}x+x/t)w_t(x),
\]
\[
 \mathsf H_t(h)=\int w_t h,\qquad \mathsf G_t(h)=\int v_t h,\qquad
 \theta=\frac{\mathsf G_t(a)}{\mathsf H_t(a)},\qquad L_{\theta'}(h)=\mathsf G_t(h)-\theta'\mathsf H_t(h).
\]
We have $|\theta|\le3$ and $L_\theta(a)=0$. We try to restore this balance after the block. The jump of $v_t$ detects shifts near zero and the linear term measures the response of the interior mass.

\hd{Executable rules}
Neither $\theta$ nor $z_*=\omega_0\bar y_{\le j-1}$ is available. Include the zero rule and form grids on $[-T^{40},T^{40}]$, $[-3,3]$ and $[-\Delta,\Delta]$ with endpoints and the fewest equal intervals of length at most $\xi$. Each pair $(z,\theta')$ on the first two grids is a rule. After a fresh coarse pilot and surviving block let $v'$ be the updated boundary. For each $c$ on the third grid estimate
\begin{equation}\label{su:read}
 L_{\theta'}\big(g_{v'}(\cdot+z+\omega_0 H_j+\omega_0 c)\big).
\end{equation}
Return the $c$ minimizing the absolute real part in fixed tie order, or zero on death or padding.

Replace $z$ in \eqref{su:multiplier} by $z+\omega_0 H_j+\omega_0 c$ and multiply by
\[
 \int_{-2t}^{2t}(v_t(x)-\theta'w_t(x))e^{i\omega x/\omega_0}\,dx .
\]
This integral of piecewise polynomials times an exponential is computable and bounded by $24t$ in modulus. Divide the full multiplier by $24tT^8$ before Lemma~\ref{su:integral} and rescale afterwards. Conditional on block and rule parameters, reading error is at most $24tT^8\xi^2\le\xi$ except with probability at most $e^{-T}$. Use the empty continuation at completion. Given state and target, each inner call uses fresh randomness independent of outer frequency and node, even when the state depends on both.

\hd{Comparison rule}
For analysis choose the pair nearest $(z_*,\theta)$, or zero rule outside the phase range. Evaluate it on the same fresh coarse pilot and block with independent reading tapes, obtaining $c_j^*$ and $z_j=\omega_0(D_j-c_j^*)$. The index is fixed before the fine pilot and risk averages over all readings. By minimization on accuracy and projection on failure, using $6\Delta^2 e^{-T^3}\le\xi$,
\begin{equation}\label{su:comparison}
 \omega_0^2\E_-\alpha_j\le\E_-z_j^2+2\omega_0^2\xi .
\end{equation}

Let $\mathcal E_j$ denote any $|D_i|>\Delta$ through this block or any inaccurate comparison reading at this block. Otherwise $|z_*|\le\omega_0N(48\log T+\Delta)\le T^{40}$. On survival $h(x)=g_{v'}(x+z_*+\omega_0 H_j+\omega_0 D_j)$, so at the true pair \eqref{su:read} becomes $L_\theta(h(\cdot+\omega_0(c-D_j)))$. Changing the ratio by $\xi$ costs at most $T^8\xi$ by $\int h\le T^8$. Translating by $u$ costs $O(|u|)$ since $h\le1$ and the $L^1$ translation difference of $v_t-\theta w_t$ is at most $|u|$ times its uniformly bounded variation (integrate the variation over intervals of length $|u|$). Compare the minimizer with a grid point within $\xi$ of $D_j$. The total error is $O((T^8+\omega_0)\xi)$, giving
\begin{equation}\label{su:shift}
 |L_\theta(h(\cdot-z_j))|\le|L_\theta(h)|+T^{-90},
 \qquad |z_j|\le2\omega_0\Delta\le1/2 .
\end{equation}
This also holds on death and padding since $z_j=0$. By \eqref{su:tail},
\begin{equation}\label{su:exceptions}
 \sum_j\E_0[z_j^2\1_{\mathcal E_j}]\le T^{-80}.
\end{equation}
Indeed on $|D_j|\le\Delta$ use $z_j^2\le4\omega_0^2\Delta^2$ and exception probability at most $2Ne^{-T^5}+\poly(T)e^{-T}$. On $|D_j|>\Delta$ use the exponential moment.

\hd{Changes in the forecast}
Put
\[
 \mathsf R_t(h)=\int_{t/2\le |x|\le3t}h(x)\,dx,\qquad
 e_j=|h(0)-a(0)|+|\mathsf R_t(h)-\mathsf R_t(a)|/t .
\]
\begin{lemma}[Changes of the window]\label{su:changes}
For measurable curves $M_j(x)=\E_0[M_N(x)\mid\mathcal H_j]$ with $0\le M_N\le1$ and $\E_0\int M_N\le\sqrt{10}$ and nondecreasing predictable $t_j\ge1$,
\begin{equation}\label{su:energy}
 \sum_j\E_0\left[\frac{L_\theta(h)^2}{\mathsf H_t(h)}+e_j^2\right]\le C .
\end{equation}
\end{lemma}
\begin{proof}
First, the annulus defining $\mathsf R_t$ has length $5t$, so by Cauchy--Schwarz and $t\ge1$,
\[
 e_j^2\le2|h(0)-a(0)|^2+10\int |h(x)-a(x)|^2\,dx .
\]
By martingale orthogonality at each $x$, the sum of expectations is at most $2+10\E_0\int M_N^2\le2+10\sqrt{10}$.

For the balance use
\[
 U_t(h)=\frac{\mathsf G_t(h)^2}{\mathsf H_t(h)}
       =\max_{|u|\le3}\{2u\mathsf G_t(h)-u^2\mathsf H_t(h)\}\le9\int h .
\]
Using the old maximizer $\theta$ loses exactly $L_\theta(h)^2/\mathsf H_t(h)$, also at zero denominator. The conditional expectation of the expression at $\theta$ is $U_t(a)$ by linearity and the martingale property. Thus
\[
 \sum_j\E_0\frac{L_\theta(h)^2}{\mathsf H_t(h)}
 \le\E_0\left[U_{t_N}(M_N)+\sum_{j<N}(U_{t_j}(M_j)-U_{t_{j+1}}(M_j))\right].
\]
Since $w_t$ is nondecreasing in $t$, the maximum formula gives for $t'\ge t$
\[
 U_t(h)-U_{t'}(h)\le\int (6|v_t-v_{t'}|+9(w_{t'}-w_t))h .
\]
Both widths in each difference are known given $\mathcal H_j$, so under expectation replace $M_j$ in this integral by $M_N$. For each $x$, the $w_t$ differences telescope and $v_t(x)$ has fixed sign with unimodal magnitude at most three as $t$ increases. Hence all changes together cost at most $C\E_0\int M_N$.
\end{proof}

\begin{lemma}[Weighted prediction error]\label{su:weighted}
The selected charges satisfy \eqref{su:risk}.
\end{lemma}
\begin{proof}
\hd{Response to a shift}
Off $\mathcal E_j$ put $z=z_j$, $\psi=v_t-\theta w_t$. The difference in \eqref{su:shift} before absolute values is $\int[\psi(x+z)-\psi(x)]h(x)\,dx$. Expand
\begin{align*}
 \psi(x+z)-\psi(x)
 &= (\operatorname{sgn}(x+z)-\operatorname{sgn}x)w_t(x+z)+(z/t)w_t(x)\\
 &\quad+(\operatorname{sgn}x+(x+z)/t-\theta)(w_t(x+z)-w_t(x)).
\end{align*}
On crossing zero $w_t(x+z)=1$ and $h(x)\ge c_0 h(0)$ since $|x|\le1$ and $h$ mixes translates of $k(\cdot/b)$ with $b\ge1$. The first line integrates with the sign of $z$ and magnitude at least $|z|(2c_0h(0)+\mathsf H_t(h)/t)$. The second line is supported on $t/2\le|x|\le3t$ and bounded by $8|z|/t$ since $|z|\le1/2$ and $t\ge1$. Hence
\[
 |z|(2c_0 h(0)+\mathsf H_t(h)/t-8\mathsf R_t(h)/t)\le 2|L_\theta(h)|+T^{-90}.
\]
Multiply by $|z|/t$ and use $2|z L_\theta(h)|/t\le z^2\mathsf H_t(h)/t^2+L_\theta(h)^2/\mathsf H_t(h)$, valid also at zero mass. With $\mathsf D_t(h)=[2c_0 h(0)/t-8\mathsf R_t(h)/t^2]_+$ and $|\mathsf D_t(h)-\mathsf D_t(a)|\le C e_j$, this gives
\[
 z_j^2\mathsf D_t(a)\le L_\theta(h)^2/\mathsf H_t(h)+T^{-90}+C z_j^2 e_j.
\]

\hd{Summation}
Multiply \eqref{su:comparison} by the predictable $\mathsf D_t(a)$. Use its constant bound on exceptions, \eqref{su:exceptions} and $\sum_j\E_0 e_j\le C\sqrt N$ by \eqref{su:energy}. Since $z_j^2\le4\omega_0^2\Delta^2$ off exceptions,
\[
 \sum_j\E_0[\omega_0^2\alpha_j\mathsf D_t(a)]
 \le C+O(N\omega_0^2\xi+T^{-80}+NT^{-90}+\omega_0^2\Delta^2\sqrt N)=C+O(T^{-3}).
\]
Both $\alpha_j,t$ are known after the pilot. By \eqref{su:mart}, $\E_+\mathsf R_t(M_N)=\mathsf R_t(a)$, so
\[
 \sum_j\E_0\frac{\omega_0^2\alpha_j\mathsf R_t(a)}{t^2}
 =\E_0\int M_N(x)\sum_{j:\ |x|/3\le t_j\le2|x|}
 \frac{t_{j+1}^2-t_j^2}{t_j^2}\,dx\le C .
\]
For each $x$ the sum is at most $(4x^2+1)/\max(1,x^2/9)$ by monotonicity and overshoot at most one in squared width. Finally $t_{j+1}-t_j\le\omega_0^2\alpha_j/t_j$, $\E_+W=a(0)$ and $2c_0a(0)/t\le\mathsf D_t(a)+8\mathsf R_t(a)/t^2$, giving
\[
 \omega_0\E_0[W\sqrt{V_N}]\le\E_0[Wt_{N+1}]
 \le1+\sum_j\E_0[\omega_0^2\alpha_j a(0)/t]\le C .
\]
\end{proof}

\subsection{Final integrals and hard budget}\label{su:final}
\hd{Outer integral}
The zero rule competes at each fine pilot and targets the same conditional $\E_0 D_j^2$ as the coarse pilot. On accuracy of both, $\alpha_j\le\alpha_j^0+2\xi$. Since $2N\xi\le1$, under the unchecked fine law without conditioning on completion,
\begin{equation}\label{su:discard}
 \Pr_0(V_N>b^2)\le2Ne^{-T^3}.
\end{equation}
Set $\ell=\omega_0/\sqrt{\max(T^{-1},V_N)}\le T/\sqrt2$. Use \eqref{su:integrand} from the root with zero charges, $\mathcal W=T/\sqrt2$ and visible $G_\omega=\widehat f_\ell(\omega)/2$. Its support has $|\omega|\le\ell$ and hence $V_N\omega^2\le T/2$. The checks in Section~\ref{su:coarse} therefore preserve the integral $\E_0[\1_{\mathcal F}f_\ell(\bar y)]/2$.

When $V_N\le b^2$, apply \eqref{su:envelope} with $w=\omega_0/b\le\ell$. Since $|f_\ell|\le1$ by \eqref{eq:fourier}, \eqref{su:risk} gives
\[
 \E_0[\1_{\mathcal F}|f_\ell(\bar y)-f(\bar y)|]
 \le\frac C{\omega_0}\E_0[W(T^{-1/2}+\sqrt{V_N})]+4Ne^{-T^3}=O(T^{-1}).
\]
For outer average $\bar A$ return $\clip_{[0,1]}(1-2\Re\bar A)$. Lemmas~\ref{su:path} and~\ref{su:integral} add $O(T^{-4})+2\xi^2$ error except with probability $e^{-T}$. Both fine pilot risk and outer interpolation integrate over the full inner reading law, failures included. Equation~\eqref{su:exceptions} concerns only the comparison in the unchecked law.

\hd{Execution order}
For each integral average $\lceil e^{122T}\rceil$ independent trials of $\mathcal W Z/\pi$ as in Lemma~\ref{su:integral}. At the sampled frequency and single real node proceed as follows.
\begin{enumerate}
\item Start from the root (fine) or supplied boundary (coarse). Check the initial charge even for empty continuations. At each nonempty block run the pilot on the list at width $t_j$ (fine) or zero alone (coarse), add the minimizing charge and check again. A failed check scores zero.
\item Draw a fresh batch for the selected rule. In pilot and batch alike each fine proposal runs its own coarse pilot and simulates one block. On survival update its coarse charge and remaining horizon. Grid rules call coarse integrals for \eqref{su:read} from this updated boundary, undoing the factor $1/(24tT^8)$. These calls make no further integral calls.
\item Death gives proposal weight zero. Save the mean of centered batch weights, scoring zero if it vanishes. Continue from only the record selected proportionally to weight, including its own coarse update. Noncompletion at the cap scores zero. On completion use $\mathcal Y_s$ from Lemma~\ref{su:node}, with empty products one and empty sums zero.
\end{enumerate}

\hd{Total queries}
For Sampling put $\Lambda=Kn\log(en)$. Let $C_0,C_1,C_2$ bound expected costs uniformly at every entrance for a proposal without auxiliary observations, a coarse integral and a fine integral, respectively. The grids give $O(T^{40}/\xi^2)$ fine rules and $O(\Delta/\xi)$ readings per fine proposal. Each pilot uses $3\xi^{-9}$ proposals per rule and the batch uses $\xi^{-1}$ for one rule. With one node per trial, at most $N$ blocks per node and a coarse pilot plus polynomially many coarse integrals per fine proposal,
\[
 C_0\le\Lambda\poly(T),\quad C_1\le e^{122T}\poly(T)C_0,\quad
 C_2\le e^{122T}\poly(T)(C_0+C_1)\le e^{244T}\poly(T)\Lambda .
\]
These conditional bounds charge retries and discarded proposals even at adaptively selected entrances. Use one counter including nested calls, returning $1/2$ before exceeding $\lceil\Lambda e^{245T}\rceil$. For large $T$ the cap exceeds twenty times the expected cost bound. Coupling on common tapes and Markov add at most $1/20$ failure probability, giving at most $1/10$ total. Taking $T=\lceil C''/\e\rceil$ with $C''$ absolute meeting all thresholds and the error requirement proves the upper bound.

\subsection{Using the variance of a probability vector}\label{su:quiet}
We prove
\begin{equation}\label{su:quietrate}
 \BN\le Kn[1+\min\{1,\sigma^2\}\log(en)]\exp(C/\e).
\end{equation}
Use Sampling for $\sigma^2\ge1$ and Proposition~\ref{prop:exact} at zero. Otherwise sample from fresh replies except when generating signed squares.

\begin{lemma}[Variance-sensitive square]\label{lem:quiet}
At a token of mixture mass $r>0$ and bias $d$, the moment guarantees of Lemma~\ref{lem:coin} hold for a signed square $Y\in\{-1,0,1\}$ at expected cost
\[
 C\beta^{-1}\left(\frac{1+\sigma^2\log(e/\tau)}r+d^2\log(e/\tau)\right)
 \qquad(0<\beta<1/4,\ 0<\tau<1/2).
\]
\end{lemma}
\begin{proof}
At zero noise use a Bernoulli draw of mean $d^2$ from two exact replies. Assume $\sigma^2>0$. For independent fresh replies let $H,J$ be the half sum and half difference of the two token entries, $V=J-dH$. Then $|J|\le H\le1$, $\E H=r$, $\E V=0$ and $\Var H,\E V^2\le r\sigma^2$. For $V$ weight the coordinate variance bounds $r(1\pm d)\sigma^2$ by $(1\mp d)^2/4$. For any integrable stopping count $L$ of ordinary pairs,
\[
 \E\sum_{i\le L}H_i=r\E L,\qquad
 \E\Big(\sum_{i\le L}V_i\Big)^2=\E\sum_{i\le L}V_i^2=\E L\,\E V^2.
\]
Indeed $\{i\le L\}$ is predictable, giving orthogonality for bounded counts and squared $L^2$ tail $\E(L-k)_+\,\E V^2\to0$.

\hd{A bounded unbiased step}
Use segments of length $H$ and height $J/H$ ($0/0=0$). Accept a first segment with probability $H$, retrying independently. Start uniformly inside it and append independent ordinary segments to integrate height over exactly one unit, returning $X\in[-1,1]$. For $L$ appended segments, $r\E(L\wedge k)\le2$ by the maximum total appended length. Thus the cost including rejection is $O(1/r)$ in expectation.

Let $g(t)$ be the expected integral over length $t\in[0,1]$ from a fresh ordinary boundary, extended by zero for $t<0$. Integrating $g(t)=\E[(J/H)\min(t,H)+g(t-H)]$ over this interval gives
\[
 \E\int_{1-H}^1g(t)\,dt=\E[(J/H)(H-H^2/2)],\qquad
 r\E X=\E\int_0^H[(J/H)u+g(1-u)]\,du=\E J .
\]
Here the first segment has density $H/r$ relative to its ordinary law and remaining length $u$ uniform on $[0,H]$. With subscript zero for this segment and $O$ the last overshoot,
\[
 X-d=uV_0/H_0+\sum_{i=1}^L V_i-O V_L/H_L
\]
(omit the last term if $L=0$). The first term has second moment $\E[HV^2]/(3r)\le\sigma^2$. Each other term has second moment at most $\E\sum_{i\le L}V_i^2\le2\sigma^2$, since $O\le H_L$. Thus $\Var X\le15\sigma^2\le s^2$ for $s=4\sqrt{\sigma^2}$.

\hd{A short confirmation}
For $0<b\le1$ take ordinary pairs until their lengths total at least $A=10^4\sigma^2/b^2$. Return $\widehat d_b=\sum J_i/\sum H_i$. With the count capped at $k$, expected total length $z$ satisfies
\[
 z\le A+\sqrt{\E\sum H_i^2}\le A+\sqrt{z(r+\sigma^2)}
 \le A+(z+r+\sigma^2)/2
\]
by bounding overshoot by the largest length and using $\E H^2/r\le r+\sigma^2$. Put $D=\max(A,r)$. Passing to the limit gives expected count at most $4D/r$, hence $\E(\sum V_i)^2\le4D\sigma^2$. The denominator is at least $D/2$ except possibly if $r>A$ and $H_1<r/2$. Chebyshev gives
\[
 \Pr(|\widehat d_b-d|>b/8)\le4\sigma^2/A+1024\sigma^2/(b^2A)<1/8 .
\]

\hd{Applying the common rule}
Use the rule of Lemma~\ref{lem:coin} with these steps and this confirmation. The required moments follow there, and the ordinary steps cost $O((1+s^2\beta^{-1}\log(e/\tau))/r)$ in expectation. Confirmation requires joint survival at time one, independent of $b$. Thus its expected cost for $x=|d|$ is at most
\[
 C m_0(x^2+s^2)\E\left[\1_{\{b\ge ks\}}\left(1+\frac{\sigma^2}{rb^2}\right)\right]
 \lesssim m_0(x^2+s^2/r).
\]
Indeed $x^2\le2b^2+2(b-x)^2$, $\E(b-x)^2\le s^2$ and on the event $b\ge s$ (off it the integrand is zero). Use $s^2=16\sigma^2$ and $m_0=O(\log(e/\tau))$.
\end{proof}

\hd{Cost under the real tilt}
Use Lemma~\ref{lem:quiet} throughout with $\beta=T^{-4}$ and $\tau=T^{-4}/n$, defining $\mu,\nu$ under its law. The moment guarantees suffice, including $Y=1$ surely at $|d|=1$. Since $3/(4D_*)\le\Gamma_s/Z_s\le D_*$, tests at proposed and fresh mixture tokens together with all other row operations cost at most
\[
 \poly(T)\big\{K[1+\sigma^2\log(en)]+\eta_i\log(en)\big\}
\]
in conditional expectation at a reached row. Before terminal weighting the proposal kills there with probability at least $3\eta_i/(8D_*)$ by the lower density bound and independent survival test. Hence $\E\sum_{\rm reached}\eta_i\le8D_*/3$ per block from every entrance. Since $\log(en)\le n$, Section~\ref{su:final} applies unchanged with $\Lambda=Kn[1+\sigma^2\log(en)]$, including both levels and their single cap. This proves \eqref{su:quietrate}.

\section{The sampling lower bound at high accuracy}\label{app:phase}
\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 dot/.style={circle,draw=ink,fill=white,inner sep=1.3pt,minimum size=5.8mm},
 visit/.style={circle,fill=sea,text=white,inner sep=0pt,minimum size=4.9mm,font=\small\bfseries}]
\definecolor{ink}{RGB}{32,55,79}
\definecolor{sea}{RGB}{0,102,95}
\definecolor{rust}{RGB}{147,66,21}
\node[anchor=west,text=ink] at (0,0) {\bfseries Hidden variables at one address};
\node[anchor=west,text=ink] at (8.7,0) {\bfseries One possible query order};
\draw[black!35] (8.35,.14)--(8.35,-3.64);
\draw[ink,thick] (4.03,-.62)--(1.98,-1.76) (4.03,-.62)--(6.08,-1.76);
\node[dot] at (4.03,-.62) {$u$};
\node[above,text=rust] at (2.48,-1.22) {$+\omega X_u$};
\node[above,text=rust] at (5.58,-1.22) {$-\omega X_u$};
\foreach \a/\b in {1.98/.88,1.98/3.08,6.08/4.98,6.08/7.18}{
 \draw[ink,densely dashed] (\a,-1.76)--(\b,-2.74);
}
\foreach \x in {1.98,6.08}{\fill[ink] (\x,-1.76) circle (1.6pt);}
\foreach \x/\name in {.88/v,3.08/w,4.98/z,7.18/z'}{
 \node[dot] at (\x,-2.74) {$\name$};
 \draw[ink] (\x,-3.03)--(\x,-3.31);
 \node[text=rust] at (\x,-3.49) {$H_{\name}$};
}
\node[visit] at (4.65,-.56) {3};
\node[visit] at (.28,-2.74) {1};
\node[visit] at (5.6,-2.74) {2};
\foreach \y/\n/\txt/\res in {
 -.72/1/{Suffix of $v$, position $i$}/{a sign},
 -1.48/2/{Suffix of $z$, position $i'$}/{a sign},
 -2.24/3/{Ancestor $u$}/{a sign}}{
 \node[visit] at (9.04,\y) {\n};
 \node[anchor=west] at (9.43,\y) {\txt};
 \draw[->,ink] (14.12,\y)--(14.98,\y);
 \node[anchor=west,text=sea] at (15.05,\y) {\res};
}
\node[anchor=west,text=ink] at (8.72,-3.03) {A call specifies the side and the entire prefix.};
\node[anchor=west,text=rust] at (8.72,-3.51) {Neither $X_u$ nor the bits $H_v,H_z$ are returned.};
\end{tikzpicture}
\caption{A uniform initial prefix selects an address in Appendix~\ref{app:phase}. The
two children of $u$ add opposite half log likelihood increments $+X_u$ and $-X_u$.
Edge labels show the corresponding angle changes. Dashed lines omit intermediate nodes. At leaf $v$ the angle is the prior offset ($0$ or $\pi$) plus $\omega$ times the path's half log likelihood ratio, with $\omega$ the frequency. At angle $x$ the bit $H_v$ controlling the suffix law is zero with probability $1/2+(\cos x)/4$.
The strategy queries suffixes below $v$ and $z$ before querying
their common ancestor $u$. Each reply is a sign.}
\label{fig:tree}
\end{figure}

\subsection{Two priors and their TV distances}

For the binary lower bound in \eqref{eq:long}, take $N=\lfloor n/3\rfloor$, $L=n-2N$ and $\omega\ge1$ for large $n$. Both laws start with $N$ fair independent signs. Under prior $b\in\{0,\pi\}$ draw independent depth-$N$ trees for the $2^N$ addresses $o$, each with entrance angle $b$ (Figure~\ref{fig:tree}). Write $\Pr_b,\E_b$ for this prior.

At internal nodes $u$ draw independent $X=X_u$ with density $e^{-1/(2N)}\cosh(x)\varphi_{1/\sqrt N}(x)$, where $\varphi_s$ is the centered Gaussian density of standard deviation $s$. Its Gaussian factor integrates $\cosh x$ to $e^{1/(2N)}$. For a sign $y$ use
\[
 p_u(y)=\frac{e^{yX}}{2\cosh X},\qquad q_u(y)=p_u(-y),\qquad
 x_{uy}=x_u+\omega yX\pmod{2\pi}.
\]
Given all $X$, draw independent leaf bits with $\Pr(H_v=h\mid X)=\chi_h(x_v)=\tfrac12+(-1)^h\tfrac14\cos x_v$.
Independently given these bits use one group of Section~\ref{app:binary} per leaf for the remaining $L$ positions, with \eqref{ph:scales}, $\lambda=1$, $\alpha=1/\omega$. Reverse the signs under $Q$. Given the input the suffix is a product, so at fixed leaf, position and side the row is independent of intervening signs. All binary prefixes are possible on both sides, all others publicly impossible.

\begin{lemma}[Separation of the priors]\label{ph:gap}
Let $\mu_b=\E_b\tv(P,Q)$. For some absolute $g_0>0$,
\[
 \mu_\pi-\mu_0\ge g_0/\omega^2,\qquad
 \Pr_b\{|\tv(P,Q)-\mu_b|>t\}\le(4\cdot 2^N t^2)^{-1}\quad(t>0).
\]
\end{lemma}
\begin{proof}
The common uniform address makes TV the average of $2^N$ independent conditional distances in $[0,1]$, giving the tail bound by Chebyshev. For the means, let $\psi_h(w)$ be the expected suffix sum of geometric weights $\sqrt{P'(z)Q'(z)}$ times $e^{iw\log(P'(z)/Q'(z))/2}$ given bit $h$, with $P',Q'$ the suffix laws. Then $\psi_0=1$. At type $j$ the opposing sign means $\pm\xi\tanh\alpha_j$ give half log ratios $\pm\alpha_j$ with weights $\sech(\alpha_j)/2$. Independence gives
\begin{equation}\label{ph:psi}
 \psi_1(w)=\left[\pi_\emptyset+\sum_j\pi_j\sech(\alpha_j)\cos(w\alpha_j)\right]^L
 \in[0,1]
\end{equation}
since $\pi_\emptyset\ge1/2$. Along any middle path the weight $2^{-N}\prod_i\sech X_i$ cancels the hyperbolic factors in the prior. The remaining mass is $2^{-N}e^{-1/2}$ and under normalization $G=\sum_i y_iX_i$ is standard normal. This is the middle half log ratio, so the leaf angle is $b+\omega G$. Summing the paths in \eqref{eq:corner} and using \eqref{eq:fourier} (total geometric weight at most one) gives
\[
 1-\mu_b=\frac{e^{-1/2}}{\pi}\int_\R
 \frac{\E[e^{iwG}\sum_h\chi_h(b+\omega G)\psi_h(w)]}{1+w^2}\,dw .
\]
Use $\chi_0(\omega G)-\chi_0(\pi+\omega G)=\cos(\omega G)/2$ and the Gaussian characteristic function to obtain
\begin{equation}\label{ph:positive}
 \mu_\pi-\mu_0=\frac{e^{-1/2}}{4\pi}
 \int_{\R}\frac{1-\psi_1(w)}{1+w^2}
 \left(e^{-(w-\omega)^2/2}+e^{-(w+\omega)^2/2}\right)\,dw .
\end{equation}
Keep only $[\omega,\omega+1]$ in this nonnegative integral. There $w\alpha_j\in[\sqrt{r_j},2\sqrt{r_j}]\subset[0,1]$, so $\sech(\alpha_j)\cos(w\alpha_j)\le1-r_j/4$. Since $\sum_j\pi_jr_j=1/L$, \eqref{ph:psi} gives $\psi_1\le e^{-1/4}$. Use $1+w^2\le5\omega^2$ and $e^{-(w-\omega)^2/2}\ge e^{-1/2}$ to take $g_0=e^{-1}(1-e^{-1/4})/(20\pi)$.
\end{proof}

\subsection{From suffix queries to bit reads}
Apply Lemma~\ref{ph:delay} with external parameters $X$. For either $b$ the true and simulated visible record laws satisfy
\[
 \kl(\mathsf T_b\Vert\mathsf S_b)\le\frac{CB}{\omega^2 L^2J^2r_{\min}},
 \qquad \E_b^{\rm sim} R\le\frac{CB}{\omega^2LJ}.
\]
The simulator forwards at most $B$ middle queries, answers initial fair and impossible queries privately and reads and caches $R$ distinct leaf bits. It hides all declarations.

\subsection{Attenuation of leaf information}

\hd{Record likelihood}
Let $\mathsf A_b$ be the joint law of the tape, requests, replies and stopping decision of a finite strategy with middle queries and direct bit reads. For the simulator include both private tapes. Fix the full tape to compute a compatible record's likelihood (only past simulation coins are exposed for the read count in Lemma~\ref{ph:delay}). At middle node $u$, let $k_u$ count queries and $s_u$ sum replies after reversing $Q$ signs. Multiplying $2^{-k_u}e^{s_u X_u}\cosh^{-k_u}X_u$ into the prior and normalizing gives
\begin{equation}\label{ph:node}
 d\eta_u(X)\propto e^{-NX^2/2+s_u X}\cosh^{1-k_u}X\,dX .
\end{equation}
The tape and past replies fix each action. Given all $X$, middle draws are fresh and bits independent, with only the first read contributing a factor. Hence even when leaves are queried first the probability given the tape is
\[
 c_{\rm rec}\int\prod_{v\ {\rm read}}\chi_{h_v}(x_v(b,X))\prod_u d\eta_u(X_u),
\]
where $h_v$ is the observed bit and $c_{\rm rec}$ is independent of $b$. The log subtree integral $f_u$ at entrance angle $x$ is zero at unread leaves and $\log\chi_{h_v}(x)$ at read leaves. For child functions $f,g$ in either order and $Z$ equal to $\omega X_u$ times the first edge's sign,
\begin{equation}\label{ph:rec}
 f_u(x)=\log\E_{\eta_u}\exp\{f(x+Z)+g(x-Z)\}.
\end{equation}
These functions are smooth and periodic as logs of strictly positive trigonometric polynomials. Both priors have common record support and
\begin{equation}\label{ph:roots}
 \Lambda=\log\frac{d\mathsf A_0}{d\mathsf A_\pi}
        =\sum_o(f_o(0)-f_o(\pi)).
\end{equation}

\hd{Variation in the entrance angle}
Write $\Lip_\circ$ for the Lipschitz constant in half chord length $d_\circ(x,y)=|\sin((x-y)/2)|$ on $\R/(2\pi\mathbb Z)$. For $N\ge2$ and $\omega^2\le N$, the density $e^{-\Psi}$ of the unwrapped $Z$ in \eqref{ph:node} satisfies
\[
 0\le\Psi''(z)=\frac{N+(k_u-1)\sech^2(z/\omega)}{\omega^2}
 \le\beta_u^{-2},\qquad \beta_u=\frac{\omega}{\sqrt{N+k_u}}\le1 .
\]

\begin{lemma}[Contraction with a shared increment]\label{ph:contraction}
Suppose $Z$ has positive $C^2$ density $e^{-\Psi}$ on $\R$ with $0\le\Psi''\le\beta^{-2}$ and $0<\beta\le1$. For smooth $2\pi$-periodic $f,g$ in \eqref{ph:rec} and $\lambda_u=e^{-\beta^2/16}$,
\begin{equation}\label{ph:step}
 \Lip_\circ(f_u)\le \lambda_u\Lip_\circ(f)+(\lambda_u+2)\Lip_\circ(g).
\end{equation}
Either child can be first by reflecting the increment.
\end{lemma}
\begin{proof}
It suffices to show that $\mathcal T h(x)=\log\E e^{h(x+Z)}$ contracts $\Lip_\circ$ by $\lambda_u$. Indeed $f_u(x)=\mathcal T h_x(x)$ for $h_x(v)=f(v)+g(2x-v)$. Changing $h_x$ to $h_y$ costs at most
$\|h_x-h_y\|_\infty\le\Lip_\circ(g)d_\circ(2x,2y)\le2\Lip_\circ(g)d_\circ(x,y)$.
Then change the argument to $y$ using $\Lip_\circ(h_y)\le\Lip_\circ(f)+\Lip_\circ(g)$.

\hd{Gaussian contraction}
For $G$ standard normal set $U(t,x)=\log\E e^{h(x+\sqrt t G)}$. Then $2U_t=U_{xx}+U_x^2$ by the heat equation. With $A(t)=e^{-t/2}\Lip_\circ(h)$ and $\gamma>0$, apply the two-point method of \citet{andrews} to
\[
 U(t,x)-U(t,y)-A(t)d_\circ(x,y)-\gamma(1+t).
\]
It starts negative. At a first zero (attained by compactness), $t>0$ and $x\ne y$. Stationarity along $(1,1)$ gives equal gradients. Along $(1,-1)$ the second derivative of $d_\circ$ is $-d_\circ$, so $U_{xx}(t,x)-U_{xx}(t,y)\le-A(t)d_\circ(x,y)$. The gradient squares cancel and the time derivative is at most $-\gamma$, impossible. Let $\gamma\downarrow0$ to get $\Lip_\circ(U(t,\cdot))\le A(t)$. This holds for mixtures of Gaussian translates too, by integrating the same ratio bound before taking logs.

\hd{A Gaussian component after reweighting}
For $p=e^{-\Psi}$ put
\[
 p_1(z)=\frac1{\beta\sqrt{2\pi}}\int_\R
 \exp\!\left[-\Psi(s)-\Psi'(s)(z-s)-(z-s)^2/\beta^2\right]\,ds .
\]
By Taylor's formula the exponential divided by $p(z)$ lies between $e^{-(z-s)^2/\beta^2}$ and $e^{-(z-s)^2/(2\beta^2)}$. Thus $p/\sqrt2\le p_1\le p$. Completing the square exhibits a mixture of Gaussians of variance $\beta^2/2$ centered at $s-\beta^2\Psi'(s)/2$, with total mass $\int p_1\le1$ by Tonelli.

For $p_2=p-p_1$ write $F_i(x)=\int e^{h(x+z)}p_i(z)\,dz$, $F=F_1+F_2$, omitting any zero component. The weight $a=F_1(x)/F(x)$ is at least $1/\sqrt2$ for every $h$. Jensen for $-\log$ applied to $F(y)/F(x)$, Gaussian contraction and direct comparison for $p_2$ give
\[
 \log\frac{F(x)}{F(y)}
 \le\sum_i\frac{F_i(x)}{F(x)}\log\frac{F_i(x)}{F_i(y)}
 \le[1-a(1-e^{-\beta^2/4})]\Lip_\circ(h)d_\circ(x,y).
\]
The bracket is at most $1-\beta^2/16\le\lambda_u$ since $1-e^{-v}\ge v/2$ for $0\le v\le1$.
\end{proof}

\hd{Iteration on a tree}
In any finite recursion satisfying the lemma at each split, cut every root-to-leaf path once and suppose $\Lip_\circ(f_v)\le C a_v^3$ at cut vertices $v$, $a_v\ge0$. Sum over descendant cut vertices (including $u$ on the cut) and exclude $v$ from path products. With $\lambda_z=e^{-\beta_z^2/16}$,
\begin{equation}\label{ph:induct}
 \Lip_\circ(f_u)\le C S_u^3,\qquad
 S_u=\sum_v a_v\prod_{z\in[u,v)}\lambda_z^{1/3}.
\end{equation}
The empty product starts induction. For child sums $s\ge t$, put the larger first in \eqref{ph:step}. Since $(s+t)^3\ge s^3+7t^3$ and $\lambda_u\ge1/3$,
\begin{equation}\label{ph:branches}
 \Lip_\circ(f_u)\le C[\lambda_u s^3+(\lambda_u+2)t^3]
 \le C\lambda_u(s+t)^3=C S_u^3 .
\end{equation}

\begin{lemma}[Likelihood of an adaptive record]\label{ph:record}
For $N\ge2$, $\omega^2\le N$, a finite strategy with direct bit access, at most $N^2/2$ middle queries on every run and $R$ distinct bits read satisfies
\[
 \tv(\mathsf A_0,\mathsf A_\pi)\le 2e^{-a\omega^2}\E_{\mathsf A_0}R,\qquad a=1/72 .
\]
\end{lemma}
\begin{proof}
Cut at the leaves with $C=2$ and $a_v$ the read indicator. Indeed $|(\log\chi_h)'|\le1/\sqrt3$ by $3\sin^2 x\le(2\pm\cos x)^2$ and the shorter arc has length at most $\pi d_\circ$, giving $\Lip_\circ(\log\chi_h)\le\pi/\sqrt3<2$. At each read leaf $v$ under root $o$, Cauchy--Schwarz gives
\[
 \sum_{u\in[o,v)}\beta_u^2=\omega^2\sum_{u\in[o,v)}(N+k_u)^{-1}
 \ge\frac{\omega^2N^2}{N^2+\sum_{u\in[o,v)}k_u}\ge 2\omega^2/3.
\]
Thus each product in \eqref{ph:induct} is at most $e^{-\omega^2/72}$. Since $d_\circ(0,\pi)=1$ and $\min(1,2s^3)\le2s$ for $s\ge0$, \eqref{ph:roots} gives
\[
 \tv(\mathsf A_0,\mathsf A_\pi)=\E_{\mathsf A_0}(1-e^{-\Lambda})_+
 \le\E_{\mathsf A_0}\sum_o\min(1,2S_o^3)
 \le2e^{-\omega^2/72}\E_{\mathsf A_0}R .
\]
\end{proof}

\subsection{Combining the budgets}
Take $g=g_0/8$, $\omega^2=g/\e$, $0<c\le\min\{1/4,ag/2\}$. For small $\e$ and $n\ge e^{1/\e}$ we have $1\le\omega^2\le g\log n\le N$. If $B\le n\log(en)e^{c/\e}$, then $B\le n^{5/4}\log(en)\le N^2/2$. Replaying the simulator from its tapes and auxiliary replies recovers the visible record under either prior, and $\E_{\mathsf A_0}R=\E^{\rm sim}_0 R$. By Pinsker for both simulation errors, data processing and Lemma~\ref{ph:record},
\begin{align*}
 \tv(\mathsf T_0,\mathsf T_\pi)
 &\le C\left[\sqrt{\frac{B}{\omega^2L^2J^2r_{\min}}}
              + e^{-a\omega^2}\frac{B}{\omega^2LJ}\right]\\
 &\le C'\left[(\omega^2 n^{1/2}\log(en))^{-1/2}
             +e^{-ag/(2\e)}/\omega^2\right]=o(1)
\end{align*}
uniformly, using $L\asymp n$, $J\asymp\log(en)$ and $L^2r_{\min}\ge L^{7/4}$.

By Lemma~\ref{ph:gap} the centers differ by at least $8\e$ and TV lies within $\e$ of its center except with probability at most $(4\cdot2^N\e^2)^{-1}=o(1)$. An estimator succeeding to error $\e$ with probability $2/3$ on every input would therefore classify each prior by the midpoint with success at least $2/3-o(1)$. This requires visible record TV at least $1/3-o(1)$, proving $\BS\ge n\log(en)e^{c/\e}$.

\section{Estimating the correction with path columns}\label{app:variance}

\begin{lemma}[Cached column estimates]\label{va:upper}
For $0<\e<1/2$ and every known bound $0\le\sigma^2\le K-1$,
the hard query budgets satisfy
\begin{align}
 \BN &\lesssim_K
 \sum_{i=0}^{n-1}\min\{K^i,\e^{-2}\}
 +\frac{n^2\sigma^2}{\e^2}\bigl(1+\min\{n,\log(1/\e)\}\bigr),
 \label{va:rate}\\
 \BS &\lesssim_K \frac{n^2}{\e^2}
                \bigl(1+\min\{n,\log(1/\e)\}\bigr).
 \label{va:sample}
\end{align}
The noisy estimator works uniformly over the fresh reply laws in
Definition~\ref{def:oracle}.
\end{lemma}

A point mass on a sampled token has expected chi-square error
$|\supp p|-1\le K-1$, giving \eqref{va:sample} from \eqref{va:rate}.
We estimate the TV of two cached trees and correct it once per distinct
sampled string. On accepted, unclipped panels with a common sign, the column refinement vanishes.
Lemma~\ref{va:weak} handles nearly unanimous but misleading votes near ties.

\subsection{The reference and correction samples}

Put $P_+=P$, $P_-=Q$, $a=n\sigma^2$, $b=\min\{1,a\}$ and fix a large
absolute $C_{\rm est}$ below. Follow Appendix~\ref{app:models} at
impossible prefixes and set ratios with zero denominator to zero.
Cache one independent reply per side and prefix on first use. Let
$\mathcal T$ be the entire cache (including unrevealed rows),
$\bar P,\bar Q$ its laws and $\E_{\rm ref}$ expectation over it.
Write $M=(P+Q)/2$, $\bar M=(\bar P+\bar Q)/2$, $\pi=(M+\bar M)/2$ and
\[
 d=\frac{P-Q}{2M},\qquad \alpha=\frac M\pi,\qquad
 \psi=\alpha|d|-\frac{|\bar P-\bar Q|}{2\pi}.
\]
Zeros persist, so $\supp\pi=\supp M$ almost surely. There $|d|\le1$,
$0<\alpha\le2$ and $|\psi|\le2$. Given $\mathcal T$,
$\E_\pi \psi=\Delta:=\tv(P,Q)-\tv(\bar P,\bar Q)$. Also
\begin{equation}\label{va:cache}
 \E_{\rm ref}\pi=M,\qquad \E_{\rm ref}\E_\pi \psi^2\le4b .
\end{equation}
Independence along each path and unbiasedness give the first identity.
For $a\ge1$ use $|\psi|\le2$. Otherwise Cauchy--Schwarz and $4\pi\ge P+Q$
give $\pi\psi^2\le (P-\bar P)^2/P+(Q-\bar Q)^2/Q$.
At each reachable prefix $u$, $\bar p_u$ is independent of $\bar P(u)$
and $\E_{\rm ref}\sum_z\bar p_u(z)^2/p_u(z)\le1+\sigma^2$.
Iterating from the last depth as in \citet[Lemma 6]{ptxz} gives
$\E_{\rm ref}\sum_x\bar P(x)^2/P(x)-1\le e^a-1\le2a$, and likewise for $Q$.

\hd{Reference estimate}
Average $|\bar P-\bar Q|/(2\bar M)$ on $N_r=\lceil C_{\rm est}/\e^2\rceil$
independent draws from $\bar M$ given $\mathcal T$. Choose a uniform
side per draw, following its cached rows and reading both sides.
The conditional mean is $\tv(\bar P,\bar Q)$ and variance at most
$1/(4N_r)$. The two supports cost at most $2\min\{N_r,2K^i\}$ calls
at depth $i$ almost surely. Return this estimate if $b\le\e^2/C_{\rm est}$.

\hd{Correction sample}
Otherwise draw $N=\lceil C_{\rm est} b/\e^2\rceil$ strings independently
from $\pi$ given $\mathcal T$. Choose a uniform source among
$P,Q,\bar P,\bar Q$ per draw. Follow cached sources directly.
For true sources set $r=\lceil\max(1,a)\rceil$, $w=a/r$, so
$b/2\le w\le b$ and $rb\le2a$. At each step draw from the average
of $r$ fresh replies. Save the probability used. This generates the
true law, at cost at most $(r+2)nN$ including both caches.
For each distinct $x$ keep its multiplicity $k_x$, first source and
any probabilities saved on that draw. Condition on $\mathcal F$
consisting of $\mathcal T$ and the ordered strings only. This fixes
the first indices. The retained data are independent across strings
since each draw was conditioned separately.

\subsection{Column averages and a single insertion density}

Fix $x$ with $M(x)>0$. An ordinary column for side $s$ has mass
$L_s$, the product of fresh $r$-reply averages along $x$ for that side.
A panel of size $t$ uses $t$ independent columns per side. With
$\bar L_s$ denoting their respective means put
\[
 Y_t=\frac{\bar L_+-\bar L_-}{2M},\qquad
 D_t=\frac{\bar L_++\bar L_-}{2M},\qquad
 V=w+\sum_s\frac{\Var L_s}{(2M)^2}.
\]
Write $\E$ for ordinary panel expectation at fixed $x$ in this construction.
The means are $d,1$ and
\begin{equation}\label{va:moments}
 \Var Y_t=\Var D_t=(V-w)/t,\qquad
 \E_M V\le w+\tfrac12\sum_{s,x}\frac{\Var L_s(x)}{P_s(x)}
 \le w+e^w-1\le e w .
\end{equation}
Indeed the recursion for \eqref{va:cache} now has row factor
$1+\sigma^2/r$. Averaging within rows before taking products is important
when $a$ is large.

\hd{Scoring rule}
Use the grid
\begin{equation}\label{va:grid}
 t_j=4^jk_x,\quad 0\le j\le J=\lceil\log_4\min(N,2K^n)\rceil .
\end{equation}
At level $j$ take two panels of size $t_j$, let $y_i$ be their absolute
$Y$ values, and $D$ their mean $D_{t_j}$. At either endpoint use
$Z=(y_1+y_2)/2$. At intermediate levels use
$Z=\min\{(y_1+y_2)/2,2y_1,2y_2\}$ if accepted and zero otherwise.
Every check uses new, independent panels as follows.
\begin{enumerate}
\item One vote at size $t$ reports the sign of $Y_t$ if
$|Y_t|\ge\sqrt{w/t}\,D_t$ and $Y_t\ne0$, and abstains otherwise.
A check passes when nine votes give the same nonzero sign.
\item Set $R=\lceil\log_{5/3}(J+1)\rceil$. Check once at each size
$t_j,t_{j-1},\ldots,t_{j-\min(j,R)+1}$ until a failure. Accept
if all pass.
\item On failure start afresh at size $t_j$ for $R$ checks.
Reject at the first prefix with pass fraction at most $3/4$.
Otherwise accept.
\end{enumerate}
For a refinement $j\ge1$ score the fine panels and also split each
side of each panel into four equal blocks. Score the four corresponding
pairs of coarse panels at level $j-1$, using independent checks throughout.
Write $Z_f,Z_c$ for the fine score and mean coarse score. The average
coarse mass equals the fine $D$ identically. Both scores lie in $[0,D]$.
\hd{Insertion and return value}
For each estimate, if the retained source is true side $s$, replace
one uniformly selected column among its $2t_j$ columns across both
panels by the entire saved column. If cached, use ordinary panels.
Insert before scoring, without touching check panels.
Given $\mathcal F$, the source posterior for true side $s$
is $P_s/(4\pi)$ and its saved column has density $L_s/P_s$
relative to an ordinary column, by the product of the token selection
probabilities. Zero-mass sources have zero posterior. Averaging over
positions and sources gives the single density
\begin{equation}\label{va:insert}
 \lambda(D)=\frac{\bar M+MD}{2\pi}=1+\frac{\alpha}{2}(D-1).
\end{equation}
Use the observable ratios
\[
 W_0=\frac{M Z-|\bar P-\bar Q|/2}{(MD+\bar M)/2},
 \qquad W_j=\frac{M(Z_f-Z_c)}{(MD+\bar M)/2}\quad(j\ge1).
\]
All tests are homogeneous and $M$ cancels from $MZ,MD$.
Both ratios are bounded by two. Zero density forces both numerators
to vanish. With $\E_\circ$ denoting inserted expectation for one
level, $\E_\circ W=\E[\lambda W]$ removes the common denominator
\emph{before} taking coarse marginals.

Use $W_0$ and independently select at most one refinement, choosing
$j$ with probability $4^{-j}$ for $1\le j\le J$ and none with the
remaining probability. Add $4^jW_j$ when selected. Reuse the saved
column, with independent positions and otherwise fresh draws. The
result $T_x$ satisfies, by telescoping under ordinary panels,
\begin{equation}\label{va:tel}
 \E[T_x\mid\mathcal F]=\E_\circ W_0+\sum_{j=1}^J\E_\circ W_j
 =\psi+\alpha(\E|Y_{t_J}|-|d|).
\end{equation}
Use independent tapes across distinct strings. Add $T=\sum_x k_xT_x/N$
to the reference estimate and project onto $[0,1]$.

\subsection{A summable tail bound}

For i.i.d.\ centered variables of variance at most $V$, let
$\bar\xi_t$ be their mean. For any $h>0$ on a factor-four grid,
\begin{equation}\label{va:tails}
 \sum_t th^2\Pr(|\bar\xi_t|\ge h)\lesssim V .
\end{equation}
Sum $th^2\le8V$ geometrically. Otherwise replace each $\xi$ by
$\xi'=\xi\1_{\{|\xi|\le th/4\}}$. Union bounding changes costs at most
$\E\sum_{t<4|\xi|/h}t^2h^2\lesssim V$. The mean shifts by at most
$4V/(th)<h/2$. The fourth moment of the centered truncated sum is
at most $16t\E(\xi')^4+3t^2V^2$ by independence. Markov's inequality
at $th/2$ bounds the remaining weighted sum by a constant times
\[
 \E\sum_{t\ge4|\xi|/h}\frac{\xi^4}{t^2h^2}
 +\sum_{th^2>8V}\frac{V^2}{th^2}\lesssim V .
\]
Call $td^2>4V$ strong and all other sizes weak. At strong sizes
$|Y_t-d|<|d|/4$ and $|D_t-1|<1/2$ suffice for a correct vote since
$w\le V$. If $\eta_t$ denotes the probability of any other vote
(including abstention), applying \eqref{va:tails} twice gives
\begin{equation}\label{va:strong}
 \sum_{\rm strong}td^2\eta_t\lesssim V,\qquad
 \sum_{\rm strong}\eta_t\lesssim1 .
\end{equation}
Rejection at such a size has probability $O(\eta_t)$ even if the
first sequence fails. Indeed, with single-check failure probability
$p\le9\eta_t$, group continuation prefixes of length $\ell$ by
$m=\lceil\ell/4\rceil$. At least $m$ failures are needed. For
$p\le1/32$ a union bound gives $4\sum_{m\ge1}(16p)^m\lesssim p$,
and for larger $p$ use one.
\subsection{Nearly unanimous votes near a tie}

Call a size exceptional if a single nonzero sign gets vote probability
greater than $5/6$. Let $e_t=t(\E|Y_t|)^2$. Averaging four independent
blocks gives $e_{4t}\le4e_t$ and \eqref{va:moments} gives $e_t\le5V$
on weak sizes.

\begin{lemma}[Skewed errors]\label{va:weak}
Over weak exceptional sizes, $\sum_t(e_t+w)\lesssim V$.
\end{lemma}
\begin{proof}
Put $q_t=\sqrt t\,\E|Y_t-d|$ and $h_t=\sqrt t\,|d|$. Then
$\sqrt{e_t}\le q_t+h_t$, $q_t^2\le V$ and $\sum_{\rm weak}h_t^2\lesssim V$.
On the dominant vote event $G$ of sign $s$,
$\sqrt t\,|Y_t|\ge\sqrt w\,D_t$, so
$(5/6)\sqrt w\le\sqrt{e_t}+\sqrt{wV/t}$ by Cauchy--Schwarz.
Since $\sum_t w/t\le4/3$, it suffices to sum $q_t^2$ at exceptional
weak sizes with $q_t>64 h_t$.

At such a size take $S=s(Y_t-d)$, $F=G^c\cap\{S<0\}$, $p=\Pr(F)$.
Since $\E S=0$ and $S\ge-|d|$ on $G$, we have
$m=|\E S\1_F|\ge q_t/(2\sqrt t)-|d|\ge31q_t/(64\sqrt t)>0$,
so $0<p\le1/6$. For $k$ independent blocks let $L\sim{\rm Bin}(k,p)$ count occurrences of $F$. The two conditional means are $-m/p$ and $m/(1-p)$, so conditioning on $L$ and applying Jensen gives
\[
 q_{kt}\ge\sqrt{t/k}\,\frac{m\,\E|L-kp|}{p(1-p)}
 \ge\frac{31}{64}q_t\,\frac{\E|L-kp|}{\sqrt k\,p(1-p)}.
\]
Uniformly for $0<p\le1/6$, the last ratio eventually exceeds $2.1$. Indeed along any violating sequence with $k\to\infty$, pass to a subsequence with $kp$ bounded or tending to infinity. In the first case $L=0$ alone gives at least $\sqrt k(1-p)^{k-1}\to\infty$. In the second, each centered summand divided by $\sqrt{kp(1-p)}$ is bounded by $1/\sqrt{kp(1-p)}\to0$. The normalized sum $Z$ therefore converges in law to a standard normal by the Lindeberg central limit theorem. Since $\E[|Z|\mathbf1_{\{|Z|>A\}}]\le1/A$, its absolute first moment converges as well. Thus the ratio has lower limit at least $\sqrt{2/\pi}/\sqrt{5/36}>2.1$.

Consequently $q_{kt}\ge(651/640)q_t$ for all $k$ above an absolute threshold. Split retained levels by index modulo a fixed integer $l$ with $4^l$ above that threshold. Within each group sum backwards geometrically from $q_t^2\le V$.

\end{proof}

At a nonexceptional size a check passes with probability at most
$\beta=(5/6)^9+(1/6)^9<1/5$ by convexity. Markov applied to four
raised to the number of passes bounds continuation survival through
$\ell$ checks by $[(1+3\beta)/4^{3/4}]^\ell\le(3/5)^\ell$.
At an intermediate weak level, with $l=\min(j,R)$, acceptance has
probability at most
\[
 (3/5)^R+\beta^l+
 \sum_{i=0}^{l-1}\beta^i\1_{\{t_{j-i}\ \text{exceptional}\}} .
\]
The first term covers continuation at a nonexceptional size. The
sum covers reaching the first exceptional size, including $i=0$.
Independent checks and $Z^2\le4y_1y_2$ give $t_j\E Z^2\le4e_{t_j}$
times this probability. The first two terms sum to $O(1)$ since
$J(3/5)^R\le1$. For the sum use $e_{t_j}\le4^i e_{t_{j-i}}$,
$4\beta<1$ and Lemma~\ref{va:weak}. Including both possible weak
endpoints by \eqref{va:moments} gives $\sum_{\rm weak}t_j\E Z^2\lesssim V$.
\subsection{Summing refinement variances}

\begin{lemma}[Second moments after insertion]\label{va:inserted}
Given $\mathcal F$, for each distinct string,
\begin{equation}\label{va:second}
 \sum_{j=1}^J t_j\E_\circ W_j^2\lesssim\alpha V,\qquad
 \E_\circ(W_0-\psi)^2\lesssim\alpha V/t_0 .
\end{equation}
\end{lemma}
\begin{proof}
First show $\sum_j t_j\E(Z_f-Z_c)^2\lesssim V$ on ordinary panels.
Weak fine sizes follow from the previous sum by Jensen, since their
coarse blocks are weak and the weight increases by four. At a strong
fine size require all ten panel values $Y$ within $|d|/4$ of $d$
and all necessary gates open. The clip is then inactive
($5/4<2\cdot3/4$), signs agree and $Z_f-Z_c=0$ exactly.
Failure $F_j$ satisfies $\sum_{\rm strong}t_jd^2\Pr(F_j)\lesssim V$
by \eqref{va:tails}, \eqref{va:strong} and the rejection bound, counting
a weak predecessor at the unique crossing trivially since $t_jd^2\le16V$.

On failure bound the squared difference by twice the fine square plus
twice the mean of the coarse squares. Scores up to $8|d|$ cost
$O(d^2\Pr(F_j))$ in expectation. Larger endpoint scores are at most
twice the largest absolute panel error, covered by \eqref{va:moments}
since endpoints occur boundedly often. A larger intermediate score
at size $t\in\{t_j,t_j/4\}$ forces both $y_i>4|d|$, hence
$y_i\le2|Y_t^{(i)}-d|$. Independence and clipping give
\[
 \E[Z^2\1_{\{Z>8|d|\}}]\le
 16\big(\E[|Y_t-d|\1_{\{|Y_t-d|>|d|\}}]\big)^2
 \le16(V/(t|d|))^2 .
\]
After weighting, $\sum_{\rm strong}V^2/(t_jd^2)\lesssim V$.

Now $\lambda W_j=\alpha(Z_f-Z_c)$ and $\lambda\ge\alpha D/2$.
Splitting at $D=1/2$ and using $|Z_f-Z_c|\le D$ gives
\[
 \lambda W_j^2\le4\alpha(Z_f-Z_c)^2+\alpha\1_{\{D<1/2\}} .
\]
Apply \eqref{va:tails} to the two panels at threshold $1/2$.
For $U=W_0-\psi$, \eqref{va:insert} gives simultaneously
\[
 \lambda U=\alpha[Z-|d|-(D-1)\psi/2],\qquad
 U=\alpha[Z-|d|-(D-1)W_0/2].
\]
These identities also hold at zero density. Multiply them and use
$|W_0|,|\psi|\le2$ and $\big|Z-|d|\big|\le\sum_i|Y_{t_0}^{(i)}-d|/2$
to get $\E[\lambda U^2]\lesssim\alpha^2 V/t_0$.
\end{proof}

\subsection{Error and number of calls}

\hd{Averaging over distinct strings}
Before capping, \eqref{va:second} and selection give
$\E[(T_x-W_0)^2\mid\mathcal F]=\sum_{j=1}^J4^j\E_\circ W_j^2
\lesssim\alpha V/t_0$. Add the base by $(r+s)^2\le2r^2+2s^2$
to allow dependence. For bias use \eqref{va:tel} and \eqref{va:moments}.
Thus, since $\alpha\le2$,
\[
 \Var(T_x\mid\mathcal F)+4^J|\E[T_x\mid\mathcal F]-\psi(x)|^2
 \lesssim\alpha(x)V(x)/t_0(x).
\]
Sum over distinct sampled $x$ and set $\psi_N=\sum_x k_x\psi(x)/N$.
Given $\mathcal F$ the distinct
strings have independent estimates. Apply Cauchy--Schwarz to the bias
sum over at most $\min\{N,2K^n\}\le4^J$ strings, obtaining
\[
 \E[(T-\psi_N)^2\mid\mathcal F]
 \lesssim\sum_x (k_x/N)^2\alpha(x)V(x)/t_0(x)
 \le \frac 1{N^2}\sum_x k_x\alpha(x)V(x).
\]
The last sum has conditional mean $N\E_M V\le eNw$ given the cache by
\eqref{va:moments}. Also $\E(\psi_N-\Delta)^2\le4b/N$ by conditional i.i.d.\
sampling and \eqref{va:cache}. Hence $\E(T-\Delta)^2\lesssim b/N
\le\e^2/C_{\rm est}$.

When omitting the correction, \eqref{va:cache} gives
$\E\Delta^2\le4b\le4\e^2/C_{\rm est}$ by Jensen.
Including the reference error of mean square at most $1/(4N_r)$ and
projecting onto $[0,1]$ gives mean squared error at most
$C\e^2/C_{\rm est}$ in either branch. The absolute $C$ is independent
of $C_{\rm est}$, which we now fix to make this at most $\e^2/16$.

\hd{Cost of checks}
Let $g_j$ count expected check calls per score at fixed $x$ in units
of $2nrt_j$, with $g_0=g_J=0$. The first sequence costs $O(1)$
by geometric spacing. The second costs at most $9R$, with bounded
expectation at nonexceptional sizes. Lemma~\ref{va:weak} bounds the
number of exceptional weak sizes by $CV/w$. Among larger sizes
$t_jd^2>4V$, only the first $R$ can check a weak size. Each larger
size occurs in at most $R$ first sequences, so the remaining start
probabilities sum to at most $9R\sum_{t:\,td^2>4V}\eta_t=O(R)$
by \eqref{va:strong}. Thus
\begin{equation}\label{va:cost}
 \sum_{j=0}^J g_j\le C(J+1+RV/w+R^2)
 \le C'(J+1)V/w ,
\end{equation}
using $V\ge w$ and $R^2\le C(J+1)$.

\hd{Total and hard budget}
Each chosen level uses at most $4nrt_j$ initial calls, also supplying
the four coarse scores when $j>0$. Checks are independent of insertion.
Since $4^{-j}t_j=t_0$ and $t_0=k_x$, \eqref{va:cost} bounds
the conditional expected cost per distinct $x$ including generation by
\[
 (r+2)nk_x+4nrt_0+\sum_{j=1}^J4^{-j}nrt_j(4+2g_j+2g_{j-1})
 \lesssim nr k_x(J+1)V/w .
\]
By \eqref{va:cache} and \eqref{va:moments},
$\E\sum_x k_xV(x)=N\E_{\rm ref}\E_\pi V=N\E_M V\le eNw$.
Use $N\le2C_{\rm est}b/\e^2$ and $rb\le2a$, then include reference calls to bound
expected cost by
\[
 C_1\left[\sum_{i=0}^{n-1}\min\{K^i,\e^{-2}\}
       + n^2\sigma^2(J+1)/\e^2\right]
\]
for absolute $C_1$, taking $J=0$ without correction.
Cap all calls at the ceiling of twelve times this bound, returning
$1/2$ before exceeding it. Coupling to the uncapped run and applying
Markov to cost and squared error gives failure probability at most
$1/12+1/16<1/6$. Since $J+1\lesssim_K1+\min\{n,\log(1/\e)\}$ by
\eqref{va:grid}, this proves Lemma~\ref{va:upper}.

\section{A multiscale lower bound from two phase trees}\label{app:hidden}

In this appendix write $L=\log(en)$, $a=n\sigma^2$, $G=\log(e+a)$ and
$J(n,z)=1+\min\{n,\log(1/(\e z))\}$.

\begin{lemma}[Two phase trees]\label{sn:main}
There is an absolute $c>0$ with the following properties.
If $\e L\le c$, at every length
\begin{equation}\label{sn:all}
 \BS\gtrsim \frac{n^2 J(n,L)}{\e^2 L},
 \qquad
 \BN\gtrsim_K \BE+\frac{n^2\sigma^2 J(n,L)}{\e^2 L}.
\end{equation}
The Sampling bound uses only two tokens.
If $0<\rho<1$ is fixed, $\e^{-2}\le K^{(1-\rho)n}$ and $\e G\le c$, then
\begin{equation}\label{sn:slack}
 \BN\gtrsim_{K,\rho}
 \frac{n}{\e^2}\left[1+\frac{a}{G}
                    \left(1+\log\frac1{\e G}\right)\right].
\end{equation}
\end{lemma}

The same circle convolution gives both the TV gap and the information
bound. It squares the real Fourier coefficients of the mean block
transform and lets us differentiate each block likelihood once.

\subsection{The pair of trees and its signal}

Take a large integer $d$, $N=3d$, $I=n-4N\ge0$, $0<b\le1$,
$1\ll T\le N$, $h=b/\sqrt T$. Both laws start with a uniform address
in $[K]^I$. Independently at each address concatenate two binary blocks
of length $2N$ with entrance angles $x,t-x$ modulo $2\pi$, $x$ uniform.
Draw their trees independently given these angles. The second block
ignores all first-block symbols.

\hd{Rows of one block}
For $y\in\{-1,1\}$ use $(p_X(y),q_X(y))=(e^{yX},e^{-yX})/(2\cosh X)$.
In the first $N$ (ordinary) levels draw
independent parameters $X_u$ with density
$e^{-b^2/(2N)}\cosh(X)\varphi_{b/\sqrt N}(X)$, normalized by the
Gaussian moment formula for the centered normal density $\varphi_s$
of standard deviation $s$. Edge $y$ adds $yX_u/h$ to the angle.
At each leaf of angle $\theta$ independently choose a uniform position
in the last $N$ symbols and a fair direction $\xi$. Use parameter
$\xi h r(\theta)$ there, with $r$ taking representatives in $[-\pi,\pi)$,
and fair signs elsewhere. Suffix rows ignore earlier suffix symbols.
All choices persist across visits. In particular, different first-block
strings at one address use the same second tree.

For $\sigma^2>0$ give exact address rows and empirical frequencies of
$M=\lceil1/\sigma^2\rceil$ fresh signs per block query, including fair
rows. Full binary support gives expected chi-square error $1/M\le\sigma^2$.
For Sampling use binary addresses and $M=1$. Generate fair address replies
on an independent tape, included in the seed for analysis. Invalid requests
return a public null. All calls count.

\hd{Mean separation}
Let $D$ denote realized TV at an address, $\mu_u$ its mean at
$t=\pm u/h$ with equal probabilities. For $0\le u\le h/4$ we claim
\begin{equation}\label{sn:gap}
 \mu_u-\mu_0\gtrsim u/\sqrt T,\qquad \E D^2\lesssim b^2.
\end{equation}
Along each ordinary path the geometric edge weights cancel the prior
$\cosh$ factors, giving mass $2^{-N}e^{-b^2/2}$ with normalized
half log ratio $Z\sim\mathcal N(0,b^2)$. At the distinguished position
the two signs have equal geometric weights and opposite half log ratios.
Summing paths gives the mean geometric transform of one block
\[
 A(x,w)=e^{-b^2/2}\E[e^{iwZ}g_w(x+Z/h)],\qquad
 g_w(v)=\sech(h r(v))\cos(w h r(v)).
\]
Use normalized circle measure and put $\widehat g_w(j)=\int
g_w(x)e^{ijx}\,dx/(2\pi)$. Shifting $x$ by $Z/h$ gives
\[
 A_j(w)=\int A(x,w)e^{ijx}\,\frac{dx}{2\pi}
       =e^{-b^2/2}e^{-b^2(w-j/h)^2/2}\widehat g_w(j)\in\R
\]
since $g_w$ is real and even. The two block transforms multiply on
each input. Conditional independence and averaging over $x$ give
$(A*A)(t,w)$ with coefficients $A_j(w)^2=|A_j(w)|^2$.
Averaging over $t=\pm u/h$ in \eqref{eq:corner} and \eqref{eq:fourier} yields
\[
 \mu_u-\mu_0=\int_{\R}\sum_{j\in\mathbb Z}
   |A_j(w)|^2[1-\cos(ju/h)]\,\frac{dw}{\pi(1+w^2)} .
\]
Parseval gives $\sum_j|A_j(w)|^2\le1$, justifying interchange.
For $u>0$ keep $h/u\le j\le2h/u$ on disjoint bands
$|w-j/h|\le1/(4b)$. There $\|g_w-\cos(j\,\cdot)\|_\infty
\le\pi^2/(2T)+\pi/(4\sqrt T)\le1/4$ for large $T$.
Thus $|\widehat g_w(j)|\ge1/4$ and $|A_j(w)|\gtrsim1$.
Since $1\le ju/h\le2$ and $|w|\le3/u$, the $j$ term contributes
$\gtrsim u^2/b$ on its band. Summing over $\gtrsim h/u$ integers
gives a gap of order at least $hu/b=u/\sqrt T$.
For realized affinity $F$, Cauchy--Schwarz gives $D^2\le2(1-F)$.
At $w=0$, $\E F\ge e^{-b^2}\sech^2(\pi h)$, proving the second bound
by $\log\cosh v\le v^2/2$.

\subsection{An exact representation of the suffix replies}

At one address consider a strategy using empirical replies with bounded
query count $\tau$, possibly zero. For analysis retain ordered signs,
reversing those from $Q$, and flag hits of the distinguished position.
The strategy sees only the original replies.
Averaging a leaf's persistent direction gives the likelihood of its
hit signs $w$,
\[
 P_\theta(w)=2^{-|w|}\sech^{|w|}(h r(\theta))
                      \cosh\!\left(h r(\theta)\sum_{y\in w}y\right).
\]
This strictly dominates $C(w)=2^{-|w|}c_1^{|w|}$,
$c_1=e^{-6h^2}$, for nonempty $w$ since $\log\cosh(\pi h)\le\pi^2h^2/2$.

Start each leaf inactive. At each hit while inactive, with probability
$c_1^M$ return $M$ fair signs and stay inactive. Otherwise activate
permanently. Retain activation flags for analysis.
On activation and each later hit draw batch $v$ with probability
\[
 \frac{P_\theta(wv)-C(wv)}{P_\theta(w)-c_1^M C(w)} .
\]
The numerator is positive and sums to the denominator over $v$.
The inactive and active masses of history $w$ are $C(w)$ and
$P_\theta(w)-C(w)$, initially $1,0$. Indeed the decision transfers
$(1-c_1^M)C(w)$ to the active state, giving it exactly the denominator
as mass. After drawing $v$ the active mass is the numerator and the
inactive mass is $2^{-M}c_1^M C(w)=C(wv)$.
Fix the seed, ordinary parameters, positions and compatible ordered
signs. Actions depend only on empirical replies, so even with interleaving
we can sum activation histories leaf by leaf, restore side signs and
project to empirical replies without conditioning on final counts.

Let $H$ count activated leaves in both blocks and $\nu=\min\{1/N,Mh^2\}$.
For any entrance distribution and bounded stopping time in this enhanced record,
\begin{equation}\label{sn:count}
 \E H\lesssim \nu\E\tau,\qquad
 \E H^2\lesssim \nu^2\E\tau^2+\nu\E\tau .
\end{equation}
Misses give fair signs, leaving an unhit mark uniform among uninspected
positions. Each leaf activates at most once, on a hit, so
Lemma~\ref{lem:hits} gives both bounds with $\nu$ replaced by $1/N$.
For the other bound, pad to the horizon. Given the past, the probability
$a_i$ of activation at call $i$ satisfies
$a_i\le(1-c_1^M)\1_{\{i\le\tau\}}\le6Mh^2\1_{\{i\le\tau\}}$. Thus
$\E(H-\sum_i a_i)^2\le\E\sum_i a_i=\E H\le6Mh^2\E\tau$
by martingale orthogonality. Add back $\sum_i a_i\le6Mh^2\tau$.

\subsection{Bounding the curvature by cutting the tree twice}

Fix a compatible record including seed, signs and flags. As in
\eqref{ph:node}, group all $k_u$ ordinary signs at node $u$, with sum
$s_u$ and $k=\sum_u k_u$ in one block. Multiplying the prior at $u$ by
the likelihood of just these signs and normalizing gives a density
$p_u$ for $z=X_u/h$ with
\begin{equation}\label{sn:posterior}
 \log p_u(z)=\mathrm{const}-\frac{N}{2T}z^2+h s_u z
               +(1-k_u)\log\cosh(hz),\qquad W_u=N/T+h^2 k_u .
\end{equation}
Thus $-W_u\le(\log p_u)''\le0$ since $N/T\ge1\ge h^2$.
Compatibility, positions and inactive leaves contribute constants.
Active factors $F_v$ are positive, bounded and periodic, continuous at
the cut by direction symmetry. With $y_v(u)$ the edge sign toward $v$,
the block likelihood up to constants is
\[
 \mathcal L(x)=\int\prod_{v\ {\rm active}}
 F_v\left(x+\sum_{u\prec v}y_v(u)z_u\right)\prod_u p_u(z_u)\,dz_u .
\]

\begin{lemma}[Two cuts]\label{sn:curv}
Let $H_1\le 2^{d/4}$ be the number of activated leaves of this block.
Then $f=\log\mathcal L$ is smooth and, for an absolute $\delta_1>0$,
\begin{equation}\label{sn:charge}
 \sup_x[-f''(x)]\lesssim h^2 k/N^2+e^{-\delta_1 T}H_1 .
\end{equation}
\end{lemma}
\begin{proof}
\hd{Common translation}
Select $R\le2^{l/4}$ endpoints $l$ levels below a node, $d/3\le l\le d$.
We need $|D_u|\le2/l$ with $\sum y(u)D_u=1$ along each selected path.
At each split assign the sign leading to more selected endpoints,
breaking ties arbitrarily. A step against this sign at least halves
the count remaining on the path. There are at most $l/4$ such steps,
so the running sum of agreements minus disagreements reaches
$\lceil l/2\rceil$. Stop assigning along each path at its first such
prefix. Divide assigned signs by this threshold and put $D_u=0$ elsewhere.

Substitute $z_u-xD_u$ for $z_u$ to freeze the selected entrances.
At most $Rl$ coefficients are nonzero, so over these levels
\begin{equation}\label{sn:translate}
 0\le-\partial_x^2\sum_u\log p_u(z_u-xD_u)
 \le\sum_u W_uD_u^2\lesssim R/T+(h^2/N^2)\sum_u k_u .
\end{equation}
In disjoint bottom subtrees of depth $d$ this freezes all active factors
even for an entrance farther up. Thus the integral is smooth by
differentiating densities alone, each derivative on compact $x$-intervals
dominated by a polynomial times a Gaussian for this fixed record.
We use the log integral identity
$f''=\E_x\ell''+\Var_x(\ell')$ for log integrand $\ell$ and
expectation $\E_x$ under its normalized weight.

\hd{Two cuts}
Write $H_v,k_v^{\rm tot},f_v$ for active leaf count, ordinary sign count
and log likelihood below $v$. Ignore $H_v=0$. Set
$c_0=1/2304$, $\delta_1=c_0/10$. At depth $d$ call $v$ heavy if
$H_v>e^{\delta_1 T}$ or $h^2 k_v^{\rm tot}>N^2/T$, and light otherwise.
At most $e^{-\delta_1T}H_1+Th^2 k/N^2$ roots are heavy.

Below a light $v$ cut again at depth $2d$. For each nonempty subtree
$i$ at this cut, the bottom translation \eqref{sn:translate} and
lightness give $\sup(-f_i'')\lesssim H_i/T+h^2 k_v^{\rm tot}/N^2
\le (H_i+1)/T$. The periodic derivative $f_i'$ has mean zero and
can decrease only at this rate. Hence
$\Lip_\circ(f_i)\le\pi\|f_i'\|_\infty\le2\pi^2\sup(-f_i'')\lesssim H_i^3$.

\hd{Light roots}
Let $w$ range over nonempty descendants $d_0=\lfloor d/2\rfloor$ levels
below $v$ (those with $H_w>0$). From $w$ to the second cut apply
\eqref{ph:rec} and Lemma~\ref{ph:contraction} with
$\beta_u^2=1/W_u\le1$ by \eqref{sn:posterior}. By \eqref{ph:induct},
\begin{equation}\label{sn:lip}
 \Lip_\circ(f_w)\lesssim\left(
 \sum_{i\succeq w} H_i\exp\!\left\{-\frac1{48}\sum_{u\in[w,i)}\frac1{W_u}\right\}
 \right)^3.
\end{equation}
The path sum is at least $(d-d_0)^2/(dN/T+h^2 k_v^{\rm tot})\ge T/48$
by Cauchy--Schwarz and lightness.
Thus $\sum_w\|f_w'\|_\infty\lesssim(H_v e^{-c_0T})^3$.

To turn this derivative bound into a curvature bound, split the
entrance shift as $x+s$. Translate the first $d_0$ levels below $v$
by $-sD$, possible since $\#\{w\}\le H_v\le e^{\delta_1T}\le2^{d_0/4}$.
Writing $a_w(z)=\sum_{u\in[v,w)}y_w(u)z_u$ gives
\[
 f_v(x+s)=\log\int \exp\Big\{\sum_w f_w(x+a_w(z))\Big\}
                 \prod_u p_u(z_u-sD_u)\,dz_u .
\]
The $x$ and $s$ derivatives of the log integrand are
$U=\sum_w f_w'(x+a_w(z))$ and $S=\partial_s\sum_u\log p_u(z_u-sD_u)$.
Its mixed derivative vanishes. Taking $\partial_x\partial_s$ and
$\partial_s^2$ at $s=0$ thus gives
\[
 f_v''(x)=\operatorname{Cov}_x(U,S)=\E_x\partial_s S+\Var_x(S).
\]
Where $f_v''<0$, \eqref{sn:translate} gives
$\Var_x(S)\le-\E_x\partial_s S\lesssim H_v/T$.
Cauchy--Schwarz now gives
\[
 -f_v''(x)\le\|U\|_\infty\sqrt{\Var_x(S)}
 \lesssim(H_v e^{-c_0T})^3\sqrt{H_v/T}\lesssim e^{-\delta_1T},
\]
using $H_v\le e^{\delta_1 T}$ and $\delta_1=c_0/10$.

\hd{Above the first cut}
Translate the top $d$ levels to freeze the $R\le H_1$ heavy roots.
Light entrances are affine with speed at most $1+2d/d=3$.
There are at most $H_1$ light roots. Applying \eqref{sn:translate}
above the cut and inserting the heavy count bound gives
\[
 -f''\le-\E_x\ell''\lesssim R/T+h^2 k/N^2+H_1 e^{-\delta_1 T}
 \lesssim h^2 k/N^2+H_1 e^{-\delta_1 T}.
\]
\end{proof}

\subsection{Summing the information over scales}

Put $\lambda=M/N^2$, $H_\star=\lfloor2^{d/4}\rfloor$,
$\gamma=(\log2)/100$ and $\eta=\max\{\e,b e^{-\gamma N}\}$.
Use all scales
\begin{equation}\label{sn:scales}
 u_j=2^{1-j}h/4\ge C_0\eta\sqrt T,\qquad 1\le j\le J .
\end{equation}
Take $C_0$ large enough that $\Delta_j=\mu_{u_j}-\mu_0\ge32\e$
by \eqref{sn:gap}. We will ensure $J\ge1$ and
\begin{equation}\label{sn:pay}
 e^{-\delta_1T}\nu\lesssim h^2\lambda .
\end{equation}

Let $R_u$ be the empirical record law at $t=\pm u/h$ with equal
probabilities. For one strategy with bounded count $\tau$ we claim
\begin{equation}\label{sn:sum}
 \sum_{j=1}^J u_j^{-2}\mathsf{Hel}^2(R_0,R_{u_j})
 \lesssim \lambda\E_0\tau,\qquad
 \mathsf{Hel}^2(P,Q)=\int(\sqrt{dP}-\sqrt{dQ})^2 .
\end{equation}
Fix the seed and average at the end since records include it.
For an integer $r\ge0$ stop the enhanced run at the first of natural
termination, $H=H_\star$ and $r$ requests. Record the count $\tau'$
and whether the strategy would continue. Each batch activates at most
one leaf, so Lemma~\ref{sn:curv} applies to both blocks.
The seed, replies and flags fix all actions and stopping decisions.
Hence the stopped laws have finite common support. For each record,
integrating the uniform entrance gives its positive mass
$p_t=(L_1*L_2)(t)$, where $L_i$ are the two block likelihoods with
angle-independent factors absorbed into $L_1$.

\hd{An even perturbation}
For each record put $\kappa=\max_{i=1,2}\sup[-(\log L_i)'']$.
There are at most $M\tau'$ ordinary signs, giving
$\kappa\lesssim h^2\lambda\tau'+e^{-\delta_1T}H$ by \eqref{sn:charge}.
Thus \eqref{sn:count} and \eqref{sn:pay} yield under every $t$ or mixture
\begin{equation}\label{sn:moment}
 \E\kappa^2\lesssim h^4\lambda^2\E[(\tau')^2]+h^2\lambda\E\tau' .
\end{equation}
Since $(L_i')^2/L_i\le L_i''+\kappa L_i$, Cauchy--Schwarz for
$p_t'=(L_1'*L_2)(t)$ gives $(p_t')^2/p_t\le p_t''+\kappa p_t$.
For $p_t''=(L_1'*L_2')(t)$ the same argument gives
\[
 \frac{(p_t'')^2}{p_t}
 \le\left(\frac{(L_1')^2}{L_1}*\frac{(L_2')^2}{L_2}\right)(t)
 \le [(L_1''+\kappa L_1)*(L_2''+\kappa L_2)](t)
 =p_t^{(4)}+2\kappa p_t''+\kappa^2p_t
\]
by periodic integration by parts. Both bounds pass to the even mixture
$q_t=(p_t+p_{-t})/2$ by convexity of $z^2/y$ for $y>0$.
Write $q=q_t$. Use the first bound on the second derivative of
$\sqrt q$ and complete the square in the second bound to get
\[
 q''-\kappa q\le 4\sqrt q\,(\sqrt q)''=2q''-(q')^2/q\le2q'',
 \qquad
 \frac{(q''-\kappa q)^2}{q}\le q^{(4)}+2\kappa^2 q .
\]
Thus $2|(\sqrt q)''|\le |q''-\kappa q|/\sqrt q+\kappa\sqrt q$.
Summing over records cancels $\sum q^{(4)}=\partial_t^4 1=0$, so
\begin{equation}\label{sn:rootder}
 \|\partial_t^2\sqrt{q_t}\|_2
 \le \tfrac12(1+\sqrt2)\big(\E_{q_t}\kappa^2\big)^{1/2}.
\end{equation}

\hd{Stopping and restoring the record}
For $u=u_j$ take $b_j=c_2/(\lambda u^2)$, $r=\lfloor b_j\rfloor$,
and write $W(v)=\lambda^2v^2+(\lambda/h^2)v$.
Since $(\sqrt{q_t})'|_{t=0}=0$, integrating twice and using
\eqref{sn:rootder} and \eqref{sn:moment} gives
\[
 D_j:=\sup_{0\le t\le u/h}\|\sqrt{q_t}-\sqrt{q_0}\|_2^2
 \lesssim (u/h)^4\sup_{0\le t\le u/h}\E_{q_t}\kappa^2
 \lesssim u^4\sup_{0\le t\le u/h}\E_{q_t} W(\tau').
\]
For every nonnegative function $V$ of the stopped record in this range,
\[
 \E_{q_t}V\le2\E_{q_0}V+2\|V\|_\infty D_j
\]
by writing $\sqrt{q_t}=\sqrt{q_0}+(\sqrt{q_t}-\sqrt{q_0})$.
Apply this to $V=W(\tau')$. Since $\tau'\le\tau\wedge b_j$ and
$u^4W(b_j)=c_2^2+c_2 u^2/h^2$, a small absolute $c_2$ lets us absorb
the $D_j$ term. On extending the null run to completion we get
\[
 D_j\lesssim u^4\big[\lambda^2\E_0[(\tau\wedge b_j)^2]
                           +(\lambda/h^2)\E_0\tau\big].
\]
For $r=0$ the seed determines the stopped record and $D_j=0$.

Now take $V=\1_{A_j}$ for the recorded event that the strategy would
continue. On $A_j^c$ the enhanced record is complete and contributes
at most $D_j$ to full squared Hellinger distance. All extensions on
$A_j$ together contribute at most
$q_0(A_j)+q_{u/h}(A_j)\le3q_0(A_j)+2D_j$.
Under the null this event requires $\tau>b_j$ or at least $H_\star$
activations on the full run. Markov's inequality, \eqref{sn:count} and
projection from full enhanced to empirical records therefore give
\[
 \mathsf{Hel}^2(R_0,R_u)\lesssim
 D_j+R_0(\tau>b_j)+\nu\E_0\tau/H_\star .
\]
Multiply by $u_j^{-2}=\lambda b_j/c_2$ and sum. Since
$u_j^2\lambda^2=c_2\lambda/b_j$ and $b_{j+1}=4b_j$, use
\[
 \sum_j\left[\frac{(v\wedge b_j)^2}{b_j}
             + b_j\1_{\{v>b_j\}}\right]\lesssim v
 \quad(v\ge0),\qquad \sum_j u_j^2/h^2\lesssim1 .
\]
The ranges $b_j<v$ and $b_j\ge v$ cost at most $8v/3$ and $4v/3$.
Finally $\nu\le Mh^2$, $b/\eta\le e^{\gamma N}$ and
$H_\star=\lfloor2^{N/12}\rfloor$ give
\[
 \frac{\nu}{H_\star}\sum_j u_j^{-2}
 \lesssim\frac{Mh^2}{H_\star\eta^2 T}
 \le \lambda\frac{N^2e^{2\gamma N}}{H_\star T^2}
 \lesssim\lambda ,
\]
proving \eqref{sn:sum}.

\subsection{Combining the addresses}\label{sn:addresses}

Independently at each address give scale $u_j$ prior mass $\pi_j\pm z_j$
and put the rest at zero, where $\pi_j=1/(2J)$ and
$z_j=4\e/(J\Delta_j)\le\pi_j/4$. Full TV averages over $K^I$ addresses.
Its means differ by $2\sum_j z_j\Delta_j=8\e$ and both variances are
at most $C b^2/K^I$ by \eqref{sn:gap}.

\hd{One address}
Let $f_j,f_0$ be the densities of $R_{u_j},R_0$ relative to a common
measure $\zeta$.
For any such record laws and positive weights summing to $1/2$ with
$|z_j|\le\pi_j/4$, the mixture densities satisfy
\[
 g_\pm=\sum_j\pi_j(f_j+f_0)\pm\sum_j z_j(f_j-f_0)
 \ge \tfrac34\sum_j\pi_j(f_j+f_0).
\]
Bound relative entropy by chi-square and apply weighted Cauchy--Schwarz
to the difference $2\sum_j z_j(f_j-f_0)$. This gives
\[
 \kl(g_+\Vert g_-)
 \le\frac{16}3\sum_j\frac{z_j^2}{\pi_j}
 \int_{f_j+f_0>0}\frac{(f_j-f_0)^2}{f_j+f_0}\,d\zeta
 \le\frac{32}3\sum_j\frac{z_j^2}{\pi_j}\mathsf{Hel}^2(R_0,R_{u_j})
\]
since $(\sqrt x+\sqrt y)^2\le2(x+y)$. Here
$z_j^2/\pi_j\lesssim\e^2 T/(Ju_j^2)$ by \eqref{sn:gap} and
$g_+\ge3f_0/8$, so \eqref{sn:sum} gives
$\kl(g_+\Vert g_-)\lesssim(\e^2 T\lambda/J)\E_+\tau$.

\hd{Interleaving}
We adapt the coin argument of
\citet[extended version, Lemmas 17--18]{leevaliant}.
Let $G_\pm$ be the global record laws including the seed. For the
subsequence $r_o$ at address $o$, let $A_o^\pm(r_o)$ be the likelihood
of its replies for the listed requests, averaged over that address's prior.
The seed and replies fix all actions and stopping decisions. Hence
on every compatible record $r$ the independent address priors and
the common public replies give
\[
 \log\frac{dG_+}{dG_-}(r)=\sum_o\log\frac{A_o^+(r_o)}{A_o^-(r_o)} .
\]
To average the $o$th term under $G_+$, fix the seed and all outside
inputs and random tapes. Replay outside calls as local replies arrive.
This defines one local strategy under either prior at $o$.
On its compatible subsequences the two record masses are exactly
$A_o^\pm(r_o)$, since replay also determines when local calls cease.
Thus the conditional mean of this term is the local relative entropy.
Average the local bound and sum, using the hard budget $B$ for the
counts $\tau_o$, to get
\[
 \kl(G_+\Vert G_-)\lesssim
 \frac{\e^2 T\lambda}{J}\sum_o\E_+\tau_o\le\frac{C\e^2 T\lambda B}{J}.
\]

If $b^2/(K^I\e^2)=o(1)$, Chebyshev places TV within $2\e$ of its mean
with probability $1-o(1)$. Thresholding a successful estimate at the
midpoint tests with success at least $2/3-o(1)$ on each side.
Pinsker's inequality forces
\begin{equation}\label{sn:budget}
 B\gtrsim \frac{N^2 J}{M\e^2 T}.
\end{equation}

\begin{proof}[Choice of parameters for Lemma~\ref{sn:main}]
Fix a sufficiently large absolute $A\ge2/\delta_1$, then
$0<c\le\min\{1/16,1/(8C_0 A)\}$.
For \eqref{sn:all} take $d=\lfloor n/15\rfloor$, $T=A L$,
$b=\min\{1,\e e^{\gamma N}\}$. Then $I\ge N$,
$b^2/(K^I\e^2)\le e^{2\gamma N}/2^N=o(1)$ and \eqref{sn:pay}
follows from $\nu\le Mh^2$ and $N^2e^{-\delta_1 T}\le1$.
For \eqref{sn:slack} take $d=\lfloor\rho n/15\rfloor$, $T=A G$, $b=1$.
Then $K^I\e^2\ge K^{\rho n-4N}\ge K^N$, while $\nu\le1/N$ gives
\eqref{sn:pay} since $T e^{-\delta_1 T} N/M\le T e^{-\delta_1 T}a=O(1)$.

We have $T\le N$ above an absolute length threshold in the first case
and one depending on $K,\rho$ in the second since $a\le(K-1)n$.
In both cases $b/\eta=\min\{1/\e,e^{\gamma N}\}$, so \eqref{sn:scales} gives
\[
 J=1+\lfloor\log_2(b/(4C_0\eta T))\rfloor
 \asymp 1+\min\{N,\log(1/(\e T))\}
\]
since $4C_0\e T\le1/2$ and $\log(4C_0 T)=o(N)$.
Thus $J\asymp J(n,L)$ in the first case. In the second
$J\asymp_{K,\rho}1+\log(1/(\e G))$ since
$\log(1/\e)\le(1-\rho)n\log K/2$. Apply \eqref{sn:budget} with
$1/M\ge\sigma^2/K$ for positive noise, or $K=2$, $M=1$ for Sampling
at every support bound. In both noisy bounds add $\BN\ge\BE$,
which also suffices at zero noise. Under the depth condition in
\eqref{sn:slack} the final $\lfloor\rho n\rfloor$ terms of
\eqref{eq:exact} each equal $\e^{-2}$.

For bounded lengths \eqref{sn:slack} follows from $\BE\ge1$ and the
depth condition. For \eqref{sn:all} use the first-row pair of Section~\ref{app:binary}, valid at any length for $\e\le1/12$. Simulating each noisy reply by $M$ fresh binary samples yields $\BN\gtrsim1/(M\e^2)\gtrsim_K\sigma^2/\e^2$ for $\sigma^2>0$, and the same pair gives $\BS\gtrsim1/\e^2$.

\end{proof}

\subsection{Combining the rates}\label{app:rates}
Fix $K$ and take $\e$ sufficiently small.

\hd{Sampling at every length}
For \eqref{eq:jointS}, \eqref{eq:long} and \eqref{va:sample}
give upper bounds $O_K(1/\e)$ and $O_K(L)$ since
$1+\min\{n,\log(1/\e)\}\le2n$. For $\e L\le c$,
\eqref{sn:all} gives $\e^2\BS/(nL)\gtrsim n/L^2$,
hence $\Omega(L)$ after adding one and taking logs, including bounded lengths.
Otherwise $\e'=\max(\e,1/\log n)\le2\e/c$ and $n\ge\exp(1/\e')$.
Monotonicity and \eqref{eq:long} give
$\e^2\BS/(nL)\ge\e^2\exp(c'/\e')\ge\exp(c''/\e)$ for some $c',c''>0$.

For $\e=n^{-p}$ at fixed $p>0$, $J(n,L)\asymp_p L$ as $n\to\infty$,
so \eqref{sn:all} and \eqref{va:sample} give Corollary~\ref{cor:powers}.
When $\e\log n\to z>0$ they give exponent two for $z<c$.
For all $z>0$, \eqref{eq:long} at $\e'$ gives lower exponent
$1+c'\min(1,1/z)$ since $1/(\e'\log n)\to\min(1,1/z)$.
Together these imply the lower side of \eqref{eq:transition} with
constant $c'c$ for $c'\le1$. Minimize the exponents from
\eqref{va:sample} and \eqref{eq:long} for the upper side.

\hd{Noise with a fixed fraction of depths remaining}
If $\e^{-2}\le K^{(1-\rho)n}$ then $\BE=\Theta_\rho(n/\e^2)$ as
above, since $\lfloor\rho n\rfloor\ge\rho n/2$ for small $\e$. Put
\[
 X=1+\frac{\e^2\BN}{n[1+\min\{1,\sigma^2\}L]},\qquad
 Y=e+a\log(1/\e).
\]
Equations~\eqref{su:quietrate} and \eqref{va:rate} give
$\log X\lesssim_K\min\{1/\e,\log Y\}$.
For $\e G>c$, take $a'=\exp(c/(2\e))<a$ so $\e\log(e+a')\le c$.
Monotonicity and \eqref{sn:slack} at noise $a'/n$ give the first
term below. For $n\ge e^{1/\e}$, \eqref{eq:long} and
Proposition~\ref{prop:compare} give the second. Taking half the sum,
\[
 \frac{\e^2\BN}{n}\gtrsim_{K,\rho}
 \e e^{c/(2\e)}+\1_{\{n\ge e^{1/\e}\}}\e^2\sigma^2 L e^{c'/\e}.
\]
This gives $\log X\gtrsim_{K,\rho}1/\e$ since $L\le1+1/\e$ when
the second term is absent and the two terms otherwise cover both
parts of the denominator.

For $\e G\le c$, concavity gives $G\ge\min(1,\sigma^2)\log(e+n)$.
Since $1\le G\le\log Y$ and
$\log(1/\e)\le G[1+\log(1/(\e G))]$, \eqref{sn:slack} yields
\[
 X-1\gtrsim_{K,\rho}\frac{1+(a/G)(1+\log(1/(\e G)))}{G}
 \gtrsim \frac{Y}{G^3}\ge\frac{Y}{(\log Y)^3}.
\]
Since $(\log Y)^3\lesssim\sqrt Y$ on $Y\ge e$, we have
$\log X\gtrsim_{K,\rho}\log Y$, proving \eqref{eq:jointN}.

For $a\le A$, \eqref{sn:slack} and \eqref{va:rate} give order
$n[1+a\log(1/\e)]/\e^2$ up to $K,A,\rho$ factors, completing
Theorem~\ref{th:noise}. Bounded $\BN/\BE$ bounds $X$, forcing
$a\log(1/\e)=O(1)$ by \eqref{eq:jointN} as $\e\to0$.
Sufficiency in Corollary~\ref{cor:threshold} follows by \eqref{va:rate}.
For $\e=n^{-p}$, $\sigma^2=n^{-d}$, $p>0$ and $0\le d<1$,
$G\asymp_d\log n$ and $1+\log(1/(\e G))\asymp_p\log n$, so
\eqref{sn:slack} gives $\Omega_{K,p,d}(n^{2+2p-d})$
and \eqref{va:rate} adds at most one logarithm. For $d\ge1$ use bounded $a$.

\begin{proof}[Proof of Proposition~\ref{prop:finite}]
Assume $a\le A$ and $\min(1,a)/\e^2\le K^{(1-\rho)n}$.
The upper bound follows from \eqref{va:rate} and \eqref{eq:exact}
since $\min\{n,\log(1/\e)\}\ge1$. If $\e^{-2}\le K^{(1-\rho/2)n}$
use Theorem~\ref{th:noise} with slack $\rho/2$ for the lower bound,
since $\BE\lesssim n/\e^2$. Otherwise the last term of \eqref{eq:exact}
gives $\BE\gtrsim\min\{K^{n-1},\e^{-2}\}\ge K^{-1}K^{(1-\rho/2)n}$
and
\[
 \frac{n^2\sigma^2}{\e^2}\min\{n,\log(1/\e)\}
 \le \max\{1,A\}n^2\frac{\min\{1,a\}}{\e^2}
 \le \max\{1,A\}n^2 K^{(1-\rho)n}
 \lesssim_{K,A,\rho}\BE .
\]
Here $\sup_n n^2 K^{-\rho n/2}<\infty$ for fixed $\rho>0$.
Use $\BN\ge\BE$ to finish \eqref{eq:finite}.
\end{proof}

\hd{Why a depth condition matters}
Take $r=\lceil\sqrt n\rceil$, $\e^{-2}=K^{n-r}$ and $\sigma^2=n^{-9/4}$.
Then $a\log(1/\e)\to0$ and $\BE\asymp r/\e^2=o(K^n)$ by \eqref{eq:exact}
since exactly $r$ levels contribute $\e^{-2}$.
Yet $J(n,L)\asymp_K n$ and \eqref{sn:all} gives
$\BN/\BE\gtrsim_K n^{1/4}/L$.
At full saturation use the first-row test in Lemma~\ref{sn:main}.
As $n\to\infty$, take $\e=e^{-n^2}$ and $\sigma^2=e^{-n^2}$. Then
$n\sigma^2\log(1/\e)\to0$ while $\BN\gtrsim_K e^{n^2}$ and
$\BE\asymp_K K^n$ by \eqref{eq:exact}. The ratio diverges.

\section{Three comparisons under sampling}\label{app:contrasts}
Section~\ref{app:binary} gives the testing and product lower bounds of Proposition~\ref{prop:contrasts}.
\subsection{Equality against separation}\label{app:test}
Under $\mathcal R$ choose a fresh fair side per token, extending nulls as in Appendix~\ref{app:models}. On an edge $(u,a)$ at step $i$ write $r_u=(p_u+q_u)/2$ and $1\pm d_i$ for the row entries divided by $r_u(a)$. Then $\E[d_i\mid u]=0$. Set $S_k=\sum_{i\le k}d_i$, $A_k=\sum_{i\le k}d_i^2$, $Z=1\wedge\sqrt{A_n}$ and $\nu=\min(\{k:A_k\ge1\}\cup\{n\})$ for analysis. The two path densities relative to $\mathcal R$ are the products of these ratios, so
\[
 \tv(P,Q)=\E_{\mathcal R}\left[1-\min_\pm\prod_i(1\pm d_i)\right]
 \le \E_{\mathcal R}(|S_\nu|+2Z)\le11\E_{\mathcal R} Z.
\]
Indeed $2Z\ge1$ if $A_n\ge1/4$. Otherwise $\log(1+x)\ge x-2x^2$ on $|x|\le1/2$ bounds the integrand by $1-e^{-|S_n|-2A_n}\le |S_n|+2Z$. Since the crossing adds at most one, $A_\nu\le2Z^2$. Davis' inequality for the stopped martingale in the token filtration \citep[Theorem 1.2, (1.1)--(1.2)]{davis} gives $\E|S_\nu|\le6\E\sqrt{A_\nu}\le6\sqrt2\,\E Z$.

\hd{Amplifying signs}
Run a walk $W$ of i.i.d.\ signs of mean $x$ from zero to $\pm b$, $b$ a positive integer. Its exit sign has mean
\[
 a_b(x)=\tanh(b\atanh x),\qquad
 \tfrac14\min(1,b^2x^2)\le a_b(x)^2\le\min(1,b^2x^2).
\]
A block of $2b$ equal signs forces exit, giving finite mean time. For $0<|x|<1$ stop the bounded martingale $((1-x)/(1+x))^{W_{k\wedge\tau_b}}$ at exit time $\tau_b$ and solve for the probabilities. Use symmetry at zero and $a_b(\pm1)=\pm1$ by deterministic exit. Concavity of $\tanh$ gives $\tanh(1)\min(1,b|x|)\le\tanh(b|x|)\le |a_b(x)|\le b|x|$, and $\tanh(1)>1/2$.

Wald gives $x\E\tau_b=b\,a_b(x)$ and stopping $W_k^2-k$ at $k\wedge\tau_b$ gives $\E\tau_b=b^2$ at zero by bounded and monotone convergence. Hence $\E\tau_b\le h=\min(b^2,b/|x|)$ with $b/0=\infty$. From any interior point, barriers at distance $2b$ dominate the exit time, giving mean at most $4h$. Markov on successive intervals of $\lceil8h\rceil$ steps gives geometric tails and $\E\tau_b^2\le Ch^2$.

\hd{A test with a random resolution}
Independently draw a path from $\mathcal R$ and $s$ uniform on $[s_0,1]$, $s_0=\e/22$. At each edge amplify fresh matched signs (Section~\ref{app:square}) with $b=\lceil1/s\rceil$. Use independent exit signs in the two walks of \eqref{eq:twowalk} until first death or $t=\lceil1000n(s/s_0)^2\rceil$. Trigger if both survive to $t$. Given path and $s$, potential triggers are independent with probabilities at least $a_b(d_i)^2$. For $Z\ge s$, $\sum_i\min(1,d_i^2/s^2)\ge1$, so these sum to at least $1/4$. Under separation $\E Z\ge2s_0$ and a trial triggers with probability at least
$(1-e^{-1/4})\E(Z-s_0)_+/(1-s_0)\ge(1-e^{-1/4})s_0$.
Reject on any trigger in $N=\lceil20/s_0\rceil$ independent trials, otherwise accept. Miss probability is at most $\exp[-20(1-e^{-1/4})]<1/40$.

Under equality reachable rows agree. Both walks survive $k$ steps with probability at most $1/k$, so false rejection has probability at most $N\E_s(n/t)\le21/1000$ since $\E_s(s_0/s)^2=s_0$. Each edge uses at most $2(1+H_{t-1})$ amplified observations in expectation for harmonic numbers $H_j$. Each requested observation costs $b^2/r_u(a)$ in expectation, averaging to at most $2Kb^2$ over the token. Including generation, expected calls are bounded by
\[
 B_0=nN\left[1+4K\E_s[b^2(1+H_{t-1})]\right]
 \le \frac{CKn}{s_0}\int_{s_0}^1\frac{\log(en)+\log(s/s_0)}{s^2}\,ds
 \lesssim Kn\log(en)/\e^2
\]
since $b\le2/s$ and $\int_1^\infty(1+\log u)u^{-2}\,du=2$ after substituting $u=s/s_0$. Reject before exceeding $\lceil20B_0\rceil$ calls. This adds at most $1/20$ to null error and cannot increase misses.
\subsection{Product laws and an unbiased local transform}\label{app:local}
For product laws with marginals $p_j,q_j$ write $D_{\rm prod}=\tv(P,Q)$. Generate one independent string per side ($2n$ calls). Fresh queries at each side's own saved prefixes give its marginals conditional on these strings, even for disjoint supports. For $x\in[-1,1]$, real $\omega$ and $T\ge1+|\omega|$, put $D_T(x)=x^2+T^{-2}$ and
\[
 F_\omega(x)=(1+x)^{(1+i\omega)/2}(1-x)^{(1-i\omega)/2},\qquad
 h_\omega(x)=\frac{F_\omega(x)-1-i\omega x}{x^2},\qquad h_\omega(0)=-(1+\omega^2)/2 .
\]
Use real logarithms of positive bases and $F_\omega(\pm1)=0$. Differentiating gives $(1-x^2)F'_\omega(x)=(i\omega-x)F_\omega(x)$ in the interior, so $F'_\omega(0)=i\omega$ and $F''_\omega(0)=-(1+\omega^2)$.

\begin{lemma}[Estimating the nonlinear remainder]\label{lem:resid}
From independent signs of mean $x\in[-1,1]$ one can generate a complex $H$ with
\[
 \mathbb E H=h_\omega(x),\qquad \mathbb E|H|^2\le C T^2/D_T(x),
 \qquad \mathbb E[\text{number of signs}]\le C T^2 .
\]
The same sign data suffice for all $|\omega|\le T-1$, including when $x=\pm1$.
\end{lemma}
\begin{proof}
\hd{The singular part}
Use inverse binomial sampling \citep{degroot}. For a coin of probability $p$ and $a=(1\pm i\omega)/2$ take $r=\lceil T^2\rceil$. Return zero on initial failure. Otherwise wait for $r$ more successes, count failures $k$ and return $Z_k=(r+1-a)_k/(r)_k$ with rising factorials. For $p>0$ the conditional count law $p^r(1-p)^k(r)_k/k!$ and the binomial series give unconditional mean
\[
 p^{r+1}\sum_{k\ge0}(1-p)^k(r+1-a)_k/k!=p^a .
\]
For $p=0$ the output is zero. Since
$|l+1-a|^2/l^2=1+1/l+(1+\omega^2)/(4l^2)\le(1+1/l)e^{T^2/(4l^2)}$
and $\sum_{l\ge r}l^{-2}\le2/r$, multiplication gives $|Z_k|^2\le e^{1/2}(r+k)/r$. For $p>0$ the second moment is at most $e^{1/2}p(1+(1-p)/p)=e^{1/2}$ and mean cost $1+p(r/p)=1+r$. Apply this to independent sign streams at probabilities $(1\pm x)/2$ with the corresponding powers. Twice the product gives an unbiased $\widehat F_\omega(x)$ of bounded second moment. Multiply by $2-VV'$ for two fresh independent signs to estimate $(2-x^2)F_\omega$.

\hd{The smooth part}
Split
\[
 h_\omega(x)=(2-x^2)F_\omega(x)+a_\omega(x),\qquad
 a_\omega(x)=\frac{G_\omega(x)-1-i\omega x}{x^2},\quad G_\omega(x)=(1-x^2)^2 F_\omega(x).
\]
Endpoint powers of $G_\omega$ have real part $5/2$, so $\|G_\omega^{(j)}\|_\infty\le C_jT^j$ for $j\le2$ by the product rule, also for $j\le4$ on $[-1/2,1/2]$. With continuous extension at zero $a_\omega$ is $C^2$ and
\begin{equation}\label{prod:smooth}
 |a_\omega(x)|\le C T/\sqrt{D_T(x)},\qquad
 |a_\omega''(x)|\le C T^2/D_T(x).
\end{equation}
For $|x|\le1/(2T)$ use $a_\omega(x)=\int_0^1(1-t)G_\omega''(tx)\,dt$ and differentiate twice. For $|x|\ge1/(2T)$ the numerator $N$ satisfies $|N|\le 2+T|x|\le5T|x|$, $|N'|\le CT$, $|N''|\le CT^2$. Thus $|a_\omega''|\le CT^2/x^2+CT/|x|^3\le CT^2/x^2$ and $D_T(x)\le5x^2$.

At level $j\ge0$ take $N_j=r2^j$ signs with sample mean $\bar X_{N_j}$. Set $Y_0=a_\omega(\bar X_r)$. For $j>0$ use the antithetic difference \citep{blanchet,syed}
$Y_j=a_\omega((u+v)/2)-(a_\omega(u)+a_\omega(v))/2$
for half means $u,v$. Put $D_*=D_T(x)$ and $b=\max(|u-x|,|v-x|)$ ($|\bar X_r-x|$ at zero). For $|z-x|\le b$ we have $D_*\le2D_T(z)W$, $W=1+T^2b^2$. Hoeffding tails give $\E b^8\lesssim N_j^{-4}$, hence $\E W^4\lesssim1$ since $N_j\ge T^2$. By \eqref{prod:smooth}, $\E|Y_0|^2\lesssim T^2/D_*$ and midpoint Taylor cancellation gives
\[
 \E|Y_j|^2\le\frac{C T^4}{D_*^2}\E[b^4W^2]
 \le\frac{C T^4}{D_*^2 N_j^2}\le C2^{-2j}T^2/D_* \quad(j>0)
\]
by Cauchy--Schwarz and $T^2D_*\ge1$. Sample one level with probabilities $\pi_j\propto2^{-3j/2}$ and use $Y_j/\pi_j$. Cost and second moment sum geometric bounds of ratio $2^{-1/2}$. Since $\sum_j\E|Y_j|<\infty$ and each half uses the previous sample size, the mean telescopes to $\lim_{j\to\infty}\E a_\omega(\bar X_{N_j})=a_\omega(x)$ by bounded convergence. Add the singular estimate. Only evaluation uses $\omega$.
\end{proof}
\subsection{Dispersion within a frequency band}\label{app:disp}
Propose $a\sim r_j=(p_j+q_j)/2$ by a fair side. Let $D_j=(p_j(a)-q_j(a))/(2r_j(a))$, $D_j'$ an independent copy and $\phi_j(w)=\E F_w(D_j)$. Then $\E D_j=0$, and $r_j(a)F_w(D_j)$ is the geometric mass times $e^{iw\log(p_j(a)/q_j(a))/2}$ on common tokens, zero elsewhere. Thus by \eqref{eq:fourier} and conjugacy,
\begin{equation}\label{prod:int}
 1-D_{\rm prod}=2\int_0^\infty p_0(w)\operatorname{Re}\Phi(w)\,dw,\qquad
 \Phi=\prod_j\phi_j,\qquad p_0(w)=1/[\pi(1+w^2)] .
\end{equation}
For dyadic $R\ge1$ use $I_R=[R,2R]$ ($I_1=[0,2]$) and $T=1+2R$ in every call to Section~\ref{app:local}. Put
\[
 f_R(x)=\min(1,R^2x^2),\quad m_j=\E f_R(D_j-D_j'),\quad M=\sum_j m_j,\quad D(w)=\sum_j(1-|\phi_j(w)|^2).
\]
In the example of Section~\ref{sec:contrast} with $R>1$ such coordinates, $\sum_j \E f_R(D_j)=R$ yet $M\le2$ and $|\Phi(w)|=((R-1)/(R+1))^{R/2}\to e^{-1}$ everywhere.

\begin{lemma}[Band average]\label{lem:disp}
With uniform averaging over $I_R$,
\[
 \E_w|\Phi(w)|\le \E_w e^{-D(w)/2}\le C(1+M)^{-1/2}.
\]
\end{lemma}
\begin{proof}
Apply $x\le e^{x-1}$ to squared moduli. Assume $M>0$. For $x=D_j$, $y=D'_j$ put $f=f_R(x-y)$, $\gamma=\sqrt{(1-x^2)(1-y^2)}$ and $s=\atanh x-\atanh y$ if $\gamma>0$, zero otherwise. Since $|s|\ge|x-y|$ when $\gamma>0$,
\[
 D(w)=\sum_j\E[1-\gamma+\gamma(1-\cos(ws))]
 \ge\sum_j\E\left\{f\left[1-\gamma+\gamma\frac{1-\cos(ws)}{f_R(s)}\right]\right\},
\]
taking $0/0=0$. After division by $M$ the right side averages $1$ and the displayed ratio. By Jensen for $e^{-Mt/2}$ it suffices to bound the band average for each nonzero $s$. Put $L=R|s|$, $a=1\wedge L$. Since $I_R\subseteq[0,2R]$ has length at least $R$, this average is at most
\[
 \frac1L\int_0^{2L} e^{-M(1-\cos u)/(2a^2)}\,du
 \lesssim \frac{1+L}{L}\int_{-\pi}^\pi e^{-Mu^2/(\pi a)^2}\,du
 \lesssim \frac{(1+L)a}{L\sqrt M}\lesssim M^{-1/2}.
\]
We covered $[0,2L]$ by $O(1+L)$ periods and used $1-\cos u\ge2u^2/\pi^2$ on $[-\pi,\pi]$. For $M\le1$ use $e^{-D(w)/2}\le1$.
\end{proof}

\subsection{A local estimate centered at a random bias}\label{app:center}
A random function is a finite record evaluable throughout the band without further queries. Complex variance uses squared modulus.
\begin{lemma}[Estimating a coordinate transform]\label{lem:anchor}
There is a random function $Z_j$ with
\[
 \E Z_j(w)=\phi_j(w),\qquad \Var Z_j(w)\le C(m_j+1/n)\qquad(w\in I_R)
\]
at expected cost at most $CKR^2\log(enR)$ queries. Conditional on the pilot and center data, the mean is still $\phi_j(w)$. On the centered branch the conditional variance is at most $C(A(z)+1/n)$ at center $z$, where $A(z)=\E f_R(D_j-z)$ for a fresh $D_j$. On fallback the conditional second moment is at most $C$.
\end{lemma}
\begin{proof}
Suppress $j$. At a proposal of bias $D$ and $|z|\le3/4$, draw a matched sign and independently replace it half the time by a sign of mean $-z$. Each such draw spends queries and has mean $x=(D-z)/2$.

\hd{One cutoff for both corrections}
Put $l=\log(enR)$, $\eta=(100nR)^{-8}$, $c_*=8192$. At scales $a=1,1/2,\ldots,1/R$ take fresh means of $\lceil c_*l/a^2\rceil$ such signs until the first magnitude at least $a$. On this crossing run two independent walks of fresh signs to $\pm b$, $b=\lceil c_*l/a\rceil$. For exit signs $U_1,U_2$ and first duration $\tau_b$ set $J=U_1U_2$, $L_b=(\tau_b/b)U_2$, both zero without crossing. Given $x$ and crossing pilots, $J$ and $xL_b$ both have mean $a_b(x)^2$ by Wald's identity in Section~\ref{app:test}. Thus $q(x)=\E[J\mid x]=x\E[L_b\mid x]\in[0,1]$, also at zero.

By Hoeffding the chance of any pilot error exceeding $a/4$ is at most $2(1+\log_2 R)e^{-c_*l/32}\le\eta$. On accuracy, a crossing implies $3a/4\le|x|\le5a/2$ by comparison with the previous scale if present, and $1-a_b(x)^2\le4e^{-2b|x|}\le\eta$. No crossing implies $|x|\le5/(4R)$. Using $J^2\le1$ gives
\begin{equation}\label{prod:cut}
 \begin{aligned}
 |x|<3/(4R)&\ \Longrightarrow\ q(x),\ \E[J^2\mid x]\le\eta,\\
 |x|>5/(4R)&\ \Longrightarrow\ 1-q(x)\le2\eta,\quad\E[(1-J)^2\mid x]\le4\eta .
 \end{aligned}
\end{equation}

\hd{Far linear term}
Write $D_*=x^2+R^{-2}$. On accurate pilots the last scale $a\gtrsim\sqrt{D_*}$, so pilot cost is $O(l/D_*)$ by geometric summation. On crossing the walks cost $O(b/|x|)=O(l/D_*)$ in expectation and $\E[L_b^2\mid x,\text{pilots}]\lesssim x^{-2}$ by the exit bounds. Even on errors, expected sign count and second moment are at most $Cl^2R^2$ since $b=O(lR)$ and $\E\tau_b^2\lesssim b^4$.

Take the signed square $Y$ on $x$-signs (Lemma~\ref{lem:coin}) with $\beta=1/8$, $\tau=1/(4nR^2)$. Only if $Y\ne0$ run the independent cutoff to form $2YL_b$. This has mean $2xq(x)$ given $x$. Since $\Pr(Y\ne0\mid x)=\E[Y^2\mid x]\lesssim x^2+\tau$, its expected sign count including the square is $O(l)$ and
\[
 \E[(2YL_b)^2\mid x]\lesssim(x^2+\tau)
 \left(\frac{\1_{\{|x|\ge3/(4R)\}}}{D_*}+\eta l^2R^2\right)
 \lesssim \1_{\{|D-z|\ge3/(2R)\}}+1/n .
\]
Average $R^2$ independent copies with fresh proposals to obtain $\widehat L(z)$ at expected cost $O(KR^2l)$ by Section~\ref{app:square}. Then
\begin{equation}\label{prod:linear}
 \begin{gathered}
 \E\widehat L(z)=\mathcal L(z):=\E[(D-z)q((D-z)/2)],\\
 R^2\Var\widehat L(z)\lesssim\Pr(|D-z|\ge3/(2R))+1/n\le A(z)+1/n.
 \end{gathered}
\end{equation}
\hd{Choosing the center}
For a proposal of bias $D_0$ average $\lceil c_*R^2l\rceil$ matched signs to get $z_0$. By Hoeffding $G=\{|z_0-D_0|\le1/(8R)\}$ fails with probability at most $\eta$. On $B_f=\{|z_0|>1/2\}$ return $\widehat F_w(D)$ on a fresh proposal, conditionally unbiased with bounded second moment. Since $\E D^2=\E(D-D')^2/2\le2m_j$, $\Pr(B_f)\le\eta+\Pr(|D_0|>3/8)\lesssim\eta+m_j$.

Otherwise take $Z_*=\clip_{[-3/4,3/4]}(-\widehat L(z_0))$ with fresh data (set $Z_*=0$ on fallback). Condition on $D_0,z_0$ on $G\cap B_f^c$, where $|D_0|\le5/8$. With $q_0=q((D-z_0)/2)$ for fresh $D$, $\E D=0$ gives
\[
 -\mathcal L(z_0)-D_0
 =\E[(D-D_0)(1-q_0)]+(z_0-D_0)\E q_0.
\]
For $|D-D_0|<1/R$ we have $|D-z_0|<3/(2R)$. Thus \eqref{prod:cut} and \eqref{prod:linear} give $\E q_0\le A(D_0)+\eta$ and $R^2\Var\widehat L(z_0)\lesssim A(D_0)+1/n$.
For $|D-D_0|>3/R$, $1-q_0\le2\eta$. Otherwise $R^2(D-D_0)^2\le9f_R(D-D_0)$. Since $R|z_0-D_0|\le1/8$, Jensen in the identity gives $R^2(\mathcal L(z_0)+D_0)^2\lesssim A(D_0)+R^2\eta$. Projection and $f_R(u+v)\le2f_R(u)+2f_R(v)$ now imply
\[
 \E[A(Z_*)\mid D_0,z_0]\le2A(D_0)+2R^2\E[(Z_*-D_0)^2\mid D_0,z_0]\lesssim A(D_0)+1/n.
\]
Now $A\le1$ off $G$ and $\E A(D_0)=m_j$, giving
\begin{equation}\label{prod:center}
 \E[\1_{B_f^c}A(Z_*)]\lesssim m_j+1/n .
\end{equation}
Using $z_0$ alone fails here. For $R=1$, $P=Q$, $\E A(z_0)=1/\lceil c_*\log(en)\rceil$, $m_j=0$ and fallback removes at most $\eta$.

\hd{A centered Taylor remainder}
On $B_f^c$ condition on all center data and take a fresh proposal. Put $z=Z_*$, $t=(D-z)/(1-zD)$. Use the derivative in Section~\ref{app:local}, $1-t^2=(1-D^2)(1-z^2)/(1-zD)^2$ and $\atanh D=\atanh z+\atanh t$ to get
\begin{equation}\label{prod:shift}
 H_z(w,D):=F_w(D)-F_w(z)-F_w'(z)(D-z)
 =\frac{e^{iw\atanh z}(1-zD)}{\sqrt{1-z^2}}\,[F_w(t)-1-iwt],
\end{equation}
including $D=\pm1$ by continuity. Accept a matched sign $X$ with probability $(1-zX)/(1+|z|)$, retrying independently. Success has probability $(1-zD)/(1+|z|)\ge1/7$, and the accepted mean is $t$. Estimate $1-zD$ by $1-zX$ with a separate matched sign.

With accepted signs average $R^2$ signed squares at the same $\beta,\tau$ to get $U$, and independently generate $H$ of Lemma~\ref{lem:resid} at $t$. Then $\E UH=F_w(t)-1-iwt$ and
\[
 \E |UH|^2\lesssim\left(t^4+(t^2+\tau)/R^2\right)\frac{R^2}{t^2+R^{-2}}
 \lesssim R^2(D-z)^2+1/n
\]
since $|t|\le4|D-z|$ and $\tau R^2=1/(4n)$. Multiply by the bounded prefactor estimate in \eqref{prod:shift} to get unbiased $\widehat H_z$ with the same bound up to constants.

\hd{Assembly}
Given this proposal generate $J$ at $x=(D-z)/2$, $\widehat F_w(D)$ and $\widehat H_z(w,D)$ independently. With a separate fresh $\widehat L(z)$ return
\[
 V=(1-J)\widehat H_z+J(\widehat F_w(D)-F_w(z)),\qquad
 Z_j(w)=F_w(z)+V-F_w'(z)(z+\widehat L(z)).
\]
Given $D$, $V$ has mean $H_z(w,D)+q(x)F'_w(z)(D-z)$. Averaging gives $\phi_j(w)-F_w(z)+F'_w(z)(z+\mathcal L(z))$ for every center. This cancellation needs $\E[J\mid x]$, which generally differs from the crossing probability $\E[J^2\mid x]$ and from $\Pr(Y\ne0\mid x)$.

For $|x|\le5/(4R)$ the second moment of $\widehat H_z$ is $O(f_R(D-z)+1/n)$. For larger $|x|$, $\E[(1-J)^2\mid x]\le4\eta$ absorbs even $O(R^2)$. By \eqref{prod:cut} the direct term has second moment $O(\E[J^2\mid x])=O(f_R(D-z)+\eta)$. Thus $\E|V|^2\lesssim A(z)+1/n$, also bounding conditional variance of $Z_j$ up to constants by \eqref{prod:linear} and $|F'_w(z)|\lesssim R$. Both branches have the same conditional mean, hence by \eqref{prod:center}
\[
 \Var Z_j(w)\lesssim\Pr(B_f)+\E[\1_{B_f^c}A(Z_*)]+1/n\lesssim m_j+1/n.
\]
The pilot, cutoff, direct transform and remainder each use $O(R^2l)$ expected matched signs, including the $R^2$ squares and retries. Matching and both linear averages give $O(KR^2l)$ expected calls, with no sampling decision using $w$.
\end{proof}
\subsection{Shared queries and the final budget}\label{app:reuse}
Let $W$ be the least dyadic integer at least $16/\e$. Take all $J_*=\log_2 W$ bands through $R=W/2$, losing at most $2/(\pi W)<\e/8$ in \eqref{prod:int}.

\hd{Screening}
At each coordinate take two fresh proposals. Mix their matched signs fairly, negating the second, to get mean $x=(D_j-D_j')/2$. Amplify at $\pm R$ by Section~\ref{app:test}, costing at most $R^2$ signs in expectation with $f_R(D_j-D_j')/16\le a_R(x)^2\le f_R(D_j-D_j')$. Apply Lemma~\ref{lem:coin} to fresh amplified signs at $\beta=1/8$, $\tau=1/(4n)$. For independent coordinate outputs $Y_j$, $1+\sum_jY_j$ has mean $\mu\in[(1+M)/16,1+M]$ and variance at most $9M/8+1/4$ since $Y_j^2=|Y_j|$. Conditioning first on both tokens gives expected cost $O(KnR^2\log(en))$.

Average $2^{15}J_*$ independent copies per band, round up and clip to $[1,n+1]$ to get $S_R$. Chebyshev bounds the probability of error above $\mu/2$ before rounding by $1152/(2^{15}J_*)$. Thus with probability at least $19/20$, $(1+M)/32\le S_R\le3(1+M)$ on all bands. Screening costs $O(KnJ_*W^2\log(en))$ in expectation.

\hd{One band observation}
Condition on saved paths and screens. For each observation independently average $S_R$ fresh functions from Lemma~\ref{lem:anchor} per coordinate, redrawing all centers. Multiply across independent coordinates to form $\widehat\Phi$. It is unbiased pointwise for every screen. For a good screen,
\[
 \E|\widehat\Phi(w)|^2\le
 \prod_j\big(|\phi_j(w)|^2+C(m_j+1/n)/S_R\big)
 \le\exp(-D(w)+C(M+1)/S_R)\le C'e^{-D(w)}.
\]
Independently draw $S_R$ uniform frequencies $w_i$ in $I_R$. Evaluate the same function at all of them and average $A_i=2|I_R|p_0(w_i)\operatorname{Re}\widehat\Phi(w_i)$ to get $Y_R$ of mean the band integral. Since $2|I_R|p_0(w)\lesssim1/R$, diagonal terms in $\E Y_R^2$ total $O(1/(R^2S_R))$. For $i\ne j$, conditioning on the frequencies leaves the function law unchanged. Cauchy--Schwarz gives
$\E[|A_i A_j|\mid w_i,w_j]\lesssim R^{-2}e^{-D(w_i)/2}e^{-D(w_j)/2}$.
Averaging the independent frequencies via Lemma~\ref{lem:disp} yields
\begin{equation}\label{prod:share}
 \E Y_R^2\lesssim R^{-2}\left(S_R^{-1}+(1+M)^{-1}\right)\lesssim1/(R^2S_R).
\end{equation}
The lower screen bound controls the product moment, the upper bound the cross terms. Each observation costs $O(KnR^2 S_R\log(enR))$ expected calls for every screen.

\hd{Random allocation and a hard budget}
Given the saved paths and screens, draw independent Poisson counts $N_R$ of means $\lambda_R=C_2 J_*/(\e^2 R^2 S_R)$ and independent new observations. Conditioning first on the count and using $\Var N_R=\lambda_R$ gives
\[
 U_R=\lambda_R^{-1}\sum_{i=1}^{N_R}Y_{R,i},\qquad
 \E U_R=\E Y_R,\qquad
 \Var U_R=\frac{\Var Y_R+(\E Y_R)^2}{\lambda_R}=\frac{\E Y_R^2}{\lambda_R},
\]
with empty sums set to zero. On good screens \eqref{prod:share} gives total variance $O(\e^2/C_2)$. Chebyshev gives accuracy $\e/2$ except with probability $1/20$ for large $C_2$. Subtract the sum from one and project onto $[0,1]$.

For \emph{every} screen the expected query count after screening is bounded by
\[
 \sum_R CKn\lambda_R R^2 S_R\log(enR)
 \le C'Kn\e^{-2}J_*^2\log(en/\e).
\]
Initial paths and screening fit this order. Cap at twenty times the total uniform expected bound, rounded up. Markov, screening and conditional integration error give failure at most $3/20$, allowing for the tail. Unbiasedness refers to the retained integral before projection and the cap. This proves the product bound in Proposition~\ref{prop:contrasts} with unrestricted arithmetic.

\subsection{Squared Hellinger at every length}\label{app:affinity}
We telescope the error of a cached tree for the affinity $1-H^2$ by depth. Projection controls linear terms, leaving a remainder sampled at one random depth. Constants may depend on $K$.

\hd{Suffixes and rows}
Generate the mixture path of Section~\ref{app:test} on a suffix of length $k\ge1$. At a proposed edge of bias $d$, put $f=\sqrt{1-d^2}$ and $g=1/(1+f)=-h_0(d)$, also at zero. At $T=1$ Lemma~\ref{lem:resid} gives $-\operatorname{Re}H$ of mean $g$ and bounded second moment. Average a constant number of independent copies to get $U$ with variance at most $1/4$, so $\E U^2\le g^2+1/4\le3g/2$ since $1/2\le g\le1$. Independently take $Y$ from Lemma~\ref{lem:coin} with $\beta=1/8$, $\tau=1/(4k)$. Then
\[
 D=1-YU,\qquad \E D=1-d^2g=f,\qquad
 \E D^2\le1-2gd^2+\tfrac32g(9d^2/8+\tau)\le1+3/(8k).
\]
Multiply independent readings given the path. Proposal mass times $f$ is geometric mass, so this estimates suffix affinity without bias, with second moment at most $e^{3/8}$ and expected cost $O_K(k\log(ek))$ by matching. Return one for $k=0$.

For a row $p$ draw $i\sim p$, count misses $h$ before its next occurrence and return $\gamma_h e_i$ with $e_i$ the $i$th unit vector and $\gamma_h=(3/2)_h/(1)_h$. Each coordinate is the initial-hit estimate in Section~\ref{app:local} at $r=1$, $a=1/2$. Thus the vector has mean $\sqrt p$, expected squared norm at most $e^{1/2}K$ and mean cost $1+|\supp p|$.

\hd{A common cache}
Fix $0\le j\le n$, $k=n-j$, $M=\lceil C_K(n+1)\rceil$ for large $C_K$. For $j=0$ use only the suffix reading. Otherwise at each prefix of length below $j$ let $a,b$ be square roots of empirical rows from $M^{14}$ calls per side. Write $P_0,Q_0$ for the induced prefix laws, $s=\sqrt p-a$, $t=\sqrt q-b$. Let $F(u)$ be the true suffix affinity using the extensions in Appendix~\ref{app:models}. At depth $j$ take $\widetilde F(u)$ to be the median of $M^2$ independent averages of $100M^4$ suffix readings, projected onto $[0,1]$ (one if $k=0$). Put
\[
 \widetilde F(u)=\sum_i a_i b_i \widetilde F(ui)\in[0,1]\quad(|u|<j),\qquad
 c_u=\sqrt{P_0(u)Q_0(u)}\quad (|u|\le j).
\]
Assign independent pilot tapes to all prefixes reachable on at least one side, at most $2K^h$ at depth $h$. Omit zero coefficients. Jointly observed children preserve that side's reachability. Fill the cache on demand, charging each entry once. Suffix readings use no cache. Each terminal costs $O_K(M^8)$ in expectation since $n\log(en)=O(M^2)$, giving total pilot cost $O_K(K^j M^{14})$.

Except with probability $1/100$, simultaneously
\[
 \|s\|_2+\|t\|_2\le2\sqrt K M^{-3}\quad (|u|<j),\qquad
 |\widetilde F(u)-F(u)|\le M^{-2}\quad (|u|=j).
\]
Each of at most $K$ positive entries per row misses accuracy $M^{-6}$ with probability at most $2e^{-2M^2}$ by Hoeffding. Use $|\sqrt x-\sqrt y|\le\sqrt{|x-y|}$. Each terminal average fails with probability below $1/4$ by Chebyshev, the median with probability at most $e^{-M^2/8}$. Union bound over the potential cache. Fix such a good cache. At every internal node,
$\sum_i|\sqrt{p_i q_i}-a_i b_i|\le\|s\|_2+\|t\|_2$ by Cauchy--Schwarz. Since $\sum_i a_i b_i\le1$, the recursion gives
$\|F-\widetilde F\|_\infty\le M^{-2}+2j\sqrt K M^{-3}=O_K(M^{-2})$
on the same prefixes.

\hd{Telescoping by depth}
At $u$ set $v_i=b_i\widetilde F(ui)-a_i\widetilde F(u)$ and define $w$ by exchanging sides. Then $v\perp a$ and $\langle s,a\rangle=-\|s\|_2^2/2$ since both $a$ and $a+s$ are unit vectors. Write $F_i=F(ui)$ and likewise for $\widetilde F_i$. Subtract the two recursions to get
\begin{align*}
 F(u)-\widetilde F(u)&=\sum_i a_i b_i(F_i-\widetilde F_i)+
 \langle s,v\rangle+\langle t,w\rangle+R_u,\\
 R_u&=\sum_i[(s_i b_i+a_i t_i)(F_i-\widetilde F_i)+s_i t_i F_i]
 -\tfrac12\widetilde F(u)(\|s\|_2^2+\|t\|_2^2).
\end{align*}
Iterating gives
\[
 F(\varnothing)=\sum_{|u|=j}c_u F(u)
 +\sum_{|u|<j}c_u\big(\langle s,v\rangle+\langle t,w\rangle+R_u\big).
\]
For every sum at a fixed depth, draw $u$ from $\rho_u=(P_0(u)+Q_0(u))/2$ by choosing one fair side for the whole prefix. Multiply by $c_u/\rho_u\le1$, skipping zero weights. At positive weight both sides reach $u$, so every child in either support is reachable on at least one side. At depth $j$ use a fresh suffix reading.

\hd{Linear terms}
Projection gives
\begin{equation}\label{hel:energy}
 \|v\|_2^2=\sum_i b_i^2\widetilde F(ui)^2-\widetilde F(u)^2,\qquad
 \sum_{|u|<j} Q_0(u)\|v\|_2^2
 =\sum_{|u|=j}Q_0(u)\widetilde F(u)^2-\widetilde F(\varnothing)^2\le1 .
\end{equation}
Sample independently at each depth. Replace $s,t$ in the linear terms by fresh sparse square roots, since $v\perp a$ and $w\perp b$. Evaluate $v,w$ on the union of empirical supports, retaining children seen on only one side. As $c_u^2/\rho_u\le2\min(P_0(u),Q_0(u))$, the row second moment bounds the total variance by
$C_K\sum_u[Q_0(u)\|v\|_2^2+P_0(u)\|w\|_2^2]=O_K(1)$
by \eqref{hel:energy} and symmetry. The mean is $O_K(jM^{-3})$ in magnitude since $\|v\|_2,\|w\|_2\le1$ and $\sum_{|u|=h}c_u\le1$.

\hd{Remainder}
With probability $M^{-6}$ choose a depth uniformly from $0,\ldots,j-1$, sample $u$ as above and return $jM^6(c_u/\rho_u)\widehat R_u$. Otherwise return zero. Form $\widehat R_u$ by substituting averages of $M^4$ fresh sparse square roots minus pilots for $s,t$ and averages of $M^4$ fresh suffix readings for $F_i$. Use independent factors, in particular $\langle\widehat s,\widehat s'\rangle$ for $\|s\|_2^2$ and likewise for $t$. The pilots and sampled rows together require at most $2K$ children. Conditioning first on row estimates gives unbiasedness.

The estimates of $s,t$ have expected squared norm $O_K(M^{-4})$ by averaging and pilot accuracy. The estimates of $F_i-\widetilde F_i$ and $F_i$ have second moments $O_K(M^{-4})$ and $O(1)$ by the uniform recursion bound. Thus $\E\widehat R_u^2=O_K(M^{-8})$ by independence across factors. The returned reading has second moment $O_K(j^2 M^6 M^{-8})=O_K(1)$ and expected cost beyond pilots $O_K(M^{-6}M^4[1+n\log(en)])=O_K(1)$.

\hd{Depth and hard budget}
Set $j=\min(n,\max(0,\lfloor2\log_K(1/\e)-16\log_K M\rfloor))$. Pilots cost $O_K(\e^{-2})$ in expectation since $K^j\le\e^{-2}M^{-16}$ for $j>0$. The sum of the above readings is conditionally unbiased with bounded second moment and expected cost $O_K(n+k\log(e+k))$ beyond pilots. Here $d_\e\le k\le d_\e+O_K(\log(en))$, so $k\log(e+k)=O_K(n+d_\e\log(e+d_\e))$ by $\log^2(en)=O(n)$. Average $\lceil C'_K/\e^2\rceil$ independent copies given the cache and subtract from one. Chebyshev gives conditional failure at most $1/20$. Cap all calls at twenty times the sum of the unconditional pilot cost bound and the remaining conditional bound on good caches, rounded up. Markov applied to uncapped cost times the good-cache indicator gives total failure at most $1/100+2/20$.

\hd{Lower bounds}
Let $P$ repeat one symbol and $Q$ be binary product with probability $z=1-1/(2n)$ of that symbol. Compare $z$ with $z'=z-32\e/n$ for $\e\le1/128$. The affinity gap
\[
 z^{n/2}-(z')^{n/2}\ge(n/2)(z-z')(z')^{n-1}\ge4\e
\]
follows by bounding the derivative from below and using $(z')^{n-1}\ge1-3(n-1)/(4n)$. Reachability is unchanged, so each conditional relative entropy is at most $(z-z')^2/[z'(1-z')]=O(\e^2/n)$. The chain rule, midpoint test and Pinsker give $\Omega(n/\e^2)$.

For large $d_\e$ use $I=\lceil2\log_K(1/\e)+10\rceil$ common uniform $K$-ary symbols as an address. Give each address an independent bit and one group of $L=n-I$ positions from \eqref{ph:scales}, $\lambda=\alpha=1$, opposite signs on the two sides. Conditional affinity is one for bit zero. For bit one its mean is \eqref{ph:psi} at zero, hence
\[
 \left[1-\sum_j\pi_j(1-\sqrt{1-d_j^2})\right]^L\le e^{-1/8}
\]
since $1-\sqrt{1-d_j^2}\ge d_j^2/2\ge r_j/8$ and $\sum_j\pi_j r_j=1/L$. Take bit-one probabilities $1/2\pm z_*$ with $z_*=4\e/(1-e^{-1/8})\le1/8$ for small $\e$. Affinity averages over addresses, so means differ by at least $8\e$ and variances are at most $K^{-I}\le\e^2/1024$.

Fix the strategy seed, outside inputs and outside tapes as in Section~\ref{sn:addresses}. For one address write $R_i$ for the true local record law at bit $i$, $S_1$ for the simulation at one and $\tau$ for local calls. Lemma~\ref{ph:delay} charges only local visits. The simulation at zero is exact and couples to $S_1$ until disclosure, so
\[
 \kl(R_1\Vert S_1)\le C\E_1\tau/(L^2J^2 r_{\min}),\qquad
 \tv(S_1,R_0)\le C\E_0\tau/(LJ).
\]
By the triangle inequality, $\mathsf{Hel}^2\le2\tv$, $\mathsf{Hel}^2\le\kl$ (apply $-\log x\ge1-x$ to the square root ratio) and $LJr_{\min}\ge1$,
$\mathsf{Hel}^2(R_1,R_0)\lesssim(\E_1\tau+\E_0\tau)/(LJ)$.
Apply the mixture bound in Section~\ref{sn:addresses} to the two \emph{true} laws with a single alternative of weight $1/2$ and shift $z_*$. This bounds the local divergence by
$Cz_*^2\mathsf{Hel}^2(R_1,R_0)\lesssim\e^2\E_+\tau/(LJ)$
since both weights are at least $3/8$. Thus even the simulation error carries the $\e^2$ factor. The same record factorization and outside replay sum the bound to $O(\e^2 B/(LJ))$ under arbitrary interleaving. Chebyshev at radius $\e$ and midpoint testing give rejection gap at least $1/3-2/1024$. Pinsker yields $\Omega(LJ/\e^2)$ with $L\asymp d_\e$, $J\asymp\log(e+d_\e)$. The linear bound covers bounded $d_\e$, completing Proposition~\ref{prop:contrasts}.

\section{Measurement protocols and reproducibility}\label{app:evidence}
This appendix describes the measurements and their statistical limitations. The underlying experimental records and simulation code are separate from this preprint and are not included in its source archive.

\subsection{Agreement masses and held-out estimates}\label{app:agreement}
\hd{Identities}
Removing the common mass leaves disjoint residuals, giving maximal agreement $O$ and, row by row, $A_{\rm tok}$. Multiplying $\min\{1,b(u)p_u(a)/Q(ua)\}$ by the draft mass $Q(ua)>0$ gives \eqref{eq:three} \citep[Algorithm 2]{sunblock}. Token and block masses equal one minus half the adapted and causal distances in \citet[Lemma 2.1, Proposition 3.1]{zona}, with $P$ on the causal side. On common paths $b(ua)/P(ua)=\min\{b(u)/P(u),e^{-S_{|ua|}}\}$ and the token factor relative to $P$ is $e^{-(S_i-S_{i-1})_+}$, proving \eqref{eq:losses}. Singular paths contribute zero throughout.

\hd{Selection}
For each selected WikiText-2 raw training heading \citep{wikitext}, use the first 320 characters of the first stripped nonheading line of at least that length. For GSM8K main test \citep{gsm}, use the stripped question. Keep the first 32 tokens without specials. Per corpus use 12 development and 32 evaluation prefixes, all distinct. The archived row indices, revisions and prefix digests specify fixed inputs, with no claim of random corpus sampling.

For $b$-bit rounding use $q=2^{b-1}-1$, $s=\|w\|_\infty/q$ on nonzero output rows $w$ of transformer linear maps. Replace each by $s\,\clip_{[-q,q]}(\operatorname{round}(w/s))$, ties to even. Keep zero rows, biases, embeddings, normalization and output head. Against the final checkpoint, development mean next-token TV was $0.33701,0.02060$ at four and eight bits, $0.18658,0.13165$ at steps 100,000 and 128,000. Among ordered pairs with one draft of each type, minimize the sum of absolute log ratios to $0.04$ and $0.16$, respectively. This selected the drafts in Section~\ref{sec:agreement}.

\hd{Measurement}
Use PyTorch 2.9.1, Transformers 4.57.3, evaluation mode, eager FP32, TF32 off, full uncached prefixes, batch width 32 and FP64 softmax over 50,277 mapped IDs. Fix the source along each path. For any agreement mass $f$ at a given depth and $M=(P+Q)/2$ there, the log-space computation in Section~\ref{sec:agreement} targets $\tfrac12(\E_P+\E_Q)[f(X)/M(X)]=\sum_x f(x)$. Each comparison uses $64\cdot2\cdot32\cdot24$ logical rows apart from selection, padding and checks.

\subsection{A controlled change of orientation}\label{app:swap}
Fix the top two tokens under $P$ at each prefix through depth six (ties by ID), renormalize both laws on them and enumerate the seven-step binary tree. At each length-four prefix $u$, let $p^u,q^u$ denote the two conditional suffix laws, all masses restricted as above. Put
\[
 d_u(f,g)=\tfrac12\sum_{v\in\{0,1\}^3}|P(u)f(v)-Q(u)g(v)|,\qquad
 W=\sum_{|u|=4}|d_u(p^u,q^u)-d_u(q^u,p^u)|.
\]
Swapping a whole suffix preserves each unordered row pair and $A_{\rm tok}$. TV adds over disjoint subtrees, so choosing the larger or smaller contribution independently attains a range of width $W$. Mean widths were $0.00376$ $[0.00314,0.00442]$ (RTN8) and $0.02251$ $[0.01866,0.02663]$ (checkpoint). This separate diagnostic of symmetric row summaries uses $128\cdot2\cdot127=32{,}512$ rows. The natural continuations have no swaps.

\hd{Intervals}
Resample prompts within each corpus 10,000 times (NumPy PCG64, seed 271367111), keeping paths, depths and pairs together. Use percentile endpoints $0.0025,0.9975$ for the ten means ($G,G_{\rm rec}$ at 8 and 24, and $W$ for both pairs). Bonferroni coverage is nominal, with about 25 draws per outer tail. The intervals capture prompt variation including path noise, without extrapolation to new corpora or training runs. TV and ratios of pooled means use descriptive 2.5th and 97.5th percentiles. Report ratios only when the adjusted lower endpoint of $G$ exceeds $0.001$ or, for denominator $O$, its 2.5th percentile exceeds $0.02$.

Saved path log probabilities and restricted logits permit reanalysis but not full forward replay.

\subsection{Information in a single scan}\label{sec:allocation}
In Section~\ref{sec:stop} a row of parameter $x$ returns empirical frequencies from $M_0$ draws at probability $(1+\tanh x)/2$, satisfying \eqref{eq:noise} with $\sigma^2=1/M_0$. The first $N$ parameters are independent $X_i\sim\mathcal N(0,1/N)$. The remaining $N$ are zero except at a uniform location with parameter $t-S$, $S=\sum_i X_i$. Under the null $t=0$, under alternative $j$ it is a fair $\pm a_j$. Location, sign and $X_i$ are independent and fixed throughout. Independently choose and record a depth $r$, scanning each row $r$ times. With $L=M_0r$ and total positive counts $k_i$, set
\[
 f(k)=\tfrac12\log((k+1)/(L-k+1)),\qquad \widehat t=\sum_{i=1}^{2N}f(k_i),\qquad
 \mathcal I(\pi)=\frac{N+6N^2/M_0}{2N\E_\pi r}
 \min_{1\le j\le6}\frac{\sum_r\pi(r)\mathsf{Hel}_{rj}^2}{a_j^2}.
\]
Here $\pi$ is the depth law and $\mathsf{Hel}_{rj}^2$ the unhalved squared Hellinger distance of the event $|\widehat t|\ge a_j/2$ between null and alternative at fixed $r$. Its joint version averages linearly because depth masses coincide. These six projections use different thresholds. Compare the mixtures in Section~\ref{sec:stop} to fixed depths $1,2^{11},2^{13},2^{14},\ldots,2^{22},2^{24}$.

\subsection{Paired inference for the depth comparison}\label{app:intervals}

\hd{Conditional probabilities}
Use $R=32{,}768$ independent paths per depth (NumPy seed sequence $[271367109,r]$), pairing all alternatives on ordinary and fair rows. Let $U$ sum their transformed counts, excluding the compensating row.

For $a=a_j$, compute the conditional complement probability
\[
 q(t)=\Pr\{-a/2-U<f(K')<a/2-U\mid S,U\},\qquad
 K'\sim{\rm Bin}(L,p_t),\quad p_t=(1+\tanh(t-S))/2 .
\]
Use $f^{-1}(y)=(L+2)/(1+e^{-2y})-1$, intersect the open window with $\{0,\ldots,L\}$, check endpoint integers in $f$ and sum by binomial CDF or survival function. Set $q_0=q(0)$, $q_1=(q(a)+q(-a))/2$, $d=q_1-q_0$. The scan uses observed counts. Latent variables enter only when integrating its distribution.

\hd{Paired range}
Put $p=p_0$, $s_\pm=(p_{\pm a}-p)/\sqrt{p(1-p)}$ and $u=La^2e^{4a}$. Let $\chi^2$ be the divergence of the equal mixture of the two shifted binomials from the unshifted one. For one trial the inner product of two likelihood ratios under the null is $1+s_i s_j$. The product ratio depends only on the count, so
\[
 1+\chi^2=\tfrac14\sum_{i,j\in\{+,-\}}(1+s_i s_j)^L .
\]
For $|t|\le a$, $p'_t=2p_t(1-p_t)$, $|p''_t|\le4p_t(1-p_t)$ and $p_t(1-p_t)\le e^{2a}p(1-p)$ by the derivative of its logarithm. Hence $|s_\pm|\le ae^{2a}$ and $|s_++s_-|\le 2a^2 e^{2a}$ by a centered second difference. Using $(1+x)^L\le e^{Lx}$ and $e^y\le 1+y+y^2e^{|y|}/2$ gives
\[
 \chi^2\le L(s_++s_-)^2/4+u^2e^u/2,\qquad
 |d|\le b:=\min\{1,\tfrac12\sqrt{La^4e^{4a}+u^2e^u/2}\}.
\]
The last inequality uses Cauchy--Schwarz against the centered window indicator of variance at most $1/4$. Use $b=1$ directly for $u\ge15$.

\hd{Simultaneous bounds}
Set $\alpha=0.05/(13\cdot6\cdot3)$. For each $q_i$, with mean $\mu_i$ and sample mean $\bar q_i$, invert
$R\,\kl(\mathrm{Ber}(\bar q_i)\Vert\mathrm{Ber}(\mu_i))\le\log(2/\alpha)$
to get $[l_i,u_i]$. Indeed $\E e^{t q_i}\le1-\mu_i+\mu_i e^t$ by convexity, and Chernoff optimization gives each tail probability at most $\alpha/2$. With sample variance $s_d^2$ (divisor $R-1$), take
\[
 \bar d\ \pm\left(\sqrt{\frac{2s_d^2\log(4/\alpha)}R}
 +\frac{14b\log(4/\alpha)}{3(R-1)}\right)
\]
by \citet[Theorem 4]{mp}, applied to $(d+b)/(2b)$ and its complement. Intersect with $[-b,b]$ and $[l_1-u_0,u_1-l_0]$. With $\Delta=\mu_1-\mu_0$,
\[
 \mathsf{Hel}_{rj}^2=\frac{\Delta^2}{(\sqrt{\mu_0}+\sqrt{\mu_1})^2}
 +\frac{\Delta^2}{(\sqrt{1-\mu_0}+\sqrt{1-\mu_1})^2}
 \le 2|\Delta|.
\]
The exact identity uses $0/0=0$. Bound each numerator and denominator separately, using a vacuous upper quotient if its denominator can vanish, and cap the upper bound by twice the largest allowed $|\Delta|$. A union bound gives simultaneous coverage of at least 95\% under independent sampling within each cell and exact arithmetic. Weighting, minima over scales and maxima over fixed policies are coordinatewise monotone. Apply them separately to both endpoint arrays. Only the lower endpoint transfers to a lower bound on complete-record information by data processing.

\begin{table}[t]
\centering
\caption{The two fixed depths defining the envelope and both randomized scans. Among 13 depths, 65,536 maximizes the upper endpoint and 131,072 the point score. Weakest scales are estimated. Costs count calls ($768r$ at fixed depth), excluding statistical postprocessing. Means are rounded.}\label{tab:grid}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
Depth or allocation & Weakest $j$ & Score & Lower & Upper & Mean queries & Maximum\\
\midrule
65,536 & 6 & .0098585 & .0013287 & .0271776 & 50,331,648 & 50,331,648\\
131,072 & 1 & .0136719 & .0132116 & .0136719 & 100,663,296 & 100,663,296\\
\midrule
$c=16$ & 6 & .0861651 & .0758617 & .1012147 & 7,079,616 & 1,610,612,736\\
$c=128$ & 1 & .0241237 & .0233905 & .0242996 & 56,636,931 & 12,884,901,888\\
\bottomrule
\end{tabular}
\end{table}

\hd{Numerical scope}
Only cell means of $q_0,q_1,d$ and variances of $d$ were archived. Replaying seed and batches with NumPy 2.2.5 and SciPy 1.15.3 reproduced the 78 summaries within $4.6\cdot10^{-11}$ for means and $1.15\cdot10^{-10}$ for variances, and all 15 scores and endpoints within $1.1\cdot10^{-12}$. This cannot verify individual draws. A mass recurrence check on 24 windows found a largest discrepancy of $8.04\cdot10^{-7}$, without certifying the grid. Recomputing thresholds within $0.001$ of integers at 50 decimal digits for fixed $S,U$ moved ten endpoints one count. Each affected $k$ had $L\kl(\mathrm{Ber}(k/L)\Vert\mathrm{Ber}(p_t))>1400\log 10$ for $t=0,\pm a$, bounding that atom by $10^{-1400}$ by Chernoff.

If each conditional probability errs by at most $\eta=10^{-6}$ and subsequent arithmetic is exact, widen input means by $\pm\eta$ within $[0,1]$ before monotone KL inversion. Widen $\bar d$ by $\pm2\eta$ and increase $s_d$ by $2\eta\sqrt{R/(R-1)}$ since centering contracts the error norm $2\eta\sqrt R$. Then the $c=16$ lower endpoint exceeds $0.07585$ and the fixed upper envelope stays below $0.02719$. This sensitivity check does not certify its premise.

\subsection{Layout and numerical precision}\label{app:layout}
For Pythia-410M on WikiText-2 and GSM8K use 10,000 stratified prompt bootstrap resamples per study (nominal 95\% Bonferroni family coverage within each). Results are implementation-specific.

\hd{Six layouts}
On an A800, use 64 prompts per corpus, final BF16 weights and eager evaluation. Cross widths $1,4,16$ (cyclic shifts for extra rows) with full evaluation or a fresh split before the last token ($31+1$ at root, $32+1$ at child). Normalize each layout's own top 20 logits in FP64, breaking ties by smaller ID. Stored sparse rows agreed exactly over three rounds on every recorded prefix.

For a uniform layout $H$ with root and child probabilities $p_H(i),q_{H,i}(j)$, holding $H$ gives a mean product and redrawing gives the product of means. Their TV is
\[
 D_{\rm hold}=\tfrac12\sum_{i,j}|\operatorname{Cov}_H(p_H(i),q_{H,i}(j))|.
\]
Enumerating the union of root supports (21--41 IDs) gives mean $0.008220$ $[0.006697,0.009993]$. At width one, TV between fixed paths is $0.19885$ $[0.17923,0.22004]$. Mean root chi-square error across layouts about their mean is $0.09669$ $[0.07944,0.11583]$. These form the three prespecified endpoints.

The width-one precision check used eight other prompts per corpus. Fix positions, cache positions and masks, promoting the same weights to FP32 (TF32 off). Dynamic top-20 two-step TV averaged $.21828$ $[.17063,.26822]$ in BF16 and $.00003780$ $[.00002919,.00004663]$ in FP32. Using both paths on the full evaluation's top-20 sets gave $.17749$ and $.00003780$. Full-vocabulary root TVs were $.13272$ and $.00003080$. Neither truncation determines the full two-step law. Only prompt summaries survive for this check. Its device was not separately recorded.

\subsection{Stopping on a shared tape}\label{app:stop}

Use Appendix~\ref{app:cycle} at limit $t=8n$, extending $F_s$ by tangents outside $[.01,.99]$ as in Appendix~B.2. Point-mass replies give $x=J_1/H_1=s$ on agreement and $1$ or $0$ on disagreement according to side. For uniform $z\in(0,1)$ activate when $z<f(x)$, then invert $F_s(v)+(x-v)F_s'(v)=z$ between $s$ and the corresponding tangent point, with $F_s(v)=1-(v/s)^s((1-v)/(1-s))^{1-s}$. The derivative $(x-v)F_s''(v)$ gives the threshold law in \eqref{eq:hinge}. With the same increments and barrier, stopping and reading through $t$ give the same crossing event. By induction proposals and decisions agree on per-position tapes. For $D$ reached and $A$ activated prefixes reconstruct the comparison cost $2[D+(t-1)A]$ from the stopped trial. Full padding would cost $2tD$. Literal padded checks on 240 original and 96 stress trials are excluded from both costs.

Opposing odds $b^{w_i},b^{-w_i}$ may interchange after a one. Multiplying the common row affinities across depths gives $A_s=\prod_i\frac{\cosh((s-1/2)w_i\log b)}{\cosh(w_i\log(b)/2)}$, with $(b,w_i)$ and orientations archived. Among $t/n=4,8,16$ choose the cheapest with minimum observed hit rate $.90$ or higher on separate lengths 24 and 96 (tolerance $.08$). Original half-affinities at $n=16,64,256,1024$ ranged from $.924$ to $.974$. Figure~\ref{fig:stop} changes signals, keeping 192 trials per estimate and cap $384nt$. Resample 64 paired estimates within cell 5,000 times for percentile intervals on ratios of means. At lengths 64 and 1024, hits ranged from 58 to 62 of 64. At 1024 the product, Markov and multiscale ratios were $585.1$ $[575.8,594.3]$, $546.1$ $[537.9,554.5]$ and $548.8$ $[542.5,555.1]$.

\subsection{Changing which ties a suffix resolves}\label{app:select}

Take $r=64$ independent signs $x_i$ and directions $h_i\in\{-1,1\}$.
For $\gamma=.35/\sqrt r=7/160$ their probabilities are
$(1\pm\gamma h_ix_i)/2$ under the two laws. Set
$\phi(x)=(-1)^{r/2}\prod_i h_ix_i$. Rule $s\in\{-1,1\}$ uses final
means $\pm\gamma$ on leaves with $s\phi=1$, and zero otherwise.
Exactly half activate under the uniform law and under normalized
geometric mass, since $\sqrt{P(x)Q(x)}=2^{-r}(1-\gamma^2)^{r/2}$
on prefixes. This matches the distribution of local TV under either
weighting, without matching the conditional laws leaf by leaf.
Both alternatives are unequal and have
\[
 H^2=1-(1-\gamma^2)^{r/2}(1+\sqrt{1-\gamma^2})/2\simeq .05992 .
\]
A nontied prefix has at least two units of lead and cannot change
winner. Ties have $\phi=1$. Writing $p=(1+\gamma)/2$ and
$u_k=\binom{r}{k}p^k(1-p)^{r-k}$, summing conditional absolute
differences gives
\[
 T_-=\tfrac12\sum_{k=0}^r|u_k-u_{r-k}|=.27276\ldots,\qquad
 T_+=T_-+\gamma u_{r/2}=.27685\ldots .
\]

\subsection{Finite-instance comparisons and inference}\label{app:design}

Each run uses fresh randomness on a fixed input. Count all native replies including training, failures and reserves actually used. A binomial draw aggregating $k$ tokens costs $k$ calls. Record times separately.

\hd{Binary inputs}
For the main reversals take odds base $b=1.06891$ at $n=192$ or
$1.19426$ at $n=32$. With preceding bit initially zero, take
$(u,v)=(1,2)$ after zero and $(3,1)$ after one. In the first half
set the two probabilities of one to
\[
 p=b^u q,\qquad q=(1-b^{-v})/(b^u-b^{-v}).
\]
Interchange them in the second half. For each law propagate rational
masses by last bit and accumulated base-$b$ log likelihood ratio,
adding $u,-v$ for one and zero in the first half and reversing signs
thereafter. Summing half the absolute differences across states
gives $.5313797246$ and $.5663444408$. Grouping is exact since the
ratio is constant in each state. This calculation supplies ground
truth only. The simulation uses depth and last bit to answer a full
prefix query. Models with structural zeros use the fixed extensions
of Appendix~\ref{app:models}.
\hd{Selection and inference}
On separate development cases prefer low mean cost among configurations reaching $.92$ empirical success, otherwise use success, failure-penalized error and cost. Tune rows and columns separately. The wider reference reruns a historical configuration on the same model. Only rows two and three in Table~\ref{tab:proxy} isolate the kernel change. Count a hit only on completion with error at most $\e-2n\,\mathrm{ulp}(1)$, allowing for binary64 input rounding by coupling both laws step by step. This does not certify arithmetic throughout. Bias and RMSE use completed runs. For $k$ hits in $N$ runs take lower limit $\mathrm{Beta}^{-1}(.05/(2m);k,N-k+1)$ (zero if $k=0$) and the reflected upper limit \citep{clopper}. Binomial tail inversion and a union bound give at least $95\%$ coverage within each family of $m$ settings, including undisplayed cells. Use $m=486,610,6,120,24$ for confirmation, supplementary baselines, label, stress and fallback respectively. Post hoc comparisons across families are descriptive.

\hd{Likelihood baselines}
We implement the synthetic estimators of \citet{ptxz} in C++.
At level $j=0,\ldots,J$ independently draw $\lceil m_0/2^j\rceil$
true paths per side. Along each path estimate both likelihoods by
products of row averages of $k_j=2^jk_0$ fresh native replies per
side, converting samples to point masses. Use the absolute difference
over the sum (zero on double zero). Subtract the corresponding score
from the first half of the replies for $j>0$. Sum level means and
project onto $[0,1]$. The cost is
$2n\sum_{j=0}^J\lceil m_0/2^j\rceil(1+2k_j)$.
The supplementary Sampling settings in Section~\ref{sec:finite}
use $(m_0,k_0,J)=(15,512,0),(15,1024,0)$, with RMSE $.05729,.05261$.
The latter is the least expensive qualifying point in the 44-cell
slice, without an optimality claim outside that grid.

\subsection{Certificates from a fitted pair}\label{app:proxy}

\hd{Construction}
Fit $P_*,Q_*$ for Table~\ref{tab:proxy} with $T=256n$ samples per side at the root and per side and preceding bit at depths $32,63,127,159$ (zero-based). Use zeros before the last bit. These are $a+\lfloor j(c-a-1)/3\rfloor$, $j=1,2$, in each half $[a,c)=[1,n/2),[n/2,n)$. Pool by half and preceding bit. For $k$ ones in $m$ trials use $(k+1/2)/(m+1)$ even at the root. Copy each fitted row within its group. This costs $18T$. Condition on the fit and use fresh draws. The certificate requires no grouping assumption. Set $M_*=(P_*+Q_*)/2$, $d_*=(P_*-Q_*)/(2M_*)$, $h=\operatorname{sign}d_*$ (ties positive), $D=2[H^2(P,P_*)+H^2(Q,Q_*)]$, $c_\lambda=2\lambda/(\lambda^2-1)$ and $f_\lambda=(1-\lambda|d_*|)_+$. For true source labels $+1,-1$ for $P,Q$, respectively, use $L_h$ of Section~\ref{sec:finite}.

For every $\lambda>1$ we have
\begin{equation}\label{pr:risk}
 0\le\tv(P,Q)-L_h
 \le \min\{1-L_h,\ 2\sqrt{2D},\
              \lambda D+c_\lambda\E_{M_*}f_\lambda\}.
\end{equation}
Indeed $h$ is optimal on the fitted pair. TV and the fixed score
each change by at most $\tv(P,P_*)+\tv(Q,Q_*)\le\sqrt{2D}$.
At an atom with $h=+1$ the shortfall is $(Q-P)_+$.
Writing $u=\sqrt P$, $v=\sqrt Q$ and similarly for fitted masses,
complete squares to get
\[
 v^2-u^2-\lambda[(u-u_*)^2+(v-v_*)^2]
 \le \frac{\lambda}{\lambda^2-1}
       [P_*+Q_*-\lambda(P_*-Q_*)]
\]
with equality at $u=\lambda u_*/(\lambda+1)$ and
$v=\lambda v_*/(\lambda-1)$. Take the positive part on the right,
interchange sides on negative predictions and sum.
\hd{Validation by a stopped trial}
Choose a side fairly, comparing its true law $U$ with its own
fitted law $U_*$. Apply the stopped construction of
Appendix~\ref{app:cycle} with $s=1/2$, a fresh true token and the
known fitted probability vector. For the selected token let
$c$ be the difference divided by the sum of those two entries.
Use $f(x)=g(2x-1)$ with $g_2(c)=c^2$ or
$g_4(c)=(c^2+c^4)/2$. In either case activate with probability
$g(c)$. At $u=|c|>0$ the absolute slope parameter $v$ has density
$(u-v)g''(v)/g(u)$ on $(0,u)$. Equivalently use $u$ times a
$\mathrm{Beta}(1,2)$ variable, mixing in $\mathrm{Beta}(3,2)$
with odds $u^2$ for the quartic. The rescaled increments on the
selected coordinate are
$\operatorname{sign}(c)(A_i-B_i)-v(A_i+B_i)$ for true and fitted
entries $A_i,B_i$. The original uniform barrier and limit $t$ apply.

With $z=\sqrt{1-c^2}$, $g_2\ge g_4$ and $g_4-(1-z)=z(1-z)^2(2+z)/2\ge0$. Thus \eqref{eq:hinge} and convexity of the perspective bound killed mass on any token with probabilities $p,q$ by
\[
 \E F_g(\bar A_t,\bar B_t)\ \ge\ F_g(p,q)\ \ge\ (p+q)/2-\sqrt{pq},
 \quad F_g(u,v)=\tfrac{u+v}2g((u-v)/(u+v)),\quad F_g(0,0)=0.
\]
Here bars denote ordinary averages. Each surviving mass is at most $\sqrt{pq}$. Multiplication along paths bounds death probability below by $H^2(U,U_*)$, hence $D\le4\mu_t$ for the fair-side death probability $\mu_t$. Each reached prefix costs at most $t$ true calls. A smaller loss can prolong paths.

\hd{Simultaneous inference and scheduling}
Use the same Bernoulli KL inversion as in Appendix~\ref{app:intervals}, denoting the band for $m$ observations of mean estimate $\bar z$ and risk $\alpha$ by $\mathcal K(\bar z,m,\alpha)$.

Transform the band
for correct classification by $v\mapsto 2v-1$ to obtain $[L^-,L^+]$.
Multiply the upper death endpoint by four for $D^+$. Take upper
limits $F_\lambda^+$ for $\E_{M_*} f_\lambda$ on 4,096 independent
internal proxy paths reused across
$\lambda=1.5,2,3,4,6,8,12,16,24,32,48$. Use
\[
 l=\max(0,L^-),\qquad
 u=\min\left\{1,L^++2\sqrt{2D^+},
     \min_\lambda(L^++\lambda D^++c_\lambda F_\lambda^+)\right\}.
\]
For both true streams use cumulative sizes $256,512,\ldots,8192$.
With risk $\alpha=.10$, the wide reference spends
$\alpha/(16\cdot7)$ per true band and $\alpha/(4\cdot11)$ per
proxy band. The others spend $\alpha/(18\cdot7)$ and
$\alpha/(5\cdot11)$. The sums over both six-look streams and
eleven penalties are at most $\alpha$. Union bounding predetermined
looks on independent tapes permits adaptive allocation. The guarantee
is on the unconditional probability of a wrong accepted answer,
not conditional coverage given acceptance.
\hd{Audit correction}
The recorded code also minimized the upper endpoint with $L^++1$.
That term is invalid in general. Disjoint point masses with their
predictions reversed give $\tv=1,L_h=-1$. The loss can be two.
Retain the recorded search but require, at return, that the empirical
score $\widehat L$ of the selected look exceed $2\e-1$. Otherwise
abstain or invoke the reserved fallback. Indeed if $L^+\ge0$ the
extra term cannot bind. If $L^+<0$, then $l=0$ and
$1+L^+\ge1+\widehat L>2\e$, so any interval accepted at width at
most $2\e$ is unchanged by removing that term. All 640 returns
in Table~\ref{tab:proxy} satisfy the guard ($\widehat L\ge .487$).
The safeguard was derived after measurement. Our binomial intervals
describe the frozen runs, and the proof applies to the guarded rule
in exact arithmetic.

\hd{Returning a center}
Set $t=768n$ for the wider quadratic reference, $512n$ otherwise.
At a look fill the death stream first, then draw true classification
paths at $n$ calls each. If $0\le l\le u\le1$ for the search interval
and $u-l\le2\e$, project $\widehat L$ onto
$[u-\e,l+\e]\cap[0,1]$. This is within $\e$ of every point in
the interval. The reference takes the first such center. The other
rules minimize absolute displacement among candidates seen until
the cap, grid end or a displacement of at most $\e$ ($\e/8$ for
smaller shift). The smaller target was exceeded on 8 of 128 returns
(maximum $.03304$). It is a stopping target only.

Synchronous versions double both sample sizes. Adaptive versions
double classification if possible and either validation is exhausted
or the width of the correct-classification probability band exceeds
$\max(\e/7,\mathrm{loss}/3)$. Here $\mathrm{loss}$ is the positive
part of the difference between the search upper endpoint before clipping to one
and $L^+$. Otherwise double
validation. Stop when both streams are exhausted. Retain the best
available candidate if a later attempt runs out of calls. Charge all
attempts and check the cap before each request.

\subsection{When validation costs more than it saves}\label{app:limits}

\hd{An explicit binary fallback}
The five main configurations have no reserve. To force a return,
spend $\delta/2$ on the front end and reserve $2nrm$ further calls,
$r=\lceil2n/\e^2\rceil$, $m=\lceil2\log(4/\delta)/\e^2\rceil$.
On each of $m$ fresh trials form two virtual empirical trees with
$r$ samples per visited prefix and side. Draw a path from their
equal mixture and evaluate the absolute difference over the sum
using the \emph{same} trees. Conditional expectation is empirical
tree TV. Jensen gives nonnegative bias and the path recursion
of \eqref{va:cache}, Cauchy--Schwarz and the triangle inequality
bound it by
$\sqrt{(1+1/r)^n-1}\le\sqrt{\exp(\e^2/2)-1}\le\e$.
Subtract $\e/2$ from the average and project onto $[0,1]$.
Hoeffding at $\e/2$ costs at most $\delta/2$ even conditional
on triggering fallback. With $\delta=.10$ and $n=32$, a front-end
allowance of $4{,}194{,}304$ becomes a total cap of $150{,}132{,}544$
at $.12$ and $742{,}114{,}304$ at $.08$. On a weak-signal input,
take $b=1.05683$ without switching sides. At $\e=.12,.08$ use
$(T/n,t/n,m_{\max})=(256,512,8192),(384,1024,16384)$ respectively,
replacing 7 by $2+\log_2(m_{\max}/256)$ in the risk allocation.
Adaptive quartic validation used the reserve in 7 and 21 of 96
runs respectively, with mean total costs $11.655$ and $163.535$
million. A guarantee of returning an answer changes the comparison.

\hd{Model information and failures}
On the input of Table~\ref{tab:proxy}, trusting the two-regime fit and averaging $|d_*|$ on 8,192 fitted paths cost $884{,}736$ calls (128/128 hits, RMSE $.00952$), without a certificate. Conversely the adaptive quartic rule abstained in all 96 runs on each of the switching and sparse stress inputs at $n=48,\e=.12$, cap $6{,}291{,}456$. These outcomes depend on the supplied structure and allowances.

\subsection{Uncached columns and residual estimates}\label{app:columns}

\hd{The tested implementation and its relation to Appendix~\ref{app:variance}}
The uncached version generates every observation from a fair true
source using row width $r$, inserting its saved column at a uniform
position on that side. Conditional on the string the density relative
to ordinary panels is now $D$, by the two true-source terms of
\eqref{va:insert} renormalized. Thus the base score is $Z/D$
and a refinement is $(Z_f-Z_c)/D$. Generation is already included
in the $4nrt_j$ initial calls. Nonnegative mass makes the scores
bounded by one in absolute value. Sum independent level averages
and project onto $[0,1]$.

The first six rows of Table~\ref{tab:noisydata} use one refinement ($J=1$) without voting. The identity $\E_\circ[(Z_f-Z_c)/D\mid X]=\E[Z_f-Z_c\mid X]$ follows by cancellation, since the numerator vanishes if $D=0$. Thus before projection and capping the two levels telescope to $\E_M\E|Y_{4t_0}|$ since each coarse block has the base law under ordinary sampling. These allocations do not carry the uniform guarantee of Appendix~\ref{app:variance}.

\hd{A label control}
Fix a classifier $h$ trained independently as in Appendix~\ref{app:proxy}.
For $\bar Y$ the mean signed value of the two panels, use the
base residual $B_0=(Z-h(X)\bar Y)/D\in[0,2]$. Insertion cancels
$D$, so
\[
 \mu=\E_\circ B_0=\E_M\E|Y_{t_0}|-L_h,\qquad
 \Var_\circ B_0\le2\mu ,
\]
where the inserted law now includes $X\sim M$. Estimate $L_h$
on independent true paths. Subtract the linear control \emph{outside}
any gate. Its fine and averaged coarse values agree on every draw,
so refinements are unchanged. The label mean over $m$ paths has
conditional variance $(1-L_h^2)/m$, even for perfect knowledge
of the optimal discriminator.

\begin{table}[ht]
\centering
\caption{Noisy estimates on the 32-bit reversal. The hit column counts
returns within $.05$ of TV. Lower limits use separate families
(confirmation, label allocation and supplementary baselines, separated
by rules). Each configuration in this table completed every run.}
\label{tab:noisydata}
\begin{tabular}{lrrcrrr}
\toprule
Method & Cap & Mean calls & Hits & Lower & RMSE & Bias\\
\midrule
Columns, $r=1$ &1,048,576&481,280&106/128&.6710&.03817&+.03482\\
Within rows, $r=4$ &1,048,576&618,496&126/128&.8907&.01922&+.01046\\
Within rows, $r=12$ &1,048,576&436,224&126/128&.8907&.02156&+.00548\\
Residual, fixed &1,048,576&268,544&87/128&.5060&.04768&+.02020\\
Residual, adaptive &1,048,576&194,212&80/128&.4501&.05694&+.01897\\
\midrule
Adaptive, sixfold labels &1,048,576&246,154&138/160&.7763&.03542&+.02043\\
\midrule
Single level &261,120&261,120&159/160&.9233&.02016&+.01406\\
Multilevel &260,480&260,480&151/160&.8378&.02484&+.01213\\
\bottomrule
\end{tabular}
\end{table}

\hd{Actual allocations}
With probability $\sigma^2$ ($.05$ in Table~\ref{tab:noisydata}) return a point mass drawn from the requested
row, otherwise the row itself. This gives a fresh unbiased vector
of expected chi-square error $.05$ on the nondegenerate binary rows.

For $r=1,4,12$ the triples $(t_0,N_0,N_1)$ are
$(4,380,140),(2,380,56),(1,192,23)$.
The cost is $4nr t_0(N_0+4N_1)$. The two baseline triples
$(m_0,k_0,J)$ are $(240,8,0)$ and $(296,2,2)$. The first is
the cheapest passing grid point among 65 settings for this comparison.
These choices do not hold sample allocations fixed when changing $r$.

The three tabulated residual versions use $r=4,t_0=1,N_1=60$, with 2,304 training
calls ($T=128$), $320$ or $1{,}920$ true labels and a maximum of
260 base observations. Use the two-regime fit at depths $0,5,10,21,26$,
replacing counts of ones by sums of noisy probabilities. Each label
path uses one fresh vector per step to sample a token (equivalently
a direct token in simulation). Fixed uses 260. Adaptive uses 20 independent
pilot observations to form $U$ equal to twice the upper endpoint of
$\mathcal K$ for $B_0/2$ at risk $.10$. Discard them and draw
$\min(260,\max(1,\lceil .75\cdot260(U+.05)\rceil))$ fresh base
observations. Conditional on pilot and fit this mean is unbiased for
$\mu$ before truncation. The sample-size rule is empirical.
At $n\sigma^2=.8,1.6$ with $N_1=30,60$, respectively, the sixfold-label hit counts out of 160 were $(149,138)$ for reversal, $(149,131)$ for a smooth alternative (TV $.54354$), and $(2,0)$ at equality. None passed. Saving base evaluations leaves label variance and terminal bias.

\hd{Fixed work at the terminal level}
For an ordinary panel before insertion, fix a path of positive mass on side $s$ and let $v_i$ be the relative
variance of the single-reply entry at step $i$. At fixed $rt$ the
relative variance of one panel's path estimate is
\[
 \frac{\prod_i(1+v_i/r)-1}{t}
 =\frac1{rt}\sum_{\emptyset\ne S\subseteq[n]}r^{1-|S|}\prod_{i\in S}v_i .
\]
Averaging within rows reduces higher-order terms while leaving the
first-order term intact. This does not order normalized-score errors.
In a separate $n=32$, $n\sigma^2=1.6$ endpoint check at 3,072 calls
($rt=24$, $J=0$, $N_0=1$, 2,048 returns per cell), equality yielded mean estimates
$.19484,.14996,.14575$ at $r=1,4,12$.
At a tie $\E|Y_t|$ can remain positive although $d=0$.
On a different smooth input (TV $.57855$) the corresponding RMSEs were $.27554,.27896,.28294$.

\end{document}